\documentclass[12pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,array,enumitem,microtype,xcolor,fancyhdr}
\usepackage[textwidth=5.92in,textheight=8.55in,centering,headheight=16pt,headsep=18pt,footskip=27pt]{geometry}
\definecolor{ink}{HTML}{182D47}
\definecolor{sea}{HTML}{006961}
\definecolor{stone}{HTML}{466172}
\usepackage[colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,pdfdisplaydoctitle,bookmarksnumbered,bookmarksopen=false]{hyperref}
\hypersetup{pdftitle={Capacity and dispersion of the binary deletion channel},pdfauthor={},pdfsubject={Information theory and probability},pdfkeywords={deletion channel, stationary inputs, Gaussian fluctuations, finite blocklength, coding}}
\pdftrailerid{}
\input{glyphtounicode}\pdfgentounicode=1
\setlist{itemsep=3pt,topsep=6pt,leftmargin=*}
\allowdisplaybreaks[2]
\renewcommand{\sectionmark}[1]{\markboth{Section \thesection}{}}

\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}{-3.3ex \@plus -1ex \@minus -.2ex}{2.1ex \@plus .2ex}{\normalfont\Large\bfseries\color{ink}\raggedright}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}{-3.1ex\@plus -1ex \@minus -.2ex}{1.35ex \@plus .2ex}{\normalfont\large\bfseries\color{sea}\raggedright}}
\makeatother
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{definition}[theorem]{Definition}
\numberwithin{equation}{section}
\begin{document}

\thispagestyle{empty}
\begingroup
\setlength{\parindent}{0pt}
{\color{sea}\sffamily\bfseries\small INFORMATION THEORY \quad / \quad PROBABILITY}
\hfill{\small 15 December 2026}\par
\vspace{13pt}{\color{sea}\hrule height 1pt}\vspace{23pt}
{\color{ink}\fontsize{26}{31}\selectfont\bfseries
Capacity and dispersion of the\\binary deletion channel\par}
\vspace{24pt}
{\color{sea}\sffamily\bfseries Abstract}\par\medskip
A binary word is transmitted by retaining each bit with probability
$p$, or by retaining exactly $\lfloor np\rfloor$ positions chosen
uniformly. We prove a second-order coding theorem for both channels
under average and maximal error. The capacity $C(p)$ is continuously
differentiable on $(0,1)$. The two continuous dispersions satisfy
$V_{\rm iid}(p)-V_{\rm fixed}(p)=p(1-p)C'(p)^2$.\par\medskip
We prove that $pC'(p)>C(p)>0$ by localizing the output positions
of input boundaries given the word and its trace. Thus the independent
channel has positive dispersion throughout the interior. We also
prove $V_{\rm fixed}(p)>0$ for $p<1/2$ by comparing sparse changes
of the input with changes of the mask law. The expansion allows
zero fixed-count dispersion elsewhere.\par\medskip
A switching argument gives a unique stationary maximizing input.
We obtain uniform conditional variance limits on individual words
and a joint Gaussian law for a likelihood score and the survivor
count. One deterministic code sequence attains the error profile
across counts at continuity points. We extend the analysis to
general random survivor counts, exact input weights and upper
weight constraints. A separate Gaussian law governs sparse inputs.
Finite enclosures give terminating procedures for computing the
unconstrained coefficients.\par
\vfill
{\color{sea}\hrule height .45pt}\vspace{8pt}
{\small\color{stone}2020 Mathematics Subject Classification\quad
94A24 \enspace 94B70 \enspace 60F05\par}
\endgroup
\clearpage
\markboth{Contents}{}
\begingroup
\small
\tableofcontents
\vspace{16pt}\noindent{\sffamily\bfseries\color{sea}Selected results}\par\smallskip
\noindent\begin{tabular*}{\textwidth}{@{}l@{\extracolsep{\fill}}ll@{}}
\toprule
Question & Result & Page\\
\midrule
What changes at a fixed count? & Theorem~\ref{main:theorem}&\pageref{main:theorem}\\
Is the stationary optimizer unique? & Theorem~\ref{stat:unique}&\pageref{stat:unique}\\
How does capacity vary with survival? & Theorem~\ref{var:derivative}&\pageref{var:derivative}\\
Why is the dispersion gap strict? & Theorem~\ref{main:strict}&\pageref{main:strict}\\
When is the residual positive? & Theorem~\ref{pos:half}&\pageref{pos:half}\\
Can one code work across counts? & Theorem~\ref{code:local}&\pageref{code:local}\\
What if input weight is prescribed? & Theorem~\ref{wt:operational}&\pageref{wt:operational}\\
\bottomrule
\end{tabular*}
\endgroup
\clearpage

\section{The cost of a random output length}\label{main:intro}

Consider two channels that return a subsequence of a binary word.
In one, each position survives independently with probability $p$.
In the other, exactly $\lfloor np\rfloor$ of the $n$ positions
survive, chosen uniformly. The receiver knows how many symbols
arrived and sees them in order. The locations of the missing
symbols are hidden.

At the level of rates per transmitted bit the distinction between
the two experiments disappears. At the next scale it matters.
A count fluctuation of order $\sqrt n$ changes the realized fraction
of surviving symbols by order $1/\sqrt n$. If capacity has a
derivative, its linearization predicts a change in message length
of order $\sqrt n$, the very scale of the usual Gaussian
approximation. To turn this prediction into a coding theorem one
must account for the remaining noise even at a known count. One
must also use a single encoder before that count is known.

\subsection{Model and principal results}

We use base-two logarithms and measure information in bits. We write $\ln$ for the natural logarithm. The parameter $p$ always denotes
\emph{survival} probability, $q=1-p$, and $0<p<1$. A mask is the
vector of indicators of the retained sites. Its action on a word
$x$ produces the trace $y$ of length $K=|y|$. The output alphabet
is the disjoint union of binary words of lengths zero through $n$.
The empty word is a possible trace. We write $W_{n,p}$ for the
independent channel and $W_{n,[k]}$ for the channel with a uniform
$k$-subset of survivors. Thus
\begin{equation}\label{main:decomp}
 W_{n,p}(y\mid x)=
     \binom nk p^kq^{n-k} W_{n,[k]}(y\mid x),\qquad k=|y|.
\end{equation}
The subscript $\mathrm{iid}$ refers to the mask. It imposes no
independence assumption on successive transmitted bits.

A message is uniform on a set of size $M$. An encoder maps it to
an $n$-bit word, and a decoder maps the trace to a message, with
declared failure counted as an error. There is no feedback. Average
error is the mean of the individual message error probabilities,
and maximal error is their maximum. Write $M_j^*(n,\epsilon)$ for
the largest size with error at most $\epsilon$ under the convention
specified, with $j={\rm iid}$ or $j={\rm fixed}$, the latter meaning
$k=\lfloor np\rfloor$. Our constructions use deterministic maps.
The converses also hold for stochastic encoding and decoding with
the channel randomness independent of any code randomness. The
vanishing-average-error capacity $C(p)$ is the supremum of rates
$R$ for which codes exist with $\liminf n^{-1}\log M\ge R$ and
error tending to zero under independent deletion.

Let $\Phi$ be the standard normal distribution function. For a
singular one-dimensional normal we use the point mass at its mean.
We call the variance coefficient in the following expansion the
dispersion. It is specified by the expansion as a function of
$\epsilon$, even though the median alone cannot identify it.

\begin{theorem}[Capacity and dispersion]\label{main:theorem}
There is a unique stationary input law maximizing the information
rate. It is ergodic. The function $C$ is continuously differentiable
on $(0,1)$, and
\[
                   pC'(p)>C(p)>0.
\]
There are finite continuous functions $V_{\rm iid}>0$ and
$V_{\rm fixed}\ge0$ on this interval such that, for both average
and maximal error and $0<\epsilon<1$,
\begin{equation}\label{main:exp}
 \log M_j^*(n,\epsilon)=nC(p)
       +\sqrt{nV_j(p)}\,\Phi^{-1}(\epsilon)+o(\sqrt n).
\end{equation}
The remainder is uniform on compact subsets of the open parameter
square. The two coefficients satisfy
\begin{equation}\label{main:gap}
 \boxed{\displaystyle
  V_{\rm iid}(p)-V_{\rm fixed}(p)=p(1-p)C'(p)^2.}
\end{equation}
For $0<p<1/2$, the fixed-count coefficient is strictly positive.
\end{theorem}

The proof is distributed over the next sections. Theorems
\ref{stat:unique} and \ref{var:derivative} give uniqueness and
differentiability. Theorems \ref{main:strict} and \ref{pos:half}
give the strict inequalities. The covariance identity in
Theorem~\ref{var:variance} and the operational result in
Theorem~\ref{code:normal} then yield \eqref{main:exp}
and \eqref{main:gap}. All achievability statements in this theorem
can use deterministic injective encoders.

For example, at $\epsilon<1/2$ the log size advantage from fixing
the count, divided by $\sqrt n$, tends to the positive quantity
\[
 |\Phi^{-1}(\epsilon)|\,
 \frac{p(1-p)C'(p)^2}
      {\sqrt{V_{\rm iid}(p)}+\sqrt{V_{\rm fixed}(p)}}.
\]
Above the median, allowing high error makes unusually long traces
valuable and the comparison reverses. At $\epsilon=1/2$ this
calculation makes no prediction about the sign at smaller scales.

\begin{theorem}[An observable shift]\label{main:shift}
Suppose $\log M_n=nC(p)+t\sqrt n+o(\sqrt n)$ and that the number
of survivors is independent of the input, with
\[
                         \frac{K_n-np}{\sqrt n}\ \Longrightarrow\ Z .
\]
Conditional on this count the channel chooses a uniform subset
independently of the input. Write $G_0$ for a centered normal with
variance $V_{\rm fixed}(p)$ independent of $Z$. At every $t$ with
$\Pr(G_0+C'(p)Z=t)=0$, the optimum error converges to
\[
                         \Pr\{G_0+C'(p)Z\le t\}.
\]
A single deterministic code sequence achieves this limit for
maximal error simultaneously for all such count laws. The converse
holds for average error.
\end{theorem}

See Theorem~\ref{mix:limit} for the proof, including changing
parameters. Taking $Z$ constant recovers the effect of specifying
a count shifted by order $\sqrt n$. Taking $Z$ normal of variance
$pq$ recovers independent retention at this scale. The theorem also
allows limiting laws with atoms. The location of an atom can
matter if the residual coefficient vanishes.

\subsection{Which variance is being computed?}

For a stationary law $\rho$ let $\rho_l$ be its $l$-letter
marginal. If $X\sim\rho_l$ and $Y\mid X\sim W_{l,p}$, set
\[
 i_{\rho,l}(X,Y)=\log
        \frac{W_{l,p}(Y\mid X)}{(\rho_l W_{l,p})(Y)}.
\]
Use $\rho=\mu$, the maximizing law in Theorem~\ref{main:theorem}.
For every real $a$ the results of Sections~\ref{var:sec}
and \ref{var:params} give
\begin{equation}\label{main:character}
 \lim_{l\to\infty}\frac1l\,
  \mathbb E\operatorname{Var}(i_{\mu,l}+a|Y|\mid X)
   = V_{\rm fixed}(p)+pq\,(a+C'(p))^2 .
\end{equation}
In particular $a=0$ gives the independent coefficient. Choosing
$a=-C'(p)$ removes the projection on the count. The block conditional
variance is then computed under the independent channel. This avoids
taking a Gaussian approximation on an event of probability tending
to zero.

The conditional variance in \eqref{main:character} is deliberate.
A rare input with an exceptionally small conditional mean can
dominate the ordinary variance under an otherwise near-optimal
input law. Example~\ref{code:rare} exhibits the problem. For finite
information-maximizing inputs the conditional mean of the true
information density is constant on the support, and the ordinary
variance works too. Theorem~\ref{var:effective} controls the error
in the square roots in \eqref{main:character} by an explicit
$O_p(l^{-1/4}\log^{5/4}(2l))$, uniformly in $a$.
Corollary~\ref{var:compute} shows how to enclose the coefficients
to prescribed accuracy. This gives a mathematical determination of
the numbers even where the resulting computation is expensive.

The stationary law is determined implicitly by a variational
problem. No assumption of finite memory, independent run lengths
or a mixing rate for this law enters the coding proof. For a
fixed word it is the independence of mask pieces that produces
a Gaussian limit.

\subsection{Relation to previous work}

Dobrushin's coding theorem for synchronization errors identifies
the information-rate problem underlying capacity \cite{Dob}.
Kanoria and Montanari discuss the stationary formulation and
derive an expansion at small deletion probability \cite{KM}.
Cheraghchi and Ribeiro survey synchronization channels and
capacity bounds \cite{CR}. For background on entropy, relative
entropy, data processing and the coding inequalities we use
\cite{Cover}. We give proofs of the specific finite-block and
stationary comparisons used below.

The channel with a specified output length has an established
role in first-order questions. Fertonani and Duman use auxiliary
channels with extra information available at the endpoints
\cite{FD}. Dalai compares exact counts by degradation and proves
convergence of their normalized information maxima to the same
capacity in the interior \cite[arXiv version, Lemma 3 and
Theorem 1]{Dal}. Graham studies the uniform fixed-deletion
experiment \cite{Graham}. We use the same order under subsampling
in a comparison of optimal error probabilities on the scale
$\sqrt n$. A second use of subsampling gives a deterministic
decision rule that works across counts for each message.

Channel composition gives both upper and lower comparisons. In
particular Rahmati and Duman give the monotonicity of $C(p)/p$
\cite{RD}. Dalai treats the limiting capacity per survivor
\cite{Dal}, and a linear lower bound is available from
Mitzenmacher and Drinea \cite{Drinea}. More recent preprints
include composition bounds of Aghajan and Duman \cite{AD}, a
computer-assisted capacity approximation of Papailiopoulos
\cite{Pap}, and a series for capacity of Zhang and Yang \cite{ZY}.
The present proofs use none of the numerical bounds or proposed
asymptotic evaluations from those preprints. Our strict derivative
inequality uses the conditional law of the provisional deletions
given the input and the final trace.

For finite blocklengths the general likelihood and hypothesis
testing methods of Verd\'u and Han \cite{code:VH} and Polyanskiy,
Poor and Verd\'u \cite{PPV} are central. Morozov and Duman give
finite-length achievability and converse bounds for deletion and
insertion channels \cite{MD}. The difficulty with taking a
second-order limit here is to control the distributions of row
likelihoods over many potentially dependent inputs. We derive
a uniform limit by adding local rewards to the information
objective and studying how much the score changes on splitting
one word.

The analysis of good codes has precedents in Shamai and Verd\'u
\cite{SV} and Polyanskiy and Verd\'u \cite{PV}. In our setting
the input statistics arise from a stationary variational principle
with a unique optimizer. Cost-constrained dispersion for memoryless
channels is studied by Kostina and Verd\'u \cite{KV}. In
Section~\ref{wt:sec} we handle exact weight by exchanging suffixes
of two words and tracking their trace boundaries. The state-dependent
coding results of Tomamichel and Tan \cite{TT} give context for
the mixture formula in Section~\ref{mix:sec}. Here the length is
available to the decoder, and the same encoder must work without
advance knowledge of it.

\subsection{Proof architecture}

There are three different uses of a boundary in the proof. Keeping
them separate helps explain which information each observer has.

\begin{enumerate}
\item \emph{An unknown change of source.} Two candidate ergodic
maximizers would produce distinct stationary survivor processes.
At a transition between them, empirical frequencies locate the
boundary in the trace to entropy $o(\log n)$. Varying the input
boundary transmits roughly $\tfrac12\log n$ extra bits. Several
such changes contradict the maximum possible gain in a finite
block. Section~\ref{stat:section} also finds a sharp threshold for
this argument with a continuous reward on the input.
\item \emph{An artificial cut in a fixed word.} On joining two
traces one loses the count in the first piece. We construct output
laws that compare well across all such cuts. A bound on the
positive part of the error at a cut controls the sum of absolute
mean errors over a partition tree. At each scale disjoint intervals
use independent masks. Averaging over the positions of the cuts
then replaces the variance problem by a problem about the
frequencies of short input words. This is the step that transfers
uniqueness to a statement about deterministic inputs.
\item \emph{An input position known to an observer of the word
and trace.} Two posterior embeddings of the same trace place
this position within a tight random distance of one another.
The proof in Section~\ref{main:align} pays for dependence across
neighboring blocks using a telescoping sum of entropy differences.
The resulting ability to estimate the mask forces a strictly
positive improvement over the elementary composition comparison.
This observer appears only in the proof of the capacity inequality.
\end{enumerate}

For coding we split into blocks of order $n^{3/5}$. Revealing
their separate traces strengthens the converse. Trying all trace
divisions costs $o(\sqrt n)$ bits in the direct part. The Gaussian
limit applies under the independent mask with the input word
fixed. We first use that limit on count intervals of positive
asymptotic probability, then compare each exact count with nearby
intervals on either side. An estimate only for typical random
codewords would leave a gap in the converse, and a new code for
each count would leave a gap in the random-count theorem.

The reader interested in the coding step alone can start with
the row bounds \eqref{var:row}, the conditional variance result in Theorem~\ref{var:variance}, the derivative formula \eqref{var:deriv} and
the strict inequality \eqref{main:derstrict}, then proceed to
Section~\ref{code:rows}. The sparse-input theorem in
Section~\ref{stat:section} and the positive residual argument
of Section~\ref{main:positiveSec} can each be read independently
of the later operational proofs.

\section{The stationary input and the information in a change of source}
\label{stat:section}

An input distributed according to an optimal stationary law will serve two
different purposes. It supplies a distribution of good finite words, and its
local frequencies will be the same ones forced on \emph{every} sequence of
good words in the variance argument. For the second purpose, existence of
an optimal law leaves a problem. Two optimal laws might disagree on a single
short word, leading to different limits for a sum of local contributions
to the variance.

We prove uniqueness even after adding a finite-window reward to the
information rate. The mechanism is easiest to see if one imagines a long
segment of one optimal source followed by a long segment of a second.
Randomizing the location of the change over a range of order $n$ could
convey $\log n$ bits. The survivor count fluctuates on the scale $\sqrt n$,
leaving about half of those bits. The receiver still has to find the change
in the unsegmented trace. We show that this last cost is $o(\log n)$, even
with no prescribed rate in the ergodic theorem. Repeating the change a fixed
number of times contradicts a finite-block upper bound.

The coefficient $1/2$ has a second interpretation. For long-range rewards
we obtain a uniqueness criterion in terms of the cost of crossing a block
boundary. We give an example at the limiting coefficient with two ergodic
maximizers. This part can be read separately from the fluctuation argument.

\subsection{A variational formula with explicit boundary errors}

Fix $0<p<1$ and put $q=1-p$. Subscripts in bounds such as $O_p(1)$
indicate parameters on which deterministic constants may depend.
Write $W_n=W_{n,p}$. If $e(x,y)$ counts
increasing embeddings of $y$ in $x$, then
\[
 W_n(y\mid x)=e(x,y)p^{|y|}q^{n-|y|},\qquad |y|\le n.
\]
The empty word has one embedding. The receiver knows $|y|$ since it is a
function of $y$. Put
\[
 I_n(P)=I(P,W_n)=I(X;Y),\qquad
 H_n=H(\operatorname{Bin}(n,p)),\qquad X\sim P,\quad Y\mid X\sim W_n.
\]
For the empty input take $I_0=H_0=0$. We use two bounds on $H_n$,
\begin{equation}\label{stat:countentropy}
 H_n\le \log(n+1),\qquad H_n\le
 \tfrac12\log\!\big(2\pi e(npq+1/12)\big).
\end{equation}
For the second add an independent uniform variable on $[-1/2,1/2]$ to the
count. The density is constant on disjoint unit intervals up to endpoints,
so its differential entropy equals the count entropy. Comparison with the
Gaussian of the same mean and variance, by nonnegativity of relative
entropy, gives the claimed bound. Also $H_{n+1}\ge H_n$ by conditioning
the sum on its last summand.

Let $\mathcal S$ be the set of shift-invariant probability measures on
$\{0,1\}^{\mathbb Z}$, with the topology of convergence of all finite
marginals. Use $S$ for the left shift, $\mu_n$ for the distribution of
$X_1^n=(X_1,\ldots,X_n)$, and $\mu f$ for integration. We use the same
notation when $f$ depends only on the positive coordinates. The space
$\mathcal S$ is compact and metrizable. Indeed any sequence has a diagonal
subsequence converging on every cylinder. The limiting cylinder
probabilities are consistent and invariant, hence define a stationary law.
Continuous functions on the sequence space can be uniformly approximated
by functions on finitely many coordinates.

\begin{lemma}\label{stat:affine}
For every $\mu\in\mathcal S$ the limit
\[
 J_p(\mu)=\lim_{n\to\infty} n^{-1}I_n(\mu_n)
         =\inf_{n\ge1} n^{-1} I_n(\mu_n)
\]
exists. It is jointly upper semicontinuous in $(p,\mu)$ and affine in $\mu$.
\end{lemma}

\begin{proof}
Separate two adjacent blocks of lengths $a,b$ at the output. Their traces
$Y_1,Y_2$ are independent conditional on both input blocks and each depends
only on its own block. Consequently for any joint input law,
\[
 I(X_1^{a+b};Y_1Y_2)\le I(X_1^{a+b};Y_1,Y_2)
 = I(X_1^a;Y_1)+I(X_{a+1}^{a+b};Y_2)-I(Y_1;Y_2),
\]
where juxtaposition of traces on the left means concatenation.
Stationarity now gives subadditivity. Dividing a long interval into pieces
of length $a$ and a remainder gives a limsup at most $I_a(\mu_a)/a$, which
proves the formula. Each term of the infimum is continuous by the finite
entropy formula with $0\log 0=0$. For a finite mixture generated by a label
$D$ followed by $X$ and then $Y$, the difference
$I(X;Y)-I(X;Y\mid D)=I(D;Y)$ lies between zero and $H(D)$. Division by
the input length proves affinity.
\end{proof}

For a real function $f$ of $r\ge 1$ consecutive bits, read from coordinate
one onward, let
\[
 \begin{split}
 s_n(x)&=\sum_{i=1}^{n-r+1} f(x_i,\ldots,x_{i+r-1}),\qquad
 B=(r-1)\|f\|_\infty,\\
 M_n(f)&=\max_P\{I_n(P)+\mathbb E_P s_n\},\\
 A_p(f)&=\max_{\mu\in\mathcal S}\{J_p(\mu)+\mu f\}.
 \end{split}
\]
Empty sums vanish. We also write $J$ and $A$ when $p$ is fixed. Each
maximum exists by compactness and upper semicontinuity. The stationary
maximum exists equally for continuous $f$.

\begin{proposition}[Finite-window bounds]\label{stat:window}
For every $n\ge1$,
\begin{equation}\label{stat:sandwich}
 n A_p(f)-B\ \le\ M_n(f)\ \le\ n A_p(f)+H_n+B .
\end{equation}
\end{proposition}

\begin{proof}
For the marginal of a stationary maximizer, information is at least $nJ_p$
and the expected sum equals $(n-r+1)_+\,\mu f$. This proves the first
inequality. For the other direction, concatenate independent blocks with
common law $P$ on $n$ bits in both directions. Translate the partition by a
uniform independent phase in $\{0,\ldots,n-1\}$. The resulting law $\rho$
is stationary because a one-step shift cycles the phases and a whole-block
shift preserves the product law. The reward at a uniform site averages
over all $n$ starting positions. At most $r-1$ positions in each block
require symbols beyond the block. Thus
\begin{equation}\label{stat:phase}
 n\rho f\ge \mathbb E_P s_n-B,\qquad
 n J_p(\rho)\ge I_n(P)-H_n .
\end{equation}
To see the information inequality, consider an interval of length $t>2n$
at a fixed phase. It contains $m=t/n+O(1)$ whole blocks and at most two
end fragments. Separated traces give information at least $mI_n(P)$ by
independence at this phase. Supplying all the trace lengths costs at most
$(m+2)H_n$ by subadditivity of entropy and monotonicity of $H_n$.
The loss from concatenating the traces is bounded by this cost since the
lengths and concatenation determine the list. These bounds hold uniformly
over phases. Moreover the phase, input and concatenated trace form a
Markov chain in this order, so unconditional information is at least its
conditional counterpart averaged over the phase. Divide by $t$ and send
$t$ to infinity. Combining the two bounds in \eqref{stat:phase} and
maximizing over $P$ proves \eqref{stat:sandwich}.
\end{proof}

The next identification is the classical synchronization-channel
capacity formula of Dobrushin \cite{Dob} in this setting. For the
stationary formulation see also \cite[arXiv version, Theorem 2.1 and Lemma 2.2]{KM}.
We include the coding argument to make explicit where the decoder pays
for missing boundaries.

\begin{proposition}\label{stat:capacity}
For vanishing average error in the independent deletion experiment,
\[
 C(p)=A_p(0)=\lim_{n\to\infty}M_n(0)/n,\qquad
 n C(p)\le I_n(\mu_n)\le M_n(0)\le n C(p)+H_n
\]
for every stationary maximizer $\mu$ at zero reward.
\end{proposition}

\begin{proof}
The finite comparisons follow from Lemma~\ref{stat:affine} and
Proposition~\ref{stat:window} with $A_p(0)$ in place of $C(p)$. For a
uniform message of size $M$, conditioning on the error flag leaves at most
$\epsilon\log M$ bits on average after observation of the decoded message,
apart from at most one bit for the flag. Thus data processing gives
$(1-\epsilon)\log M\le 1+M_n(0)$.

For the opposite inequality fix $n$, a block law $P$, and $\eta>0$.
Use independent random words, each made of $m$ independent $P$-blocks
followed by a deterministic suffix of length $a<n$ to fill out a prescribed
total $mn+a$. Write $Q=PW_n$. For each observed trace try all divisions
into $m$ pieces of lengths at most $n$ and a suffix of length at most $a$.
A message is eligible if for some such division with $Q(y_i)>0$ on the
first $m$ pieces,
\[
 \prod_{i=1}^m \frac{W_n(y_i\mid x_i)}{Q(y_i)}
       \ \ge\ 2^{m(I_n(P)-\eta)}.
\]
Here $x_i$ is the candidate's $i$th block. Decode if there is exactly one
eligible message. On the true division the logarithms are independent
with mean $I_n(P)$ and finite variance, so the true message fails the
test with probability tending to zero. Given the observed trace and true
message index, any other codeword is independent of the trace. For each
division tested, the displayed product has mean one over that codeword.
A union bound over messages and at most $n(n+1)^m$ divisions bounds the
remaining error by
\[
 (M-1)n(n+1)^m\,2^{-m(I_n(P)-\eta)} .
\]
For any positive rate below $(I_n(P)-\eta-\log(n+1))/n$ this tends to
zero, and some deterministic code realizes at most the average error.
Maximize over $P$ and then let $n$ increase. This proves achievability
whenever $A_p(0)>0$, and rate zero is always available.
\end{proof}

\subsection{Stationary thinning and mixing in survivor time}

For $\rho\in\mathcal S$, take an independent two-sided Bernoulli mask and
condition on retaining coordinate zero. Enumerate retained sites in
increasing order as $(T_i)_{i\in\mathbb Z}$ with $T_0=0$. Define
\[
 \mathcal T_p\rho=\mathcal L((X_{T_i})_{i\in\mathbb Z}).
\]
The gaps $T_{i+1}-T_i$ are independent of $X$ and of each other, with
probabilities $p q^{j-1}$ for $j\ge1$. Conditional on all the gaps, a
translation of the input by $T_i$ preserves its law. Reindexing the gaps
therefore proves stationarity in survivor time. Two successive independent
thinnings with parameters $p,t$ retain exactly those initial sites selected
in both stages. With site zero fixed at each stage this proves
\begin{equation}\label{stat:semi}
 \mathcal T_t\mathcal T_p=\mathcal T_{tp}.
\end{equation}
The same forward law starting at survivor number zero arises if we begin
at the first retained symbol at or after a fixed left endpoint. In fact the
waiting time to that symbol is independent of subsequent geometric gaps
and of the whole input. On the other side the last survivor at or before
a fixed right endpoint gives the corresponding backward law. Both
statements continue to hold at an input endpoint chosen independently
of the input and mask. These observations apply to half-lines. A finite
trace agrees with the half-line sample until it runs out, and conditioning
on its length can change the distribution of the symbols observed.

For locating a boundary we will need only ergodicity of the survivor
process. Randomness of the gaps gives a stronger conclusion for every
interior parameter.

\begin{proposition}\label{stat:mix}
If $\rho$ is ergodic and $0<p<1$, the stationary law
$\sigma=\mathcal T_p\rho$ is mixing of all orders. For any fixed number
$d$ of measurable events $E_1,\ldots,E_d$ and increasing integers $u_i$,
\[
 \sigma\Big(\bigcap_{i=1}^d S^{-u_i}E_i\Big)
 \ \longrightarrow\ \prod_{i=1}^d \sigma(E_i)
 \quad\text{as }\min_{i<d}(u_{i+1}-u_i)\longrightarrow\infty.
\]
\end{proposition}

\begin{proof}
On $L^2(\rho)$ write $Uh=h\circ S$ and define the contraction
\[
 D=\sum_{j=1}^\infty p q^{j-1}U^j .
\]
We claim that $D^m h\to \rho h$ in $L^2$. Let $a_{m,j}$ be the distribution
of the sum of $m$ geometric gaps, extended by zero to all integers below
$m$. For $j\ge m$,
\[
 a_{m,j}=\binom{j-1}{m-1}p^m q^{j-m},\qquad
 \frac{a_{m,j+1}}{a_{m,j}}=\frac{qj}{j-m+1}.
\]
The ratio is nonincreasing in $j$, so the distribution is unimodal.
Its largest mass tends to zero. Indeed, expanding the characteristic
function and integrating against $e^{-ijv}$ on $[-\pi,\pi]$ gives
\[
 a_{m,j}\le\frac1{2\pi}\int_{-\pi}^{\pi}
     \left|\frac{p e^{iv}}{1-q e^{iv}}\right|^m\,dv\ \longrightarrow\ 0
\]
by bounded convergence, since the modulus is below one off zero.
Consequently
\[
 \|D^m(I-U)\|_{2\to2}
 \le \sum_j|a_{m,j}-a_{m,j-1}|=2\max_j a_{m,j}\longrightarrow0.
\]
The orthogonal complement of the range of $I-U$ consists of the fixed
vectors of $U^*=U^{-1}$. By ergodicity these are the constants, as seen
by taking level sets. Thus differences $(I-U)h$ are dense in the
mean-zero subspace. Contraction extends convergence to that subspace,
and $D$ fixes constants. This proves the claim.

Consider first functions $g_i$ of survivor symbols at a single site and
write $G_i h(x)=g_i(x_0)h(x)$ for multiplication operators. The expectation
of their product at the ordered indices is
\[
 \int G_1 D^{u_2-u_1}G_2\cdots D^{u_d-u_{d-1}}G_d\mathbf1\,d\rho .
\]
This follows by conditioning successively on independent gaps, starting
with the first site at coordinate zero by stationarity. An indicator of a
specified word in survivor time replaces $G_i$ by the fixed product
$G_{i,1}D G_{i,2}\cdots D G_{i,r_i}$ for its $r_i$ symbols, with the next
power of $D$ counting the gap from its last site to the next starting
site. Once the words are disjoint all these powers tend to infinity.
Read the product from the right. If $h_m\to h$ in $L^2$ and $k_m\to\infty$,
then
\[
 \|D^{k_m}h_m-\rho h\|_2
 \le\|h_m-h\|_2+\|D^{k_m}h-\rho h\|_2\to0 .
\]
Each multiplication is bounded. Induction therefore replaces each
intervening power by projection onto constants and yields the product
of the separate word probabilities. Finite unions give the result for
cylinder events. Approximation in measure by cylinder events completes
the proof since the error for the intersection is bounded by the sum of
the individual errors, uniformly over translations.
\end{proof}

\begin{example}
The uniform law on the two translates of the alternating sequence is
ergodic and periodic. After thinning, a change of symbol requires an odd
gap, which has probability $p/(1-q^2)=1/(2-p)$. The resulting chain mixes.
The signs of the centered correlations alternate even though
their absolute values tend to zero. As $p$ tends to one, the nontrivial
eigenvalue $-p/(2-p)$ tends to $-1$. This example illustrates why the
mixing conclusion refers to the survivor clock and to $p<1$.
\end{example}

\subsection{Quantitative inversion of thinning}

Even after periodic information has been attenuated, the stationary
survivor law identifies the input. We give an estimate in a metric
allowing errors that increase with window length. For $0<\theta<1$ put
\[
 d_\theta(\rho,\rho')=
 \sup_{r\ge1}\theta^{r-1}\|\rho_r-\rho'_r\|_{\rm TV},
 \qquad \|P-Q\|_{\rm TV}=\tfrac12\sum_x|P(x)-Q(x)|.
\]
This metric lies in $[0,1]$ and induces the finite-marginal topology on
$\mathcal S$. In one direction each marginal is bounded by a fixed
multiple of the metric. In the other, the tail beyond any $r$ is at most
$\theta^r$.

\begin{theorem}[Inverse estimate]\label{stat:inject}
For $0<p,\theta<1$ one has
\begin{equation}\label{stat:forward}
 d_\theta(\mathcal T_p\rho,\mathcal T_p\rho')
 \le d_{1-p+p\theta}(\rho,\rho').
\end{equation}
Choose a positive integer $m$ so large that $t=p^{1/m}$ satisfies
$\lambda=t\theta-(1-t)>0$, and set $\gamma=\log\theta/\log\lambda$.
Then $0<\gamma<1$ and
\begin{equation}\label{stat:inverse}
 d_\theta(\rho,\rho')\le
 d_\theta(\mathcal T_p\rho,\mathcal T_p\rho')^{\gamma^m}.
\end{equation}
In particular $\mathcal T_p$ is injective on all stationary laws.
\end{theorem}

\begin{proof}
For \eqref{stat:forward}, the $r$ observed symbols span $1+Z$ input
positions, where $Z$ is the sum of $r-1$ independent geometric gaps. For
$\eta=q+p\theta$ the variation distance on these symbols given the
gaps is at most $\eta^{-Z}d_\eta(\rho,\rho')$ by marginalization. The
averaging weights agree for both laws and
$\mathbb E\eta^{-Z}=(p/(\eta-q))^{r-1}=\theta^{1-r}$, proving the claim.

For the other direction first consider thinning with parameter $t$ and put
$u=1-t$. Fix $a+1$ positions starting at zero. For a vector
$j=(j_1,\ldots,j_a)$ of positive integer gaps let $U(j)$ be the
\emph{probability vector} of the $a+1$ input symbols there. Write $V(h)$
for the corresponding vector at gaps $h$ in survivor time. For $a\ge1$,
independent geometric sums give
\begin{equation}\label{stat:geom}
 V(h)=\sum_{j_i\ge h_i}U(j)\prod_{i=1}^a
     \binom{j_i-1}{h_i-1} t^{h_i}u^{j_i-h_i}.
\end{equation}
We only need the inverse at consecutive positions. Writing
$|h|=\sum_i h_i$, it takes the form
\begin{equation}\label{stat:series}
 U(1,\ldots,1)
  = t^{-a}\sum_{h_i\ge1}(-u/t)^{|h|-a} V(h).
\end{equation}
Indeed $\lambda>0$ implies $u/t<1$ and the sum of the absolute scalar
weights is finite. Substitution of \eqref{stat:geom} and regrouping are
therefore valid even coordinatewise in absolute value. The coefficient
of $U(j)$ is a product of factors
\[
 \sum_{h=1}^{j_i}\binom{j_i-1}{h-1}
      (-u)^{h-1}u^{j_i-h},
\]
equal to one if $j_i=1$ and zero otherwise. This proves the formula.
The case $a=0$ is just preservation of the one-site marginal.

Write $D_* = d_\theta(\mathcal T_t\rho,\mathcal T_t\rho')$.
The vector $V(h)$ is obtained by marginalizing a window of length
$1+|h|$. Its distance from its counterpart for $\rho'$ is at most
$\theta^{-|h|}D_*$. Taking half the $\ell^1$ norm of the difference
in \eqref{stat:series} thus bounds the input distance on $a+1$ sites by
\[
 D_*\,t^{-a}\theta^{-a}
 \left(\sum_{b\ge0}(u/(t\theta))^b\right)^a
 =D_*\,\lambda^{-a}.
\]
Thus $d_\lambda(\rho,\rho')\le D_*$. Since each variation distance $z$ is
at most one and $\theta=\lambda^\gamma$, we have
$\theta^a z\le(\lambda^a z)^\gamma$. Taking the supremum proves
$d_\theta(\rho,\rho')\le D_*^\gamma$. Iteration using
\eqref{stat:semi} proves \eqref{stat:inverse}.
\end{proof}

\begin{corollary}\label{stat:separate}
If $\|\rho_r-\rho'_r\|_{\rm TV}\ge b>0$ and
$c=(\theta^{r-1} b)^{1/\gamma^m}$, there is a word of length at most
$R$ with survivor probabilities differing by at least $2^{1-R}c$,
for any $R$ satisfying $\theta^R<c$.
\end{corollary}

\begin{proof}
The survivor distance is at least $c$ and its tail for lengths above $R$
is strictly smaller. Some length at most $R$ therefore has variation
distance at least $c$. At that length the sum of absolute probability
differences is at least $2c$ on at most $2^R$ words.
\end{proof}

The bound controls the length and separation of a distinguishing statistic.
It makes no assertion about the number of consecutive observations needed
for its empirical frequency to be accurate. That distinction matters in
the next step.

\subsection{Locating a change of source from a single trace}

For a word $w$ of length $r$ and a string $z$ of length $t\ge r$, put
\[
 F_w(z)=\frac{1}{t-r+1}
   \sum_{i=1}^{t-r+1}\mathbf1\{z_i^{i+r-1}=w\}.
\]
We count occurrences in chronological order on both sides of a boundary,
including when the left-hand interval is grown toward the past.

We use almost-sure averaging in both time directions.
For an invertible ergodic shift preserving the probability law $\sigma$, the averages
of a bounded real function $h$ in either time direction tend almost surely
to $\sigma h$. This is the bounded ergodic case of the pointwise ergodic
theorem \cite{stat:Bir}. Here is a short proof. The forward limsup is
invariant since shifting changes the average by $O(1/n)$, so it equals
a constant almost surely. If this constant exceeds $\sigma h$, choose $a$
strictly between them, put $g=h-a$, and define
\[
 B_M=\{x:\ \textstyle\sum_{j=0}^{k-1}g(S^j x)\le0
               \text{ for all }1\le k\le M\}.
\]
Then $\sigma(B_M)\to0$. Traverse a trajectory of length $N$, taking
a piece of length at most $M$ with positive sum whenever outside $B_M$,
one site whenever in $B_M$, and stopping when fewer than $M$ sites remain.
The total sum is at least
$-\|g\|_\infty(M+\sum_{j=0}^{N-1}\mathbf1_{B_M}(S^j x))$.
Integrate, divide by $N$, let $N\to\infty$, and then let $M\to\infty$.
This gives $\sigma g\ge0$, a contradiction. Apply the same proof to
$-h$ and to the inverse shift. For the frequency $F_w$ the possible
difference between counting starts and counting ends is confined to the
fixed number of sites at the edges.

\begin{lemma}[Entropy of a cut]\label{stat:cut}
Let $\rho,\rho'$ be distinct ergodic stationary input laws. Draw independent
two-sided samples of these laws with independent masks. Take consecutive
input segments of lengths $L,L'$ from the respective samples, starting at
coordinate one in each. The pair of lengths is independent of the samples
and masks. Its two coordinates may be dependent. Suppose
\[
 4n\le L\le 5n,\qquad 4n\le L'\le c_0 n
\]
for a fixed $c_0\ge4$. Denote the corresponding survivor counts by $K,K'$.
Observe the concatenation $Y$ of the two traces, possibly followed by any
further string. Then
\[
 H(K\mid Y)=o(\log n),
\]
uniformly over such length laws and continuations.
\end{lemma}

\begin{proof}
By Theorem~\ref{stat:inject} and Proposition~\ref{stat:mix} the two survivor
laws are distinct and ergodic. Choose a word $w$ of length $r$ with different
probabilities and disjoint open intervals $D,D'$ containing these respective
probabilities. Define
\[
 \mathcal K_n=[7pn/2,11pn/2]\cap\mathbb Z,\qquad b_n=\lfloor 3pn\rfloor .
\]
The event $K\in\mathcal K_n$, $K'\ge b_n$ has probability $1-O(1/n)$.
Indeed, for each allowed pair of lengths the means have distances at
least $pn/2$ and $pn$ respectively from the relevant failure boundaries
and the variances are $O(n)$.

Fix $\epsilon>0$. By the backward and forward averaging statements there
is an integer $T\ge r$, independent of $n$, such that except on an event
of probability at most $\epsilon$ both of the following hold for every
$t\ge T$.
\begin{itemize}
\item The last $t$ survivors at or before input position $L$ of the first
two-sided sample have frequency $F_w$ in $D$.
\item The first $t$ survivors at or after position one of the second sample
have frequency $F_w$ in $D'$.
\end{itemize}
Indeed, each probability of some failure at $t\ge T$ tends to zero by
almost-sure convergence. Conditional on the input lengths the two half-line
samples have the laws described above. This applies before imposing the
survivor count bounds. We intersect the frequency and count events by a
union bound, which requires no independence between them.

For a candidate cut $k\in\mathcal K_n$ require at least $b_n$ symbols on
both sides and require
\[
 F_w(Y_{k-t+1}^{k})\in D,\qquad
 F_w(Y_{k+1}^{k+t})\in D'\qquad(T\le t\le b_n).
\]
Use the first passing cut as $\widehat K(Y)$, with a deterministic default
if there is none. For large $n$ the true cut passes on the intersection
above. Two passing cuts $k<l$ have $l-k<T$. Otherwise the intervening
string $Y_{k+1}^l$ has length between $T$ and $b_n$ because
$l-k\le2pn$. It must then have frequency in both disjoint intervals.
This also explains why an arbitrary continuation cannot spoil the argument.
Writing $E=\{|\widehat K-K|\ge T\}$ gives
\[
 \begin{split}
 \Pr(E)&\le\epsilon+O(1/n),\\
 H(K\mid Y)&\le 1+\log(2T+1)+\Pr(E)\log(5n+1).
 \end{split}
\]
Encode the flag of $E$ first, and then either the discrepancy or the count.
Divide by $\log n$, take a limsup and let $\epsilon$ decrease to zero.
\end{proof}

\subsection{The information gained by switching}

The following comparison isolates the gain from random changes in source.
It involves no optimizing assumption.

\begin{lemma}\label{stat:switch}
Fix a positive integer $m$ and two distinct stationary ergodic laws.
Alternate these laws over $m+1$ independent samples with respective
lengths $L_i$. Take $L_1,\ldots,L_m$ independently uniform on the integers
in $[4n,5n]$, and let
\[
 N=5(m+1)n,\qquad L_{m+1}=N-\sum_{i=1}^m L_i\in[5n,(m+5)n].
\]
Lengths are chosen independently of the samples and masks. Write $\rho_i$
for the type of sample $i$, $X$ for the resulting $N$-word and $Y$ for its
unsegmented trace. Then
\begin{equation}\label{stat:gain}
 I(X;Y)\ge
 \sum_{i=1}^{m+1}\mathbb E[L_i]J_p(\rho_i)
              +\tfrac m2\log n-o(\log n).
\end{equation}
\end{lemma}

\begin{proof}
Let $L$ be the vector of input lengths, $Z$ the list of traces and
$K$ their vector of counts. For each $1\le i\le m$ delete the first
$\sum_{j<i}K_j$ symbols of $Y$ to give a suffix $Y^{(i)}$. This suffix
is a function of $(Y,K_1,\ldots,K_{i-1})$ and begins with the two
segments required in Lemma~\ref{stat:cut}. Hence
\[
 H(K_i\mid Y,K_1,\ldots,K_{i-1})\le H(K_i\mid Y^{(i)})=o(\log n).
\]
This use of the lemma concerns the unconditional suffix law. There is no
need for an estimate for every value of the previous counts. The last
count is determined by the total and its predecessors. The chain rule
therefore gives $H(K\mid Y)=o(\log n)$ for fixed $m$.

For $i\le m$ the unconditional count has maximum point probability at most
$1/(p(n+1))$. For every $k\ge0$,
\[
 \sum_{\ell=k}^\infty\binom{\ell}{k}p^k q^{\ell-k}=p^k(1-q)^{-k-1}=1/p
\]
by the power series for the negative binomial distribution. Restricting
this sum to the allowed lengths and dividing by $n+1$ gives the bound.
It follows that $H(K_i)\ge\log(p(n+1))$. By \eqref{stat:countentropy},
$H(K_i\mid L_i)\le\tfrac12\log n+O_p(1)$. The first $m$ pairs
$(L_i,K_i)$ are independent, because given all lengths the masks on the
blocks are independent and the first $m$ count laws use only the
corresponding lengths. Thus
\[
 I(L;K)\ge I(L_1^m;K_1^m)
   =\sum_{i=1}^m I(L_i;K_i)\ge\tfrac m2\log n-O_{p,m}(1).
\]
Conditional on $X$, the output $Y$ has law $W_N(\cdot\mid X)$ independently
of the partition. Since $Z$ and $(Y,K)$ determine each other,
\[
 \begin{split}
 I(X;Y)&=I(L,X;Y)\\
       &\ge I(L,X;Z)-H(K\mid Y)\\
       &\ge I(L;K)+I(X;Z\mid L)-H(K\mid Y).
 \end{split}
\]
Conditional on $L$ the block channels have independent inputs and masks,
so $I(X;Z\mid L)=\sum_i\mathbb E[I_{L_i}((\rho_i)_{L_i})]$. Apply
Lemma~\ref{stat:affine} term by term to finish.
\end{proof}

\subsection{Uniqueness and a logarithmic boundary condition}

Here we extend the objective to a continuous reward $g$ on one-sided
sequences, evaluated on the positive coordinates. For $j\ge1$ define
\[
 v_j(g)=\sup\{|g(x)-g(x')|:x_1^j=(x')_1^j\},\qquad
 b_g(n)=\sum_{j=1}^n v_j(g).
\]
The sequence $v_j$ decreases to zero by continuity and compactness.
The sum $b_g(n)$ measures how much the total reward evaluated at $n$
successive starts can change when one replaces the entire future beyond
that interval. For a window of width $r$, $b_g(n)\le2(r-1)\|g\|_\infty$.

For the ordinary entropy objective, logarithmic variation conditions on
partial sums appear in the theory of uniqueness of equilibrium states,
including Pavlov's specification results and discussion of the double
Hofbauer example \cite[Theorems 1.2 and 1.9]{stat:Pav}. Here the functional
$J_p$ involves a noisy observation with random length. We give both the
uniqueness argument and a matching example for this functional. The
normalization of the logarithm matters in the coefficient.

\begin{theorem}\label{stat:unique}
For every $0<p<1$ and every continuous one-sided reward $g$ satisfying
\begin{equation}\label{stat:threshold}
 \liminf_{n\to\infty}\frac{b_g(n)}{\log n}<\frac12 ,
\end{equation}
there is a unique stationary law $\mu_{p,g}$ maximizing
$J_p(\rho)+\rho g$. It is ergodic. In particular this holds for every
finite-window reward of arbitrary magnitude, including zero.
\end{theorem}

\begin{proof}
The maximizing set is a nonempty compact face of $\mathcal S$ by
Lemma~\ref{stat:affine}. We detail how to obtain ergodic maximizers if
the face is nontrivial. Choose a cylinder with two different probabilities
on it, and take separately the sets maximizing and minimizing that
probability within the face. These are disjoint nonempty compact faces
of $\mathcal S$. Starting in either, enumerate all cylinders and
successively restrict to the face maximizing the probability of the next
cylinder. Compactness gives a nonempty intersection and equality of all
cylinder probabilities makes it a singleton. This singleton is extreme
in $\mathcal S$. An invariant event of intermediate probability would
decompose its law into the two distinct invariant conditional laws, so
the point is ergodic. The same reasoning applies directly if the original
face is a singleton.

For a finite word $x$ of length $l$ define its guaranteed reward by
\[
 R_l(x)=\min_{z:\,z_1^l=x}\ \sum_{j=0}^{l-1} g(S^j z).
\]
The minimum exists on the compact cylinder. In this formula $S$ acts on
the one-sided sequence $z$. The range of the sum on the cylinder is at
most $b_g(l)$ since $l-j$ positions are specified at start $j+1$. Thus
\[
 \mathbb E_{\rho_l}R_l\ge l\rho g-b_g(l),\qquad
 R_{a+b}(xy)\ge R_a(x)+R_b(y)\quad(|x|=a,\ |y|=b).
\]
The second inequality follows by evaluating the two sums on any common
extension. In the independent block construction of \eqref{stat:phase},
every future beyond a block gives at least its guaranteed reward. Therefore,
for every law $P$ on words of length $N$,
\begin{equation}\label{stat:guarantee}
 I_N(P)+\mathbb E_P R_N\le N A_p(g)+H_N.
\end{equation}

Suppose two distinct ergodic maximizers exist and use them in
Lemma~\ref{stat:switch}. Conditional on the lengths, superadditivity of
$R$ gives an expected reward at least
$\sum_i (L_i\rho_i g-b_g(L_i))$. Averaging and using \eqref{stat:gain}
gives
\[
 I(X;Y)+\mathbb E R_N(X)
 \ge N A_p(g)+\tfrac m2\log n-(m+1)b_g((m+5)n)-o(\log n).
\]
Choose $\beta$ strictly between the liminf in \eqref{stat:threshold} and
$1/2$, then choose a fixed $m$ with $m/2-(m+1)\beta>1/2$. Take integers
$u\to\infty$ with $b_g(u)\le\beta\log u$ and set
$n=\lfloor u/(m+5)\rfloor$. Along this sequence
$b_g((m+5)n)\le\beta\log n+O_m(1)$ by monotonicity. The last display
contradicts \eqref{stat:guarantee} because
$H_N\le\tfrac12\log n+O_{p,m}(1)$. Thus the face is a singleton.
\end{proof}

\begin{corollary}\label{stat:symmetry}
The capacity-achieving stationary law $\mu=\mu_{p,0}$ is invariant under
bit complementation and time reversal. Its one-site marginal is fair, and
\[
 0<C(p)<p .
\]
\end{corollary}

\begin{proof}
Both transformations preserve stationarity and every finite-block mutual
information, since the same transformations of the trace are bijections
and the mask is invariant under reversal. Uniqueness gives both symmetries.
If $C(p)=0$, both constant inputs would be maximizers. For the upper
bound, the length is independent of the input, so
$I_n(P)\le \mathbb E |Y|=np$. Equality for $n=2$ would require equality
at every length with positive probability. The event of two survivors
would force the uniform input on four words. Given one survivor, that
input produces a fair output with conditional entropy given the input
equal to $1/2$ bit, from the two nonconstant words. This rules out
equality. Compactness now gives $C(p)\le M_2(0)/2<p$.
\end{proof}

\subsection{Sharpness of the coefficient via a penalty on runs}

A single long constant run can be used to send information by varying
its length. The following estimate prices this possibility even if every
run boundary is supplied to the receiver in survivor coordinates. Define
\[
 a(l)=\tfrac12\log l+2\log(1+\log l),\qquad l\ge1 .
\]

\begin{lemma}\label{stat:run}
There is a probability law $Q$ on the nonnegative integers and a finite
constant $c_p$ such that
\[
 D(\operatorname{Bin}(l,p)\Vert Q)\le a(l)+c_p\qquad(l\ge1).
\]
\end{lemma}

\begin{proof}
Take
\[
 Q(k)=\frac{1}{Z(k+1)(1+\log(k+1))^2},\qquad k\ge0 .
\]
The normalizing sum $Z$ is finite by grouping $k+1$ into dyadic
intervals, each group contributing at most $1/(j+1)^2$ for
$2^j\le k+1<2^{j+1}$. For $0\le k\le l$,
\[
 -\log Q(k)\le \log Z+\log l+2\log(1+\log l)+3
\]
by $l+1\le2l$ and $1+\log(l+1)\le2(1+\log l)$.
On the other hand the largest binomial mass is at most $C_p/\sqrt l$.
To see this, extract each coefficient of $(q+p e^{iv})^l$ by Fourier
integration and bound its absolute value by
\[
 \frac1{2\pi}\int_{-\pi}^\pi(1-4pq\sin^2(v/2))^{l/2}\,dv
 \ \le\ \frac1{2\pi}\int_{\mathbb R}
     \exp(-2lpq\,v^2/\pi^2)\,dv .
\]
Here $\sin(|v|/2)\ge |v|/\pi$ on the original integration range.
The entropy is therefore at least $\tfrac12\log l-\log C_p$. Subtract
this from the cross-entropy bound to obtain the result, taking $C_p\ge1$.
\end{proof}

\begin{theorem}\label{stat:sharp}
For each $0<p<1$ there exists a continuous one-sided reward $g$ with
\[
 \lim_{n\to\infty}\frac{b_g(n)}{\log n}=\frac12
\]
whose stationary maximizing laws are exactly the mixtures of the two
constant sequences.
\end{theorem}

\begin{proof}
Choose a constant $c>c_p+1$ also larger than $a(2)-a(1)$. Write
$D(0)=0$ and $D(l)=c+a(l)$ for $l\ge1$ in this proof, and put
$d_j=D(j)-D(j-1)$. The $d_j$ are positive and nonincreasing to zero.
Indeed $a$ is increasing and concave on $[1,\infty)$ by composition of
increasing concave logarithms, its derivative tends to zero, and $d_1=c$
dominates $d_2$. For a one-sided sequence $x$ write $\ell(x)$ for the
length of its initial constant run, possibly infinite. Define
\[
 g(x)=-d_{\ell(x)},\qquad d_\infty=0 .
\]
At a finite initial run length the function is locally constant. At the
two constant sequences continuity follows from $d_j\to0$. Two sequences
agreeing on $j$ bits either share an already completed initial run, or
both have initial run lengths at least $j$. Their reward difference is
at most $d_j$, attained by lengths $j$ and $\infty$. Thus
\[
 b_g(n)=D(n)=c+\tfrac12\log n+2\log(1+\log n).
\]

For any law on length-$n$ inputs, write $R$ for the number of runs,
$L_1,\ldots,L_R$ for their lengths and $B_0$ for the first bit.
The trace is determined by $(R,B_0)$ and the list of survivor counts
$K_i$ in these runs, including zeros. Conditional on $X$, this list has
product law with factors $\operatorname{Bin}(L_i,p)$. Conditional on
$(R,B_0)=(r,b)$, compare the list law to $Q^{\otimes r}$.
The expected relative entropy of the conditional rows to this reference
is the mutual information plus the relative entropy of the average row
to the same reference, by splitting the logarithm. The latter term is
nonnegative. Applying Lemma~\ref{stat:run} and averaging gives
\begin{equation}\label{stat:runbound}
 I_n(P)\le\log(2n)+\mathbb E\sum_{i=1}^R(a(L_i)+c_p).
\end{equation}
This argument allows arbitrary dependence among the run lengths.

Now take the $n$-marginal of a stationary law $\rho$. On every run except
the last, the successive suffix lengths down to the end of that run are
$L_i,L_i-1,\ldots,1$ even if the first run is truncated on the left.
Hence the reward sum there is $-D(L_i)$. On the last run it is
nonpositive, and charging the entire penalty would cost at most $D(n)$
more. It follows that
\[
 n\rho g\le -\mathbb E\sum_{i=1}^R D(L_i)+D(n).
\]
Adding \eqref{stat:runbound}, dividing by $n$ and taking limits, use
$\mathbb E R=1+(n-1)\rho(X_1\ne X_2)$ to obtain
\[
 J_p(\rho)+\rho g\le -(c-c_p)\rho(X_1\ne X_2).
\]
A stationary law having zero probability of a change across one edge
is supported on the two constant sequences, by the countable union over
all edges. Each mixture gives zero reward and at most one bit of information
on any interval, hence rate zero. This proves the characterization.
\end{proof}

The secondary term $2\log(1+\log n)$ comes from a summable reference law
for the survivor count. The example proves sharpness of the leading
coefficient in \eqref{stat:threshold}. It leaves open here what happens
under the more restrictive bound $b_g(n)\le\tfrac12\log n+O(1)$.

\subsection{Pressure and local statistics of nearly optimal inputs}

We return to finite windows. For rewards of different widths we can
extend the shorter by ignoring extra arguments so their stationary
objectives are comparable. In finite blocks the width used in $s_n$ will
always be specified or implicit in the given function. Write
$P_f(b)=A_p(bf)$ and use $F_n$ for the internal sum of $f$ when several
rewards occur in the same formula.

\begin{proposition}\label{stat:pressure}
On any fixed finite-dimensional space of window rewards, $A_p(g)$ is
continuous jointly in $p$ and $g$, and $\mu_{p,g}$ is jointly continuous
in all finite marginals. The differential in the reward variables is
$h\mapsto\mu_{p,g}h$, continuous jointly in $p,g$. In particular
\[
 P_f'(b)=\mu_{p,bf} f,\qquad P_f'(0)=\mu_{p,0} f .
\]
\end{proposition}

\begin{proof}
By \eqref{stat:sandwich}, $M_n(g)/n$ converges to $A_p(g)$ uniformly on
bounded sets of rewards of fixed width, uniformly in $p$. Finite maxima
are continuous since the objective is continuous on the product of the
parameter space and the compact simplex of input laws. This proves
continuity of the limit. If $(p_i,g_i)\to(p,g)$, any subsequential limit of
the corresponding maximizing laws maximizes at $(p,g)$ by joint upper
semicontinuity of $J$ and continuity of the maximum. Uniqueness and
compactness yield convergence. Testing the previous and new maximizers
in each other's objectives gives
\[
 \mu_{p,g}h\ \le\ A_p(g+h)-A_p(g)\ \le\ \mu_{p,g+h}h .
\]
The difference between the two bounds is at most $2\|h\|_\infty$ times
the variation distance of the relevant finite marginals. The latter
tends to zero by the convergence just proved.
\end{proof}

The derivative gives finite certificates of concentration. We state them
for the zero-reward problem, retaining all boundary terms. Set
$u=\mu_{p,0} f$, $B_f=(r-1)\|f\|_\infty$ and, for $b>0$, define
\[
 \omega_f(b)=\max_{\sigma\in\{-1,1\}}
    \frac{P_f(\sigma b)-C(p)-\sigma b u}{b}.
\]
It is nonnegative and tends to zero by Proposition~\ref{stat:pressure}.

\begin{theorem}\label{stat:stability}
If $\eta>0$ and $\omega_f(b)<\eta$, any input law $P$ on $n$ bits
satisfies
\begin{equation}\label{stat:stab}
 \Pr_P\{|F_n/n-u|\ge\eta\}
 \le
 \frac{nC(p)+H_n+b B_f+\log 3-I_n(P)}
      {n b(\eta-\omega_f(b))}.
\end{equation}
In particular the internal frequencies of every fixed list of words
converge in probability to their optimal stationary values under
any sequence of laws with $I_n(P)/n\to C(p)$.
\end{theorem}

\begin{proof}
Partition the inputs into the upper and lower deviation sets and the
remainder. For the conditional input law $P_\sigma$ on a
deviation set of positive probability, with sign $\sigma$, apply
\eqref{stat:sandwich} to $\sigma b f$. This gives
\[
 I_n(P_\sigma)
 \le nC(p)+H_n+b B_f-n b(\eta-\omega_f(b)),
\]
because $\sigma\mathbb E_{P_\sigma}F_n\ge n(\sigma u+\eta)$.
On the remainder use $nC(p)+H_n$. Mixing costs at most the entropy of
the partition label, bounded by $\log 3$, proving \eqref{stat:stab}.
For a word indicator, dividing by the number of internal windows instead
of $n$ changes the statistic by at most $(r-1)/n$ for $n\ge r$.
Use a union bound for a finite list.
\end{proof}

\begin{corollary}[Effective recovery of the optimizer]\label{stat:effective}
Given a computable $p\in(0,1)$, a finite window reward $g$ with computable
entries, and a positive rational tolerance, all probabilities of any
specified finite marginal of $\mu_{p,g}$ can be enclosed in rational
intervals of the requested width by a terminating algorithm. For $g=0$
and a rational word-frequency tolerance $\eta>0$, the algorithm can also
produce $b>0$ with $\omega_f(b)<\eta/2$ for a given word indicator $f$.
\end{corollary}

\begin{proof}
Here a computable real is supplied by a procedure producing arbitrarily
tight rational enclosures. First, $A_p(g)$ has such a procedure.
Choose $n$ using \eqref{stat:sandwich} and $H_n\le\log(n+1)$ to make the
boundary errors divided by $n$ sufficiently small. The finite maximum
can be enclosed by a grid search with an explicit modulus. For clarity,
if two input laws differ by $\delta\le 1/2$ in variation, split off their
coordinatewise common part of mass $1-\delta$. Each is a mixture of
the normalized common law and its own residual law. Revealing the binary
label changes mutual information by at most
$h_2(\delta)=-\delta\log\delta-(1-\delta)\log(1-\delta)$, with zero
terms interpreted continuously. Thus the objectives differ by at most
\[
 h_2(\delta)+\delta n(1+2\|g\|_\infty),
\]
using $0\le I_n\le n$. For $\delta=0$ the inequality is immediate.
Rounding all but the last simplex coordinate down to multiples of $1/D$
and assigning the remaining mass to that coordinate gives distance at
most $2^n/D$. A sufficiently fine grid therefore suffices. Finite sums
and products and $-x\log x$ are computable on probability intervals,
including at zero by its explicit continuous extension. In particular
no decision on whether a given channel probability vanishes is required.

For a word indicator $f$, the lower and upper slopes
\[
 \frac{A_p(g)-A_p(g-bf)}{b},\qquad
 \frac{A_p(g+bf)-A_p(g)}{b}
\]
enclose $\mu_{p,g} f$ by the maximizing inequalities. At step $j$ take
$b=2^{-j}$ and compute the displayed endpoints with outward error at
most $2^{-j}$. Their distance tends to zero by Proposition~\ref{stat:pressure},
so stopping when the computed width is small enough terminates. Repeat
for each word. At $g=0$ a width below $\eta/2$ bounds both slope errors
and hence $\omega_f(b)$ as asserted.
\end{proof}

These procedures give no efficiency guarantee. They convert qualitative
uniqueness into a finite stopping test without a rate of ergodic averaging
for the optimizing law.

\subsection{Input frequencies conditional on decoding correctly}

A code with a fixed positive error may waste a positive fraction of its
codewords on inputs with arbitrary frequencies. We can control the mass of
such inputs \emph{on correct decoding} by a different argument. This also
illustrates how the pressure derivative constrains individual input words.

\begin{theorem}\label{stat:success}
Fix $p\in(0,1)$, a finite window function $f$ and $\eta>0$. There are
$\delta,\kappa>0$ such that, for all sufficiently large $n$, every
equiprobable code with $\log M\ge n(C(p)-\delta)$ satisfies
\[
 \Pr\{\widehat U=U,\ |F_n(X)/n-\mu_{p,0} f|\ge\eta\}
       \le 2^{-\kappa n}
\]
in either experiment, where $U$ is the message and $\widehat U$ its
decoded value. Hence at rates tending to capacity with probability of
success $2^{-o(n)}$, each fixed window frequency converges in probability
to its stationary optimum conditional on correct decoding.
\end{theorem}

\begin{proof}
Write $C=C(p)$, $u=\mu_{p,0}f$ and choose $b>0$ with
$\omega_f(b)<\eta/4$. For each sign $\sigma$ and a fixed block length $l$,
choose an input law $P_l^\sigma$ attaining $M_l(\sigma b f)$ and put
$Q_l^\sigma=P_l^\sigma W_l$. Every reachable trace has positive
$Q_l^\sigma$ probability. Otherwise adding mass $v$ in the direction of
an input producing a missing trace would increase output entropy by at
least $c v\log(1/v)-O(v)$ for some $c>0$. The changes in the conditional
entropy and reward are linear, a contradiction for sufficiently small
$v$. Differentiating the entropy formula in the direction of any point
mass at $x$ now gives
\begin{equation}\label{stat:row}
 D(W_l(\cdot\mid x)\Vert Q_l^\sigma)+\sigma b F_l(x)
    \le M_l(\sigma b f)
    \le lP_f(\sigma b)+H_l+b B_f .
\end{equation}
Indeed the derivative of mutual information in that direction equals
the displayed divergence minus $I_l(P_l^\sigma)$, since the derivative
of the total output mass is zero.

Give the decoder separate traces for $m=\lfloor n/l\rfloor$ full blocks
and one remainder of length $a=n-ml$. It can concatenate them to run the
original decoder. Under independent deletion let $Z$ be these traces and
let $Q^\sigma$ be the product of the corresponding $Q_l^\sigma$ and
$Q_a^\sigma$, with a unit mass at the empty string if $a=0$. For fixed
$x$ denote the sum of the corresponding block log likelihood ratios by
$T_\sigma(x,Z)$, with the channel row in each numerator. Its conditional
mean is the sum of the divergences. Summing \eqref{stat:row}, using
$H_a\le H_l$ and allowing at most $r-1$ lost windows per split, gives
\[
 \mathbb E[T_\sigma\mid x]\le nP_f(\sigma b)-\sigma b F_n(x)
                 +(m+1)(H_l+2b B_f).
\]
Choose $l\ge r$ so large that $(H_l+2bB_f)/l<b\eta/8$. Then for all
large $n$ and every $x$ with $\sigma(F_n(x)/n-u)\ge\eta$, this mean
is at most $n(C-b\eta/2)$. For fixed $l$ there are only finitely many
possible summands on their respective row supports, hence a common finite
range bound independent of $n$ and $x$. Conditional independence and the
bounded differences inequality \cite{var:McD} applied to the block outputs
give, on these inputs,
\[
 \Pr\{T_\sigma\ge n(C-b\eta/4)\mid x\}\le 2^{-\kappa_0 n}
\]
for some $\kappa_0>0$. Indeed the excess is at least $nb\eta/4$ and the
sum of squared ranges is $O_l(n)$.

On the complementary likelihood event, replace the row by
$2^{n(C-b\eta/4)}Q^\sigma$. Averaging over messages contributes at most
$2^{n(C-b\eta/4)}/M$ to the probability of correct decoding on this
deviation set. To see this also for randomized encoding, sum for each
message over its distribution of inputs in the set, of total mass at
most one. The decoder probabilities of choosing the various messages sum
to at most one for each list of traces. With $\delta=b\eta/8$ both bounds
are exponentially small. Sum over the two signs.

For a fixed-count code use its decoder on the specified count and declare
failure otherwise. Conditioning independent deletion on exactly
$\lfloor np\rfloor$ survivors gives the fixed experiment, since the
count is independent of the input and all subsets of that size are equally
likely. The conditioning cost is polynomial. In fact the binomial mode
$\lfloor(n+1)p\rfloor$ has mass at least $1/(n+1)$ and is either the
specified count or one larger, with the ratio of adjacent masses tending
to one there. Absorb this cost and the constant factors by decreasing
$\kappa$. Finally divide by the probability of correct decoding.
\end{proof}

\subsection{A cost constraint and the sparse-input limit}

For $0\le\alpha\le1$ define
\[
 G_p(\alpha)=\max\{J_p(\rho):\rho\in\mathcal S,\ \rho(X_1=1)=\alpha\}.
\]
This exact-density problem illustrates both the force of uniqueness
and the information scale in a survivor count. Denote by $C_{\le}(p,\alpha)$
the vanishing-error capacity of independent deletion under the restriction
that each codeword contains at most $\lfloor n\alpha\rfloor$ ones.

\begin{theorem}\label{stat:sparse}
The function $G_p$ is strictly concave, continuous, symmetric about $1/2$
and uniquely attained at each density. The attaining stationary law is
ergodic. For all $0\le\alpha\le1$,
\[
 C_{\le}(p,\alpha)=G_p(\min\{\alpha,1/2\}).
\]
For fixed $0<p<1$, as $\alpha\downarrow0$,
\begin{equation}\label{stat:sparseasym}
 G_p(\alpha)=\tfrac p2\,\alpha\log(1/\alpha)+O_p(\alpha).
\end{equation}
The i.i.d.\ Bernoulli input of density $\alpha$ attains the displayed
leading term.
\end{theorem}

\begin{proof}
Compactness gives attainment and upper semicontinuity as a function of
density. Affinity gives concavity. Complementation gives symmetry, and
$0\le G_p(\alpha)\le h_2(\alpha)$ by the input entropy bound, giving
continuity at the endpoints. A finite concave function is continuous
inside and has a finite supporting slope $s$ at every interior point
$\alpha$, by monotonicity of secant slopes. Thus
$G_p(t)\le G_p(\alpha)+s(t-\alpha)$ for every $t$, and every maximizer at
$\alpha$ maximizes the unconstrained objective with reward $g(x)=-s x_1$.
Theorem~\ref{stat:unique} gives uniqueness and ergodicity. The endpoints
force constant sequences. Any nontrivial affine interval would have an
interior supporting line touching at two distinct densities, contradicting
the same uniqueness. This proves strict concavity.

For the operational converse, repeat the induced $n$-word input law
with random phase as in \eqref{stat:phase}. Its density is at most
$\alpha$, so
\[
 I_n(P)\le n\max_{0\le t\le\alpha} G_p(t)+H_n.
\]
Apply the error bound from Proposition~\ref{stat:capacity}. For
achievability take $t<\alpha$ and use blocks from the $l$-marginal of
a maximizing stationary law at $t$ in that proposition's construction.
Use a zero suffix. At fixed $l$ the expected fraction of codewords
violating the weight constraint tends to zero by the law of large numbers
for independent block weights. The expected sum of this fraction and
average decoding error tends to zero for positive rates below
$G_p(t)-\log(l+1)/l$. Choose a code with this sum tending to zero and
delete the offending codewords, losing a vanishing fraction of messages.
The average error on the remaining messages still tends to zero. Let $l$
increase and use continuity and symmetry, treating $\alpha=0$ directly.

It remains to find the leading behavior at low density. Let $A$ be
the number of ones in an $n$-bit input of mean weight $n\alpha$.
Record the vector $B$ of independent survival flags for these ones in
their input order. Conditional on $A$, the vector is independent of $X$.
Let $R$ be its number of successes, so $\mathbb E R=p n\alpha$.
The $R$ retained ones delimit $R+1$ gaps, including the initial and
terminal ones. Conditional on $X,B$, let $L_j$ count the input zeros
in these gaps, ignoring the deleted ones. Then
\[
 \sum_{j=1}^{R+1}L_j=n-A,\qquad
 Z_j\mid X,B\ \sim\ \operatorname{Bin}(L_j,p)
\]
independently for the corresponding output zero counts $Z_j$.
The list $Z$ and $B$ determine the trace, even if any of the gaps are
empty. In particular
\[
 I_n(P)\le\log(n+1)+I(X;Z\mid A,B).
\]

For $0<\alpha\le1/2$, use as reference for each count the law
\[
 Q_\alpha(k)=Z_\alpha^{-1}(k+1)^{-1/2}e^{-\alpha k}
       \quad (k\ge0).
\]
Its normalizing sum is at most $1+\sqrt{\pi/\alpha}$, by comparison
of the terms for $k\ge1$ with the integral of $x^{-1/2}e^{-\alpha x}$
on $(0,\infty)$. The binomial entropy lower bound from
Lemma~\ref{stat:run} gives $H_l\ge\tfrac12\log(l+1)-O_p(1)$ including
$l=0$. On the support $k\le l$ the term $\tfrac12\log(k+1)$ in
$-\log Q_\alpha(k)$ is bounded by $\tfrac12\log(l+1)$. Consequently
\[
 D(\operatorname{Bin}(l,p)\Vert Q_\alpha)
 \le \tfrac12\log(1/\alpha)+O_p(1)+\alpha p l\log e .
\]
Compare to the product reference conditional on $(A,B)$ as in
\eqref{stat:runbound}. Summing this estimate gives
\[
 I_n(P)\le \log(n+1)+(pn\alpha+1)
    \big(\tfrac12\log(1/\alpha)+O_p(1)\big)+\alpha p n\log e.
\]
First divide by $n$ and pass to the stationary limit at fixed $\alpha$.

For the matching lower bound take i.i.d.\ Bernoulli$(\alpha)$ inputs.
Given the output length, the symbols are independent Bernoulli$(\alpha)$,
since this law is the same for each fixed mask of that length. Hence
$H(Y)=H_n+np h_2(\alpha)$. On the other hand, revealing $B$ given $X$
costs $n\alpha h_2(p)$ bits and the conditional count entropies give
\[
 H(Y\mid X)\le n\alpha h_2(p)+
          \mathbb E\sum_{j=1}^{R+1}\big(\tfrac12\log(1+L_j)+O(1)\big)
\]
by \eqref{stat:countentropy}. Concavity of the logarithm bounds the sum
of logarithms by $(R+1)\log(1+n/(R+1))$. The function
$z\mapsto z\log(1+n/z)$ is concave for $z>0$ by differentiation, so
the expectation is bounded by substituting $pn\alpha+1$ for $R+1$.
Divide by $n$ and take limits to obtain the information rate lower bound
\[
 p h_2(\alpha)-\alpha h_2(p)
       -\tfrac12 p\alpha\log(1+1/(p\alpha))-O(p\alpha).
\]
Since $h_2(\alpha)=\alpha\log(1/\alpha)+O(\alpha)$, this matches the
upper bound at the asserted order.
\end{proof}

\subsection{A Gaussian law under a vanishing weight budget}

The low-density limit above first fixes $\alpha$ and then takes the
block length to infinity. For a budget of $k=k_n$ ones in $n$ bits
with $k\to\infty$ and $k=o(n)$, the two scales compete. The number
of retained ones now provides a leading random term in the information.
This count fluctuates even if we fix the total number of retained symbols.

\begin{theorem}\label{stat:thinbudget}
Write $M_{j,\le k}^*(n,\epsilon)$ for the largest code size at average
error at most $\epsilon$ with at most $k$ ones in each codeword. Let
$k\to\infty$, $k=o(n)$ and $L=\log(n/k)$. At fixed
$0<p,\epsilon<1$, for either $j=\mathrm{iid}$ or $j=\mathrm{fixed}$,
\begin{equation}\label{stat:sparsefirst}
 \log M_{j,\le k}^*(n,\epsilon)
 =\tfrac p2 k L+O_{p,\epsilon}(k+\sqrt{k}\,L).
\end{equation}
If also $\sqrt{k}=o(L)$, then
\begin{equation}\label{stat:sparseclt}
 \log M_{j,\le k}^*(n,\epsilon)
 =\tfrac p2 k L+\tfrac12\sqrt{kpq}\,L\,\Phi^{-1}(\epsilon)
             +o(\sqrt{k}\,L).
\end{equation}
Both conclusions hold with exactly $k$ ones required in each codeword.
\end{theorem}

\begin{proof}
Use $A,B,R,L_i,Z_i$ as in Theorem~\ref{stat:sparse}, with $A$ the
weight of the input. Write $K$ for the total number of survivors. Given
$A=k$, let $R_k$ denote a variable with the law of $R$, binomial for
independent deletion and hypergeometric for fixed count. In either case
\begin{equation}\label{stat:budgetcount}
 \frac{R_k-pk}{\sqrt{kpq}}\ \Longrightarrow\ \mathcal N(0,1).
\end{equation}
Indeed take a uniform permutation of the $n$ sites and retain its first
$K$ entries, with $K$ an independent binomial count in the first case
and $\lfloor np\rfloor$ in the second. The expected number of marked
sites in the difference between these nested subsets is at most
$(k/n)(\sqrt{npq}+1)=o(\sqrt{k})$. The binomial central limit theorem
and Markov's inequality give \eqref{stat:budgetcount}. For any $A\le k$
the count $R$ is stochastically dominated by $R_k$, by enlarging the set
of marked sites in this construction.

\emph{Upper bound.}
Enlarge the observation to $(A,B,Z)$, from which $Y$ can be computed.
Use a reference probability assigning $A$ uniformly on $\{0,\ldots,k\}$,
using the independent Bernoulli$(p)$ law for the $A$ flags in $B$, then
the product of $R+1$ copies of $Q_{k/n}$ for $Z$. For an independent
channel row at input $x$, the log ratio to this reference at a possible
observation is
\[
 \log(k+1)+\sum_{i=1}^{R+1}
   \log\frac{\Pr\{\operatorname{Bin}(L_i,p)=Z_i\}}{Q_{k/n}(Z_i)} .
\]
The maximum binomial mass bound in Lemma~\ref{stat:run}, enlarged to
$C'_p/\sqrt{l+1}$ for $l\ge0$, and $Z_i\le L_i$ bound each term by
$\tfrac12 L+O_p(1)+(k/n)Z_i\log e$. Since $\sum_i Z_i\le n$, the log
ratio is at most $\tfrac12 R L+O_p(k+\log n)$. The fixed-count row is
the independent row conditioned on $K=\lfloor np\rfloor$, which is a
function of the observation. As in Theorem~\ref{stat:success}, this
adds only $O_p(\log n)$ to the bound.

For any $\gamma>0$, on the event that the log row ratio is below
$\log M-\gamma$, the joint probability of this event and correct
decoding is at most $2^{-\gamma}$ by summing the decoder probabilities
under the reference, as in the likelihood argument of
Theorem~\ref{stat:success}. Thus for a constant $c_p$ and all large $n$,
\begin{equation}\label{stat:budgetupper}
 1-\epsilon\le
 \Pr\{\tfrac12 R_k L+c_p(k+\log n)\ge\log M-\gamma\}+2^{-\gamma}.
\end{equation}
Here stochastic domination covers arbitrary choices of codeword weight.

\emph{Lower bound.}
Use the uniform law on inputs of weight exactly $k$. Let $W$ be the
row kernel of the experiment in question and $Q$ its induced output law.
By symmetry the output is uniform over strings with its given counts
$(K,R)$, because a fixed set of retained sites has exchangeable symbols
under the uniform input. Thus for a realized string
\[
 -\log Q(Y)\ge\log\binom K R\ge R\log(K/R)\ge R L-O_p(k)
\]
on $K\ge pn/2$, with the middle expression interpreted as zero for
$R=0$. The second inequality follows by multiplying
$(K-i)/(R-i)\ge K/R$ for $0\le i<R$ when $R>0$. The count event has
probability tending to one in both experiments.

We need a high-probability upper bound on $-\log W(Y\mid X)$. For each
fixed input use an auxiliary law on $(B,Z)$ assigning mass $2^{-k}$ to
each flag vector and independent integer probabilities proportional to
\[
 \left(1+\frac{(z-p l)^2}{l+1}\right)^{-1},\qquad z\in\mathbb Z,
\]
for a gap with $l=L_i$ zeros. The normalizing sum is at most
$2+\pi\sqrt{l+1}$ by comparison on either side of the mode with the
integral on the real line. Write $P_x$ for the true conditional law of
$(B,Z)$ and $Q_x^*$ for this auxiliary law. For each $v>0$,
$P_x\{P_x(B,Z)<2^{-v} Q_x^*(B,Z)\}\le 2^{-v}$ by summation.
As $W(Y\mid x)\ge P_x(B,Z)$ on the realized pair, outside this exception
we have
\begin{equation}\label{stat:gaprow}
 \begin{split}
 -\log W(Y\mid x)
 &\le v+k+\tfrac12\sum_{i=1}^{R+1}\log(1+L_i)
           +O(k)+(\log e)\,E,\\
 E&=\sum_{i=1}^{R+1}\frac{(Z_i-p L_i)^2}{1+L_i}.
 \end{split}
\end{equation}
The sum of logarithms is at most $(R+1)\log(1+n/(R+1))$.
This is bounded by $R L+O(k+\log n)$ uniformly for $R\le k$, since
$z\log(k/z)$ is bounded above by a constant times $k$ for $z>0$.

In either experiment $\mathbb E[E\mid X=x]=O_p(k+1)$ uniformly in $x$.
Under independent deletion condition on $B$ and use the binomial variances.
With fixed count, conditional on $B$ the remaining $K-R$ sites are uniformly
selected among $n-k$ zeros, so each $Z_i$ has mean $tL_i$ with
$t=(K-R)/(n-k)$ and variance at most $L_i$ by nonpositive pairwise
covariances of the inclusion indicators. Therefore
\[
 \mathbb E[E\mid X=x,B]\le R+1+n(t-p)^2.
\]
Even the deterministic estimate $|t-p|\le(1+k)/(n-k)$ suffices, since
$n(1+k)^2/(n-k)^2=O(k+1)$ here. Combining these observations, for every
$\tau>0$ there is a constant $c_{p,\tau}$ such that for all large $n$
\begin{equation}\label{stat:budgetlower}
 \Pr\left\{\log\frac{W(Y\mid X)}{Q(Y)}
       <\tfrac12 R L-c_{p,\tau}(k+\log n)\right\}\le\tau .
\end{equation}
Use $v=\log n$ in \eqref{stat:gaprow} and Markov's inequality for $E$.

Use likelihood threshold decoding, as in the finite-block framework
of \cite{PPV}. Draw $M$ independent codewords of this weight and accept a unique
candidate with log likelihood ratio above $\log M+\gamma$. The expected
error is at most the true lower-tail probability at that threshold plus
$2^{-\gamma}$, since each independent wrong word has mean likelihood
ratio one given the trace. Equivalently the codewords can be drawn without
replacement when $M\le\binom nk$. In that case the wrong-word mean given
the true word and trace is at most $\binom nk/(\binom nk-1)$ and $2^{1-\gamma}$
suffices. All rates used below fit in the type class for large $n$ by
$\log\binom nk\ge kL$.

\emph{Taking quantiles.}
Take $\gamma=\log n$. Since $\log n=L+\log k$, it is
$O(k+\sqrt{k}L)$. For \eqref{stat:sparsefirst} use
\eqref{stat:budgetcount} to choose fixed upper and lower quantiles within
$O_{p,\epsilon}(\sqrt{k})$ of $pk$ with upper-tail probability below
$(1-\epsilon)/2$ and lower-tail probability below $\epsilon/3$,
respectively. Substitute in \eqref{stat:budgetupper} and
\eqref{stat:budgetlower}, taking $\tau=\epsilon/3$ for the latter and
rounding the achievable size down. This proves both bounds.

If $\sqrt{k}=o(L)$, then $k+\log n=o(\sqrt{k}L)$.
For any $z>\Phi^{-1}(\epsilon)$, a size with
$\log M\ge pkL/2+z\sqrt{kpq}\,L/2$ along a subsequence contradicts
\eqref{stat:budgetupper} by \eqref{stat:budgetcount}. For any
$z<\Phi^{-1}(\epsilon)$ use the floor of the corresponding exponential
size and \eqref{stat:budgetlower} with $0<\tau<\epsilon-\Phi(z)$.
The random coding error has limsup at most $\Phi(z)+\tau<\epsilon$,
which gives the matching bound. Taking $z$ to the quantile proves
\eqref{stat:sparseclt}.
\end{proof}

Here both experiments have the same second coefficient at the indicated
sparse scale. The change in log code size from fixing the total survivor
count is $o(\sqrt{k}L)$ in the regime of \eqref{stat:sparseclt}. At positive
density the count effect requires a separate analysis, which will use
the unconstrained optimizer and the local statistics proved above.

\section{Conditional fluctuations on deterministic inputs}\label{var:sec}

A code can put its entire input mass on words that have tiny probability
under the stationary maximizing process. We need a variance statement
that applies to individual words. We will test a word by its mean log
likelihood against one carefully chosen output law. Passing the test
forces two properties. Local word frequencies approach those of the
stationary optimizer, and cutting the word into pieces costs little
in centered mean square. The second property needs a separate
estimate, since a small loss of mean information alone need not control
fluctuations at the scale of the square root of length.

We prove the variance statement in a form that also permits a reward
for the input. This will allow us to differentiate the full variational
problem in the survival probability. For the coding theorems one can
set the reward identically zero throughout.

\subsection{Parameters and stationary values}

Fix a window width $r\ge1$ and a real function $g$ on binary words
of length $r$. For a word $x$ of length $s$, put
\[
 S_sg(x)=\sum_{j=1}^{s-r+1}g(x_j^{j+r-1}),\qquad
 B=(r-1)\|g\|_\infty,\qquad U=1+B,\qquad L_s=\log(2s).
\]
Here $x_i^j$ denotes the consecutive letters from $i$ through $j$,
and an empty sum vanishes. At a cut the absolute difference between
the full reward and the sum of the two rewards is at most $B$.
The same notation $S_sf$ will be used with the actual width of
another function $f$. Write $q=1-p$. We display the parameter in
the channel $W_{s,p}$ and in the information rate $J_p(\rho)$ of a
stationary input $\rho$. Put
\begin{align}
 A(p,g)&=\max_{\rho\ {\rm stationary}}\{J_p(\rho)+\rho g\},
       & \mu&=\mu(p,g),\label{var:aval}\\
 A_s(p,g)&=\max_P\{I(P,W_{s,p})+\mathbb E_P S_sg\},
       & P_s&=P_s(p,g),\label{var:finite}
\end{align}
where the rightmost symbols denote the maximizing laws.
Thus $A(p,g)=A_p(g)$ and $A_s(p,g)=M_s(g)$ in the notation of
Proposition~\ref{stat:window}, and $A(p,0)=C(p)$. When both parameters are
understood write $A=A(p,g)$ and $A_s=A_s(p,g)$.
We write $\mu_s$ for the $s$-letter marginal of $\mu$.
By Proposition~\ref{stat:window} and Theorem~\ref{stat:unique} we have a unique stationary
maximizer and
\begin{equation}\label{var:sandwich}
 sA-B
 \le I(\mu_s,W_{s,p})+\mathbb E_{\mu_s}S_sg
 \le A_s
 \le sA+\log(s+1)+B.
\end{equation}
Indeed the first bound uses subadditivity and the loss of at most
$r-1$ windows. For $s<r$ one can use the same bounds. The first
then follows from $s\|g\|_\infty\le B$, and the last follows by
applying the unrewarded upper bound and $C(p)\le A+\|g\|_\infty$.
For sums of rewards of different widths we keep all the windows
of each summand, so the boundary allowances add. This follows by
the same phase randomization proof, counting the crossing windows
of each width separately. The stationary value agrees with that
obtained by extending the shorter functions to the longest window
and ignoring the extra letters.

Unless qualified, uniformity below means uniformity with $(p,g)$ in
a compact subset of $(0,1)\times\mathbb R^{2^r}$ at fixed $r$.
For any fixed $s$ the map $P\mapsto PW_{s,p}$ is injective, since
its length-$s$ part is $p^s P$. Strict concavity of output entropy
and linearity of the other terms imply strict concavity in $P$ and
hence uniqueness. Joint continuity of the finite objective and
compactness of the simplex give continuity of both $A_s$ and $P_s$.
This applies to any continuous additional linear reward.

The stationary assertions in Proposition~\ref{stat:pressure} yield continuity of
$A$ and of each $\mu_s$. For a cylinder indicator $f$ of width $m$
let
\[
 P_{g,f}(b)=\max_{\rho\ {\rm stationary}}
 \{J_p(\rho)+\rho g+b\rho f\}.
\]
The dependence on $p$ is implicit. We will use
\begin{equation}\label{var:slope}
 P_{g,f}(0)=A,\qquad P_{g,f}'(0)=\mu f.
\end{equation}
Indeed, testing the maximizing laws at $0$ and $b$ in the other
objective traps the difference quotient between their expectations
of $f$. Continuity of the optimizer applies to the common extended
width. The same argument proves \eqref{var:slope} with $f$ any
real finite-window function. For fixed $f$ convergence of the
quotient is uniform on each compact parameter set, by uniform
continuity of these expectations there and for $|b|\le1$.

\subsection{A common output law for all cuts and tests}

For each length we need a single output law that can be compared
with output laws on shorter intervals. It must also control
directional derivatives for a family of finite optimizations and
vary slowly when a symbol of the trace is inserted or removed.
It is convenient to construct it from a law on inputs.

\begin{lemma}[Reference law]\label{var:reference}
There are full-support input laws $\nu_s$, continuous in $(p,g)$
at each $s$, with the following properties. Write
$Q_s=\nu_s W_{s,p}$. Then
\begin{align}
 \nu_s&\ge \tfrac18\mu_s,\qquad
 \nu_s\ge \tfrac18 P_s,\label{var:dom}\\
 Q_s(uv)&\ge \frac{Q_i(u)Q_{s-i}(v)}{8(s-1)}
 \quad(1\le i<s,\ |u|\le i,\ |v|\le s-i).\label{var:cut}
\end{align}
For every cylinder indicator $f$ and rational $b$ there is a weight
$w_{f,b}>0$, independent of $s,p,g$, such that $\nu_s$ dominates
$w_{f,b}/8$ times the maximizing input law for
\[
 I(P,W_{s,p})+\mathbb E_P(S_sg+b S_sf).
\]
For traces $u,u'$ of length at most $s$ differing by one insertion,
\begin{equation}\label{var:edit}
 |\log Q_s(u)-\log Q_s(u')|
 \le 3L_s+|\log(p/q)|.
\end{equation}
\end{lemma}

\begin{proof}
Enumerate all pairs $(f,b)$ and assign them positive weights of
sum one, for instance $2^{-j}$ to the $j$th pair beginning at $j=1$.
Given the laws at smaller lengths, take the mixture with equal
weights $1/4$ of the following four input distributions.
\begin{enumerate}
\item Use the stationary marginal $\mu_s$.
\item Use the optimizer $P_s$.
\item Draw a pair $(f,b)$ according to the weights and use its
finite optimizer in the statement.
\item Choose $i$ uniformly in $\{1,\ldots,s-1\}$ and draw the two
pieces independently from $\nu_i$ and $\nu_{s-i}$. At $s=1$ use
the uniform input in this component.
\end{enumerate}
The resulting distribution depends continuously on the parameters by
induction. The error in truncating the countable mixture is bounded
by its weight tail, independent of the optimizers.

For smoothing, join two $s$-letter inputs by an undirected edge
if removing one bit and inserting a possibly different bit at any
position changes one into the other. Each operation can be reversed.
The graph is connected by single-letter replacements and its maximum
degree is at most $2s^2$. From input $x$ send the mass to $x'$ with
probabilities proportional to $(4s^2)^{-d(x,x')}$, where $d$ is
graph distance. The normalizing sum for each $x$ lies in $[1,2]$
by counting walks from $x$ of each length. At least half the mass
stays at its original location. For neighboring destinations the two
probabilities from the same starting point differ by a factor at most
$4s^2$, by the triangle inequality. These comparisons survive mixing.
The resulting $\nu_s$ is positive and continuous, with the required
dominations. For \eqref{var:cut}, use the fourth component and the
particular cut $i$. Independent masks on the two pieces produce $u,v$
with the stated product probability, and their concatenation is $uv$.
Other possible divisions of $uv$ can only increase its probability.

For \eqref{var:edit} fix a specific insertion in $u$ producing $u'$.
Count pairs consisting of an input and a mask, with mass
$\nu_s(x)p^k q^{s-k}$ at a pair with $k$ survivors. Every pair
producing $u$ has a deleted position since $|u|<s$. Remove the first
such position and insert the specified letter marked as retained in
the specified gap among the survivors. Use a deterministic convention
for the position in that gap, for example immediately after the
preceding survivor, or at the start if there is none. The resulting
pair has mass at least $p/(4s^2q)$ times the original one. Inverting
the map requires removing the retained letter of the prescribed
ordinal rank, then restoring the deleted position and its symbol,
with at most $2s$ choices. Hence
\[
 Q_s(u')\ge \frac{p}{8s^3 q}Q_s(u).
\]
In the other direction simply turn off the prescribed survivor in
each pair producing $u'$. The input stays unchanged, the mass is
multiplied by $q/p$, and choosing one position to turn back on gives
at most $s$ preimages. Thus $Q_s(u)\ge q Q_s(u')/(sp)$.
Both estimates also hold when the shorter trace is empty. Taking
logs proves \eqref{var:edit}.
\end{proof}

For a deterministic input $x$ and a random trace $Y$ from $x$, write
\begin{equation}\label{var:score}
 J_s(x,Y)=\log\frac{W_{s,p}(Y\mid x)}{Q_s(Y)},\qquad
 d_s(x)=\mathbb E_x J_s(x,Y),\qquad
 d_s^g(x)=d_s(x)+S_sg(x).
\end{equation}
The notation $\mathbb E_x$ or $\Pr_x$ holds $x$ fixed and averages
only the independent masks. The score is defined on the conditional
support and is assigned the value $-\infty$ on impossible traces when
used as a decoding test. The symbol $J_s$ always takes a word and
a trace as arguments. The rate $J_p$ takes a stationary law.
An important invariance is
\begin{equation}\label{var:invariant}
 \frac{W_{s,t}(y\mid x)}{(\nu_s W_{s,t})(y)}
 =\frac{W_{s,p}(y\mid x)}{Q_s(y)}\qquad (0<t<1).
\end{equation}
Both factors at $t$ contain $t^{|y|}(1-t)^{s-|y|}$, leaving only
embedding counts and their $\nu_s$-average. The input law $\nu_s$
is held fixed in this identity.

\subsection{Means and word frequencies}

\begin{definition}\label{var:defgood}
The deficit is $\Delta_s(x)=(sA-d_s^g(x))^+$, where $z^+=\max(z,0)$.
A word of length $s$ is good if $\Delta_s(x)\le s^{1/4}$.
For $g=0$ this is the test $d_s(x)\ge sC(p)-s^{1/4}$.
\end{definition}

\begin{lemma}[Mean bounds and empirical windows]\label{var:good}
For every word of length $s$ we have
\begin{align}
 d_s^g(x)&\le sA+\log(s+1)+3+B,\label{var:row}\\
 d_s^g(x)+bS_sf(x)
 &\le sP_{g,f}(b)+\log(s+1)+B+|b|(m-1)
       +\log(8/w_{f,b})\label{var:rewardrow}
\end{align}
for every cylinder indicator $f$ of width $m$ and rational $b$.
Under either $\mu_s$ or $P_s$,
\begin{equation}\label{var:goodprob}
 \mathbb E\Delta_s\le \log(s+1)+3+2B.
\end{equation}
In particular the probability of failing the test is $O(L_s/s^{1/4})$.
For every sequence of words with $\Delta_s(x)=o(s)$, each fixed
cylinder frequency satisfies
\begin{equation}\label{var:emp}
 s^{-1}S_sf(x)-\mu f\longrightarrow 0
\end{equation}
even if $(p,g)$ varies in a compact parameter set.
\end{lemma}

\begin{proof}
We spell out the finite optimization argument, including its
version with a reward. The unrewarded information radius identity
and optimality test appear in \cite[Lemma~7.1 and Theorem~7.1]{var:CS}.
Write $W=W_{s,p}$ and let $P$ maximize
$I(P,W)+\mathbb E_P h$ for a bounded function $h$ on the input
alphabet. Then $PW$ assigns positive mass to every reachable
output. If a point mass at $x$ placed total output probability
$\delta>0$ on the missing support, moving weight $u$ toward $x$
would increase output entropy by $\delta u\log(1/u)+O(u)$.
Every other term of the objective changes by $O(u)$, a contradiction.
Taking the right derivative at zero along the same segment with full
output support gives
\begin{equation}\label{var:kkt}
 D(W(\cdot\mid x)\Vert PW)+h(x)
 \le I(P,W)+\mathbb E_P h .
\end{equation}
Indeed the derivative of the output entropy is
$-\sum_y (W(y\mid x)-(PW)(y))\log(PW)(y)$.
Subtracting the derivative of the average row entropy and adding
that of the reward gives the left side of \eqref{var:kkt} minus
its right side. Averaging the inequality over $P$ gives equality,
so equality holds on the input support of $P$.

If $Q_s\ge c PW$, replacing $PW$ by $Q_s$ on the left costs
at most $\log(1/c)$. Apply Lemma~\ref{var:reference} and
\eqref{var:sandwich}, first with $h=S_sg$, then with
$h=S_sg+bS_sf$, to obtain \eqref{var:row} and
\eqref{var:rewardrow}. For any input law $P$, expanding the
logarithm around the output law $PW$ gives
\begin{equation}\label{var:radius}
 \mathbb E_P d_s=I(P,W)+D(PW\Vert Q_s).
\end{equation}
In particular $\mathbb E d_s^g\ge sA-B$ under either law in the
statement. By \eqref{var:row} the positive part of $d_s^g-sA$ is
at most $\log(s+1)+3+B$, which proves \eqref{var:goodprob}
and the probability estimate by Markov's inequality.

For a positive rational $b$, define
\[
 e_s(f,b)=\frac{\Delta_s(x)+\log(s+1)+B+b(m-1)
             +\max_{\sigma=\pm1}\log(8/w_{f,\sigma b})}{bs}.
\]
Using both signs of $b$ in \eqref{var:rewardrow} yields
\begin{equation}\label{var:twosided}
 \frac{A-P_{g,f}(-b)}b-e_s(f,b)
 \le \frac{S_sf(x)}s
 \le \frac{P_{g,f}(b)-A}b+e_s(f,b).
\end{equation}
For fixed $b$ the error tends to zero. Letting $b$ tend to zero
through the positive rationals and using the uniform version of
\eqref{var:slope} proves \eqref{var:emp}.
\end{proof}

In particular good words exist at all sufficiently large lengths,
uniformly on compact sets. At $g=0$ they exist at every length since
$\mathbb E_{P_s}d_s\ge sC(p)$. The estimate \eqref{var:twosided}
will also apply to functions of a window varying with the parameters.
For each fixed width, decompose such a function into the finite
collection of cylinder indicators. Uniformly bounded coefficients
are enough.

\subsection{Smoothing the rows and controlling the tails}

Let $K=|Y|$ be the survivor count. For a real $a$ define
\[
 Z_s=J_s+aK,\qquad
 v_s(x;a)=\operatorname{Var}_x Z_s,\qquad
 M_a=16+|\log(p/q)|+|a|.
\]
We sometimes write $v_s(x)$ when $a$ is fixed. The notation for
$Z_s$ is local to this section. The factor $aK$ will recover the
joint covariance by polarization. We keep explicit constants in
the estimates used later for numerical enclosures.

\begin{lemma}[Tails at a fixed word]\label{var:tails}
For every $s,x$ and $u\ge0$,
\begin{equation}\label{var:tailineq}
 \Pr_x\{|Z_s-\mathbb E_x Z_s|>u\}
 \le 2\exp\left(-\frac{u^2}{2M_a^2sL_s^2}\right)+2^{4-u/2}.
\end{equation}
The centered fourth moment is at most $16M_a^4s^2 L_s^4$, and
$v_s(x;a)\le 4M_a^2sL_s^2$.
\end{lemma}

\begin{proof}
A change in one mask bit inserts or removes one trace letter. The
denominator in \eqref{var:score} obeys \eqref{var:edit}. For the
numerator we smooth the row on the undirected graph of all binary
strings of lengths $0$ through $s$, joining strings differing by
a single insertion. Its degree is at most $s+2(s+1)=3s+2$.
For a starting string $y$ take probabilities proportional to
$[2(3s+2)]^{-d(y,y')}$ on the possible destinations $y'$.
As in Lemma~\ref{var:reference}, each normalizer lies in $[1,2]$.
The smoothed row $\widetilde W_x$ therefore dominates
$W_{s,p}(\cdot\mid x)/2$ everywhere. Its log changes by at most
$\log(2(3s+2))\le4L_s$ across an edge.

Replace the numerator by this smoothed row and call the resulting
variable $\widetilde Z_s$, retaining the count term. The actual
sampling law remains the original row. Each mask coordinate has
oscillation at most $M_a L_s$ in $\widetilde Z_s$. The bounded
differences inequality \cite{var:McD} gives
\begin{equation}\label{var:mcdiarmid}
 \Pr_x\{|\widetilde Z_s-\mathbb E_x\widetilde Z_s|>t\}
 \le 2\exp(-2t^2/(M_a^2sL_s^2)).
\end{equation}
For the error $D_x=\widetilde Z_s-Z_s$ we have $D_x\ge-1$ and
$\mathbb E_x 2^{D_x}\le1$ by summing the smoothed probabilities
over the support of the true row. Hence $\Pr_x(D_x>t)\le2^{-t}$
for $t\ge0$ and
\[
 \mathbb E_x|D_x|\le 1+1/\ln 2<3,\qquad
 \mathbb E_x |D_x|^4\le 1+24/(\ln 2)^4.
\]
It follows that $\Pr_x(|D_x-\mathbb E_xD_x|>t)\le 2^{4-t}$
(use the trivial bound through $t=4$) and
$\|D_x-\mathbb E_xD_x\|_4\le7$.
A union bound at $u/2$ proves \eqref{var:tailineq}.
Integrating \eqref{var:mcdiarmid} against $4t^3\,dt$ gives a fourth
moment at most $M_a^4 s^2 L_s^4$ for the centered smoothed variable.
Since $M_a\sqrt{s}L_s\ge16$, the triangle inequality gives
$\|Z_s-\mathbb E_xZ_s\|_4\le2M_a\sqrt{s}L_s$.
The second moment bound follows by Cauchy--Schwarz.
\end{proof}

\subsection{The defect of a cut}

Condition throughout on a deterministic word of length $S$. On an
interval $I$ let $J_I$ denote the score with its own reference law
$Q_{|I|}$, using the actual input substring and the restriction of
the mask to $I$. If $I$ is split into successive nonempty intervals
$I_1,I_2$, define
\[
 R_I=J_I-J_{I_1}-J_{I_2},\qquad
 R_I^\circ=R_I-\mathbb E_x R_I.
\]
For any random variable on masks the superscript $\circ$ will denote
this centering. The same defect occurs for $Z$ because the two
counts add exactly. The centered defect is unchanged by including
deterministic input rewards.

\begin{lemma}[One cut]\label{var:onecut}
For $s=|I|\ge2$, uniformly in the input and the location of the cut,
\begin{align}
 \mathbb E_x R_I^+ &\le 4L_s,\label{var:plus}\\
 \mathbb E_x (R_I^\circ)^2
 &\le 200 M_0^2\sqrt{s}\,L_s^{3/2}
                   (1+\mathbb E_x|R_I|).\label{var:second}
\end{align}
\end{lemma}

\begin{proof}
Write $U_1,U_2$ for the two traces, $Y=U_1U_2$ and $T=|U_1|$.
Given $Y$ and $T$, the pair of traces is determined. Given the fixed
input, the pair has the product distribution of the two rows.
Thus the log ratio of the joined row to the product of the separate
rows at the realized traces is
$-\log \Pr_x(T\mid Y)$, using the conditional probability at the
realized value. This variable is nonnegative and its mean is at most
$\log(s+1)$. The rest of $R_I$ is
\[
 \log\frac{Q_{|I_1|}(U_1)Q_{|I_2|}(U_2)}{Q_s(Y)}
 \le \log(8(s-1))
\]
by \eqref{var:cut}. Summing the two bounds proves \eqref{var:plus}.
In particular this step controls the positive side even if the
negative side has large expectation on some words.

For the second assertion use
$T_s=64M_0\sqrt{s}\,L_s^{3/2}$. If $|R_I^\circ|>T_s$, at least
one of the three centered scores has absolute value exceeding
$T_s/3$. Each length is at most $s$. By \eqref{var:tailineq},
\[
 \Pr_x\{|R_I^\circ|>T_s\}
 \le 6\exp(-64^2 L_s/18)+3\cdot 2^{4-T_s/6}
 \le (2s)^{-12}.
\]
The fourth norm of $R_I^\circ$ is at most
$6M_0\sqrt{s}L_s$ by Lemma~\ref{var:tails}. Cauchy--Schwarz
therefore bounds the contribution to the second moment above
$T_s$ by $36 M_0^2 sL_s^2(2s)^{-6}$. Below $T_s$ it is at most
\[
 T_s\mathbb E_x|R_I^\circ|
 \le 2T_s \mathbb E_x |R_I|.
\]
Together these estimates give \eqref{var:second}.
\end{proof}

For a binary partition tree $\mathcal T$ the root is the whole
interval. Every internal node is split into two successive nonempty
children. We allow stopping at arbitrary lengths. Let
$\mathcal T_{\rm int}$ and $\mathcal T_{\rm leaf}$ denote its
internal nodes and leaves.

\begin{lemma}[Total loss along a tree]\label{var:tree}
For every input and every such tree,
\begin{equation}\label{var:tel}
 \sum_{I\in\mathcal T_{\rm int}}(1+\mathbb E_x|R_I|)
 \le \Delta_S(x)+14 U \sum_{I\in\mathcal T} L_{|I|}.
\end{equation}
\end{lemma}

\begin{proof}
For an interval $I$ write $d_I^g$ for its mean score including
its internal reward. At each split
\[
 d_I^g-d_{I_1}^g-d_{I_2}^g=\mathbb E_xR_I+e_I,
 \qquad |e_I|\le B.
\]
Summing, using the definition of the deficit at the root and
\eqref{var:row} at the leaves, gives
\[
 -\sum_{I\in\mathcal T_{\rm int}}\mathbb E_xR_I
 \le \Delta_S(x)+4U\sum_{I\in\mathcal T_{\rm leaf}}L_{|I|}
                      +B|\mathcal T_{\rm int}|.
\]
The terms $|I|A$ cancel because the leaves partition the root.
Now $|z|=2z^+-z$ and \eqref{var:plus} account for both sides of
each defect, giving \eqref{var:tel}.
\end{proof}

This estimate needs a lower bound only at the root. We can apply it
to a truncated tree, so that the cost of defects on a coarse scale
does not include a sum over all the finest leaves. This is important
since \eqref{var:second} weights each defect more heavily when its
interval is longer.

\subsection{Arbitrary lengths and all offsets}

We give a quantitative comparison with sliding windows. For
$1\le\ell\le S/2$ put
\begin{align}
 H_{S,\ell}(x;a)&=
 \left(\frac{1}{\ell S}
 \sum_{j=1}^{S-\ell+1}v_\ell(x_j^{j+\ell-1};a)\right)^{1/2},
 \label{var:slide}\\
 \eta_\ell &=\ell^{-1/4} L_\ell^{5/4}.\nonumber
\end{align}
The input letters in the windows may overlap. At this stage
$H_{S,\ell}$ is a deterministic number.

\begin{proposition}[Comparison with sliding windows]\label{var:scale}
For every real $a$ and every word of length $S\ge2\ell$,
\begin{align}
 \left|\sqrt{v_S(x;a)/S}-H_{S,\ell}(x;a)\right|
 &\le c M_a \left(
    \sqrt U\,\eta_\ell+
    S^{-1/4} L_S^{3/4}\sqrt{\Delta_S(x)}
    +\sqrt{\ell/S}\,L_\ell\right),\label{var:comp}
\end{align}
where $c$ is a numerical constant. No divisibility assumption is made.
\end{proposition}

\begin{proof}
Fix an offset $h\in\{0,\ldots,\ell-1\}$. Write
$S=h+m\ell+t$ with $0\le t<\ell$, so $m\ge1$.
Trim the first $h$ and last $t$ letters by at most two cuts,
omitting empty pieces. On the remaining interval of length
$N=m\ell$ make a tree by halving the number of blocks. A node
containing $k\ge2$ consecutive blocks of length $\ell$ is split into
$\lfloor k/2\rfloor$ and $\lceil k/2\rceil$ such blocks. Nodes
containing one block are terminal.

Let $D$ denote $\Delta_S(x)$ for brevity. At the trimming cuts
\eqref{var:tel} applied just to the trimming tree gives a bound
$D+70UL_S$ on the sum of $1+\mathbb E_x|R_I|$. By
\eqref{var:second} and the triangle inequality, the sum of the
centered trimming defects divided by $\sqrt S$ has second norm at
most
\begin{equation}\label{var:trim}
 c_1 M_0 S^{-1/4}L_S^{3/4}
     \left(\sqrt D+\sqrt{UL_S}\right)
\end{equation}
with an absolute $c_1$. This also covers the case of zero cuts.

Count depths $d$ from the root of the middle interval.
A depth with an internal node satisfies $2^d<m$. In fact at depth
$d$ reached by all paths the block counts are the floor or ceiling
of $m/2^d$, by induction under halving. The first possible terminal
depth is $\lfloor\log m\rfloor$, after which all remaining children
are terminal. For an internal depth put $b_d=N/2^d>\ell$, allowing
real arguments in $L_b=\log(2b)$. There are at most $2^d$ nodes
there, each of length at most $2b_d$. Truncate the tree just after
the cuts of depth $d$, leaving earlier terminal pieces untouched.
At all depths $0\le i\le d+1$ the lengths are bounded by
$2N/2^i$ (at $i=d+1$ the average number of blocks is at least
$1/2$). Consequently
\[
 \sum_{I\ {\rm in\ truncated\ tree}} L_{|I|}
 \le 5L_S+\sum_{i=0}^{d+1}2^i(1+L_{b_d}+d-i)
 \le c_2(L_S+2^d L_{b_d}).
\]
Here the first term includes the trimming nodes. The last sum is
bounded by summing a geometric progression and its first moment.

Let $\mathcal I_d$ be the internal nodes at depth $d$ of the middle
tree. They involve disjoint restrictions of the mask and are
independent conditionally on $x$. Apply \eqref{var:second} on each
of them and \eqref{var:tel} on the truncated tree. This gives
\[
 \left\|S^{-1/2}\sum_{I\in\mathcal I_d} R_I^\circ\right\|_2^2
 \le c_3 M_0^2\,\frac{\sqrt{b_d}\,L_{b_d}^{3/2}}S
      \big(D+UL_S+U2^d L_{b_d}\big).
\]
Taking roots and using $2^d b_d=N\le S$, the norm is bounded by
\begin{equation}\label{var:depth}
 c_4 M_0\left[
   \frac{b_d^{1/4}L_{b_d}^{3/4}}{\sqrt S}
                   \left(\sqrt D+\sqrt{UL_S}\right)
   +\sqrt U\,b_d^{-1/4}L_{b_d}^{5/4}
 \right].
\end{equation}

We sum norms across depths without any independence assertion
between levels. The first term of \eqref{var:depth} sums to at most
a constant times \eqref{var:trim}, since $b_d^{1/4}=N^{1/4}2^{-d/4}$
and $L_{b_d}\le L_S$. For the other term there is at most one
$b_d$ in each interval $(2^j\ell,2^{j+1}\ell]$, $j\ge0$. Thus
\[
 \sum_d b_d^{-1/4}L_{b_d}^{5/4}
 \le \ell^{-1/4}\sum_{j\ge0}2^{-j/4}(L_\ell+j+1)^{5/4}
 \le c_5\eta_\ell.
\]
The same bound covers $S^{-1/4}L_S^{5/4}$ in
\eqref{var:trim}. The centered contributions of the two trimmed
pieces themselves, after division by $\sqrt S$, have combined
second norm at most $4M_a\sqrt{\ell/S}\,L_\ell$ by
Lemma~\ref{var:tails}.

By telescoping, the difference between the full centered $Z_S$ and
the sum of the centered $Z_\ell$ on the $m$ complete blocks is
exactly the sum of the centered defects and the centered trimmed
pieces. Thus we have proved the asserted bound in second norm for
this difference divided by $\sqrt S$. The $m$ complete blocks are
independent at fixed input, so their sum after this normalization
has second norm
\[
 H_h=\left(\frac1S\sum_{j=0}^{m-1}
 v_\ell(x_{h+j\ell+1}^{h+(j+1)\ell};a)\right)^{1/2}.
\]
The reverse triangle inequality bounds the distance from $H_h$
to $\sqrt{v_S(x;a)/S}$ by the right side of \eqref{var:comp}.
Finally take the root mean square over the $\ell$ offsets, applying
the reverse triangle inequality again. Each full window occurs
exactly once, at offset congruent to its starting index minus one
modulo $\ell$. Thus $\ell^{-1}\sum_h H_h^2=H_{S,\ell}^2$, proving
\eqref{var:comp}.
\end{proof}

\begin{example}[Why the offsets matter]
For $S=23$ and $\ell=5$ the possible starting positions are
$1,\ldots,19$. At $h=0$ they are $1,6,11,16$, whereas at $h=4$
they are $5,10,15$. Both normalizations use $S$ in $H_h^2$.
Averaging the four-block and three-block cases with equal weight
per offset counts every starting position with weight $1/(5S)$.
Normalizing first by the number of blocks in each offset would
give the last class a larger weight per start. More generally,
even a precise statement about the frequency of a short pattern
in a long word need not determine its frequency along one residue
class. In an alternating binary word, for instance, all odd
positions can be zero.
\end{example}

\subsection{The variance limit}

\begin{theorem}[Conditional covariance on good words]\label{var:variance}
There are finite continuous functions $V$ and $\beta$ of $(p,g)$
with $V\ge0$ and $\beta^2\le pq V$ such that, writing
\[
 V(a)=V+2a\beta+a^2pq,
\]
one has
\begin{equation}\label{var:limit}
 \frac{v_S(x;a)}{S}-V(a)\ \longrightarrow\ 0
\end{equation}
uniformly on compact parameter sets, for bounded $a$ and all good
words of length $S$. This also holds on any family of words satisfying
\begin{equation}\label{var:bigger}
 \sup_x\frac{\Delta_S(x)L_S^{3/2}}{\sqrt S}\ \longrightarrow\ 0,
\end{equation}
where the supremum includes the parameters in the family. More
precisely,
\begin{align}
 \frac{1}{S}\operatorname{Cov}_x(J_S,K)&\longrightarrow\beta,
 & V(a)&=\lim_{\ell\to\infty}\frac1\ell
             \mathbb E_{\mu_\ell}v_\ell(X;a).\label{var:beta}
\end{align}
At $g=0$ we write $V=V_{\rm iid}(p)$ and $\beta=\beta(p)$.
\end{theorem}

\begin{proof}
Fix $a$, and for each $\ell$ let
\[
 u_\ell(a)=\left(\frac1\ell\mathbb E_{\mu_\ell}
                                      v_\ell(X;a)\right)^{1/2}.
\]
This is a continuous function of the parameters. In fact for fixed
length and input, each possible trace has positive probability for
all $0<p<1$ and $Q_\ell$ is continuous with full support. Thus the
finite sums for the conditional moments are continuous, and so
are the marginal probabilities in their average.

On a family satisfying \eqref{var:bigger}, \eqref{var:emp} holds
uniformly for every fixed window. With $\ell$ fixed, expand the
square in \eqref{var:slide} as a weighted sum of these frequencies
for the $2^\ell$ different patterns. The coefficients are bounded
by Lemma~\ref{var:tails}. Hence
$H_{S,\ell}(x;a)^2-u_\ell(a)^2\to0$ uniformly, and the same holds
for the roots since $|\sqrt y-\sqrt z|\le\sqrt{|y-z|}$ for
$y,z\ge0$. By Proposition~\ref{var:scale},
\begin{equation}\label{var:distance}
 \limsup_{S\to\infty}\sup
 \left|\sqrt{v_S(x;a)/S}-u_\ell(a)\right|\le c_6 \eta_\ell
\end{equation}
on each compact parameter set, with $c_6$ independent of $\ell$.

Apply this first to good words, available for every parameter at
all sufficiently large lengths. Testing the same word at two
window sizes $\ell,\ell'$ in \eqref{var:distance} shows
\[
 \sup_{(p,g)}|u_\ell(a)-u_{\ell'}(a)|
 \le c_6(\eta_\ell+\eta_{\ell'}).
\]
The supremum is over the compact set under consideration. Thus
$u_\ell(a)$ converges locally uniformly to a finite continuous
function. Returning to \eqref{var:distance} and sending $\ell$ to
infinity proves convergence of the normalized standard deviations,
also for the larger family \eqref{var:bigger}. The limits are bounded
on compact sets, so squaring is legitimate.

Let $V(a)$ denote the square of the limit. At every finite length
we have
\[
 v_S(x;a)=v_S(x;0)+2a\operatorname{Cov}_x(J_S,K)+a^2Spq.
\]
Taking $a=0,1$ establishes the convergence of the covariance per
letter to $\beta=(V(1)-V(0)-pq)/2$. The identity then gives the
stated polynomial with $V=V(0)$ and uniform convergence for bounded
$a$. Positivity for every $a$ implies $\beta^2\le pqV$.
\end{proof}

The proof distinguishes the two passages to infinity. For a fixed
window, stationarity and uniqueness suffice to identify the
frequencies. The uniform bound \eqref{var:comp} then allows the
window to grow. No rate of ergodic convergence for the maximizing
law entered either step.

\section{Differentiation and finite enclosures}\label{var:params}

We now identify the covariance in Theorem~\ref{var:variance}
intrinsically. The key step is differentiation at fixed input law.
The mask weights depend on $p$ through a binomial factor, and
differentiating that factor selects exactly the covariance with
the count. The variance theorem justifies taking the long-interval
limit of this derivative.

\subsection{Information at a fixed input law}

For any law $P$ on words of length $s$ put
\[
 i_{P,p}(x,y)=\log\frac{W_{s,p}(y\mid x)}{(PW_{s,p})(y)}
\]
on the joint support of the input and output. Write
$\mathbb E_{P,p}$ for expectation under this joint law and use
the same subscripts on covariance and variance. Given $x$ of
positive $P$-mass, the subscript $x$ alone will continue to denote
the conditional experiment at $p$. For fixed $s$ let $W_{s,k}^*$
denote the channel retaining a uniformly random $k$-subset of
the $s$ positions, for $0\le k\le s$.

\begin{lemma}[Finite derivative]\label{var:finite_der}
For every $P$,
\begin{align}
 \partial_p I(P,W_{s,p})
 &=\frac{1}{pq}\operatorname{Cov}_{P,p}(i_{P,p},K)\label{var:covid}\\
 &=s\sum_{k=0}^{s-1}\binom{s-1}{k}p^k q^{s-1-k}
       \left(I(P,W_{s,k+1}^*)-I(P,W_{s,k}^*)\right).\label{var:diffk}
\end{align}
The derivative is jointly continuous in $(P,p)$, including on the
boundary of the input simplex. Each difference in
\eqref{var:diffk} is nonnegative.
\end{lemma}

\begin{proof}
The factor $p^k q^{s-k}$ cancels from $i_{P,p}$ exactly as in
\eqref{var:invariant}. The support also stays fixed for $0<p<1$
when $P$ is fixed. Differentiating the joint weights therefore
multiplies each by $k/p-(s-k)/q=(k-sp)/(pq)$, giving
\eqref{var:covid}. In addition, $K$ is a function of $Y$ and
is independent of $X$, so
\begin{equation}\label{var:bern}
 I(P,W_{s,p})=\sum_{k=0}^s\binom sk p^k q^{s-k}I(P,W_{s,k}^*).
\end{equation}
Differentiate the polynomial and use
$k\binom sk=s\binom{s-1}{k-1}$ and
$(s-k)\binom sk=s\binom{s-1}{k}$ to obtain
\eqref{var:diffk}. Each coefficient information is continuous on
the closed input simplex by its entropy representation. This proves
joint continuity even where some individual density ratios are
undefined. Uniformly removing one letter of a $(k+1)$-trace
produces the $k$-channel, since every $k$-subset arises with equal
probability. Data processing proves the sign assertion.
\end{proof}

\begin{proposition}[Finite optimization]\label{var:envelope}
The function $(p,g)\mapsto A_s(p,g)$ is continuously differentiable.
With the optimizer held fixed on the right,
\begin{equation}\label{var:enveq}
 \partial_p A_s=\frac{1}{pq}\operatorname{Cov}_{P_s,p}
                                      (i_{P_s,p},K),\qquad
 D_g A_s[f]=\mathbb E_{P_s} S_sf
\end{equation}
for every direction $f$ of width $r$.
\end{proposition}

\begin{proof}
Let $\lambda=(p,g)$, and denote the objective at an input $P$ by
$F(P,\lambda)$. For a small parameter increment $h$, let $P^-$
and $P^+$ maximize at $\lambda$ and $\lambda+h$, respectively.
Then
\begin{align*}
 F(P^-,\lambda+h)-F(P^-,\lambda)
 &\le A_s(\lambda+h)-A_s(\lambda)\\
 &\le F(P^+,\lambda+h)-F(P^+,\lambda).
\end{align*}
The gradient of $F$ in $\lambda$ is jointly continuous by
Lemma~\ref{var:finite_der} and linearity of the reward. Integrating
it on the line segment gives
$\nabla_\lambda F(P,\lambda)\cdot h+o(\|h\|)$ for each bounding
difference, uniformly over $P$ by compactness. Since $P^+\to P^-$
by continuity of the finite optimizer, both give the same linear
part. This proves the two identities and continuity of the resulting
gradient.
\end{proof}

\subsection{Removing the auxiliary law}

For any $P$ satisfying $Q_s\ge PW_{s,p}/8$ define
\[
 D_P(Y)=J_s(X,Y)-i_{P,p}(X,Y)
       =\log\frac{(PW_{s,p})(Y)}{Q_s(Y)}.
\]
On its sampling support this variable is at most $3$ and
$\Pr_{P,p}\{D_P<-u\}\le2^{-u}$ for $u\ge0$ by summing
$2^{-u}Q_s$ over the event. Consequently
\begin{equation}\label{var:ratio}
 \mathbb E_{P,p}D_P^2\le 9+2/(\ln2)^2 <16.
\end{equation}
This applies to both $P_s$ and $\mu_s$ by \eqref{var:dom}. Two
consequences, using Cauchy--Schwarz and the fact that conditional
centering is a contraction in second norm, are
\begin{align}
 \frac1s\left|\operatorname{Cov}_{P,p}(J_s-i_{P,p},K)\right|
    &\le 4\sqrt{pq/s},\label{var:countcompare}\\
 \left|
 \sqrt{\frac{\mathbb E_P \operatorname{Var}_x(i_{P,p}+aK)}s}
 -\sqrt{\frac{\mathbb E_P v_s(X;a)}s}\right|
    &\le \frac4{\sqrt s}.\label{var:rootcompare}
\end{align}
In the second line, $\mathbb E_P\operatorname{Var}_x$ means that
the conditional variance is evaluated at $x=X$ and then averaged
over $P$. To see this line directly, write the two roots as second
norms of variables centered by their respective conditional means,
divided by $\sqrt s$. Their difference in norm is bounded by the
norm of $(D_P-\mathbb E[D_P\mid X])/\sqrt s$.

\begin{proposition}[Intrinsic conditional variances]\label{var:intrinsic}
For $P=P_s$ or $P=\mu_s$, locally uniformly in $(p,g)$ and for
bounded $a$,
\begin{align}
 \frac1s\mathbb E_P \operatorname{Var}_x(i_{P,p}+aK)
     &\longrightarrow V(a),\label{var:truecond}\\
 \frac1s\operatorname{Cov}_{P,p}(i_{P,p},K)
     &\longrightarrow \beta .\label{var:truecov}
\end{align}
For $P=P_s$ one also has the full variance limit
\begin{equation}\label{var:truevar}
 \frac1s\operatorname{Var}_{P_s,p}
       \big(i_{P_s,p}+S_sg(X)+aK\big)\longrightarrow V(a).
\end{equation}
\end{proposition}

\begin{proof}
The good-word limit in Theorem~\ref{var:variance} applies uniformly
to the contribution of good words to $\mathbb E_P v_s(X;a)/s$.
By \eqref{var:goodprob} and Lemma~\ref{var:tails} the contribution
of the other words is at most a constant times $L_s^3/s^{1/4}$,
tending to zero. Thus \eqref{var:rootcompare} gives
\eqref{var:truecond}. Taking the difference between $a=1$ and
$a=0$ recovers the average of the conditional covariances after
subtracting $spq$ and dividing by two. The conditional mean of
$K$ is always $sp$, so this average equals the unconditional
covariance. This gives \eqref{var:truecov}. Alternatively the same
conclusion follows directly from \eqref{var:countcompare}.
For $P_s$, equality in \eqref{var:kkt} on its support implies
\[
 \mathbb E_{P_s,p}[i_{P_s,p}+S_sg(X)+aK\mid X]=A_s+asp.
\]
The variance of the conditional mean vanishes. The law of total
variance now gives \eqref{var:truevar}.
\end{proof}

In particular $V$ and $\beta$ are independent of the choice of
the enumerating weights, smoothing kernels or split distribution
whenever the reference comparison hypotheses above hold. The
expressions \eqref{var:truecond}--\eqref{var:truevar} use only
channel laws and maximizing inputs. For the stationary marginal
the conditional mean in the proof need not be constant. The
averaged conditional variance is the quantity identified here.

\subsection{Joint differentiability of the pressure}

\begin{theorem}[Differentiability in survival and reward]\label{var:derivative}
At each fixed window width $r$ the function $A$ is continuously
differentiable on $(0,1)\times\mathbb R^{2^r}$, with
\begin{equation}\label{var:deriv}
 \partial_p A(p,g)=\frac{\beta}{pq},\qquad
 D_g A(p,g)[f]=\mu f.
\end{equation}
The finite functions $A_s/s$ and their first derivatives converge
locally uniformly to $A$ and its first derivatives. In addition,
\begin{equation}\label{var:frozen}
 \frac1s\left.\partial_t I(\mu_s,W_{s,t})\right|_{t=p}
 \longrightarrow \partial_p A(p,g)
\end{equation}
locally uniformly, with $\mu_s=\mu_s(p,g)$ held fixed under the
derivative. In particular
\[
 C\in C^1((0,1)),\qquad \beta(p)=p(1-p)C'(p).
\]
\end{theorem}

\begin{proof}
For the survival derivative combine \eqref{var:enveq} and
\eqref{var:truecov} for $P_s$ to obtain uniform convergence on
compact sets of $\partial_p A_s/s$ to the continuous function
$\beta/(pq)$. For any interval $[u,v]\subset(0,1)$, integrate and
use \eqref{var:sandwich} at the endpoints to conclude
\[
 A(v,g)-A(u,g)=\int_u^v\frac{\beta(t,g)}{t(1-t)}\,dt .
\]
This proves the first derivative in \eqref{var:deriv}.
For $\mu_s$, \eqref{var:covid} and \eqref{var:truecov} give
\eqref{var:frozen} without any differentiation of $\mu_s$.
The formula for the reward differential in \eqref{var:deriv}
follows from Proposition~\ref{stat:pressure}.
For convergence in those variables, take $f$ successively to be
the indicators of all words of length $r$. On good words
\eqref{var:emp} gives $S_sf/s=\mu f+o(1)$ uniformly. The same holds
after averaging over $P_s$ by \eqref{var:goodprob} and boundedness
of $S_sf/s$. Use \eqref{var:enveq} in each coordinate. All partial
derivatives obtained are jointly continuous, proving the claim.
\end{proof}

For example, let $f_1,\ldots,f_d$ be any fixed finite collection
of observables and vary their prices $\theta_1,\ldots,\theta_d$.
Extending them to a common width and taking $g=\sum_j\theta_j f_j$
shows that the joint answer to an infinitesimal change
$(h,u_1,\ldots,u_d)$ in survival and prices is
\[
 h\,\frac{\beta}{pq}+\sum_{j=1}^d u_j\mu f_j .
\]
One can equally well optimize the finite objectives with each reward
summed at its original width. We justify this last statement about
derivatives below. Although a change of boundary convention costs
only bounded total reward, the derivative of a bounded error could
in principle grow with length.

\subsection{Stability for approximately optimal input laws}

For $s\ge2$ set
\[
 \lambda_s=\sqrt{\ln(2+L_s)}.
\]
For this subsection write $F_s(P,p,g)=I(P,W_{s,p})+\mathbb E_P S_sg$
and let
\[
 \delta_s(P)=A_s(p,g)-F_s(P,p,g)\ge0.
\]
The next result permits optimizers selected separately at each
parameter and length, with no continuity imposed on the selection.
It exploits the signs of the coefficients in \eqref{var:diffk}.

\begin{proposition}[Stability of the survival derivative]\label{var:stable}
Suppose a family of input laws $P$ on words of length $s$ satisfies
\begin{equation}\label{var:smallgap}
 \delta_s(P)=o(\sqrt{s}/\lambda_s)
\end{equation}
uniformly on a compact parameter set. Then
\[
 \frac1s\left.\partial_t I(P,W_{s,t})\right|_{t=p}
 -\partial_p A(p,g)\ \longrightarrow\ 0
\]
uniformly on that family. The same holds for the normalized reward
derivatives of $F_s(P,p,g)$ in the corresponding coordinates. In
each case $P$ stays fixed under differentiation.
\end{proposition}

\begin{proof}
For the reward derivatives use the two finite objectives at
$g+bf$ and $g-bf$. Testing $P$ at each gives, for $b>0$,
\begin{align*}
 \frac{A_s(p,g)-A_s(p,g-bf)-\delta_s(P)}{bs}
 &\le \frac{\mathbb E_P S_sf}s\\
 &\le \frac{A_s(p,g+bf)-A_s(p,g)+\delta_s(P)}{bs}.
\end{align*}
For fixed $b$ pass to the limit by \eqref{var:sandwich}, then
let $b$ decrease to zero by \eqref{var:slope}. Here
$\delta_s(P)=o(s)$ would suffice.

For the survival derivative let
\[
 D_s(t)=s^{-1}\partial_t I(P,W_{s,t}),\qquad
 b_{m,k}(t)=\binom mk t^k(1-t)^{m-k},\qquad m=s-1.
\]
By \eqref{var:diffk}, $D_s(t)=\sum_k b_{m,k}(t)c_k$ with
$0\le c_k\le L_s$. For the upper bound couple $Y_{k+1}$ and
$Y_k$ by uniformly deleting one letter of $Y_{k+1}$.
Then $c_k=I(X;Y_{k+1}\mid Y_k)$ by the Markov property. Given
$Y_k$, an insertion index and a bit determine $Y_{k+1}$, so
$c_k\le\log(2(k+1))$.

Let $\varepsilon_s$ be the supremum of
$\lambda_s\delta_s(P)/\sqrt{s}$ in the stated family, taking zero
for an empty family. Set
\[
 h_s=\frac{\sqrt{\varepsilon_s}+s^{-1/8}}{\lambda_s\sqrt{s}}.
\]
We have $h_s\sqrt{s}\lambda_s\to0$ and
$\sup \delta_s(P)/(s h_s)\to0$. For $|t-p|\le h_s$ and indices
$|k-mp|\le 2\sqrt{s}\lambda_s$, the ratio
$b_{m,k}(t)/b_{m,k}(p)$ is $1+o(1)$ uniformly. Indeed the
natural log derivative at an intermediate point $u$ is
$(k-mu)/(u(1-u))$, of absolute value
$O(\sqrt{s}\lambda_s+s h_s)$ on these indices. Multiplication by
$h_s$ makes this tend to zero. On the complementary indices the
total binomial mass at $t$ is at most
$2\exp(-2\lambda_s^2)$ for large $s$, since the displaced mean
is within $\sqrt{s}\lambda_s$ of $mp$. This follows from bounded
differences applied to the $m$ indicators \cite{var:McD}. Even
after multiplication by $L_s$ the tail tends to zero. Nonnegativity
of the coefficients $c_k$ therefore yields
\begin{equation}\label{var:local}
 (1-o(1))D_s(p)-o(1)\le D_s(t)
 \le(1+o(1))D_s(p)+o(1)
\end{equation}
on the whole interval. This is a relative estimate on the central
sum, so it requires no prior uniform bound on $D_s(p)$.

By testing $P$ at $p+h_s$ we obtain
\[
 \frac1{h_s}\int_p^{p+h_s}D_s(t)\,dt
 \le\frac{A_s(p+h_s,g)-A_s(p,g)+\delta_s(P)}{s h_s}.
\]
Testing at $p-h_s$ gives the reverse bound on the left interval,
with numerator $A_s(p,g)-A_s(p-h_s,g)-\delta_s(P)$.
Both bounding quantities equal $\partial_p A(p,g)+o(1)$ by the
locally uniform convergence of the finite derivatives in
Theorem~\ref{var:derivative}, applied on a slightly enlarged compact
set, and the choice of $h_s$. The lower estimate in
\eqref{var:local} on the right interval bounds $D_s(p)$ from
above. Its upper estimate on the left interval bounds $D_s(p)$
from below. The conclusion follows since $\partial_p A$ is bounded
on the compact set.
\end{proof}

In the example with several prices, the original and common-width
finite objectives differ by $O(1)$ uniformly over all input laws
on compact sets of prices. Their respective optimizers thus have
loss $O(1)$ for the other objective, by testing each in the other.
Proposition~\ref{var:stable} applies. For reward derivatives the
two actual sums in each coordinate differ by $O(1)$ as well, so
division by $s$ removes that boundary discrepancy. The finite
envelope proof applies separately to either convention.

\subsection{An explicit approximation from stationary marginals}

The preceding uniform convergence on words uses uniqueness without a
bound on the rate at which a good word acquires its local frequencies.
There is a different estimate if we start with a marginal of the
stationary maximizing process. At that law, the averages on the two
sides of a cut are already the correct marginal averages, and the mean
loss upon bisecting is logarithmic. This leads to an explicit error
bound at any chosen marginal length.

With $P=\mu_s(p,g)$ put
\begin{align}
 w_s(a)&=
 \left(\frac1s\mathbb E_{\mu_s}
       \operatorname{Var}_x(i_{\mu_s,p}+aK)\right)^{1/2},
 & b_s&=\frac1s\operatorname{Cov}_{\mu_s,p}(i_{\mu_s,p},K).
 \label{var:finitequant}
\end{align}
Let
\begin{align}
 \mathcal E_s
 &=\frac4{\sqrt{s}}+64 M_0\sqrt U
   \sum_{j=1}^\infty
      \frac{(L_s+j)^{5/4}}{(2^js)^{1/4}}.\label{var:error}
\end{align}
This bound is independent of the count coefficient $a$.

\begin{theorem}[Finite enclosures]\label{var:effective}
For every $s\ge1$,
\begin{align}
 \sup_{a\in\mathbb R}|w_s(a)-\sqrt{V(a)}|
   &\le \mathcal E_s,\label{var:rooterr}\\
 |b_s-\beta|&\le \sqrt{pq}\,\mathcal E_s,\label{var:covbound}\\
 \left|\frac1s\left.\partial_t I(\mu_s,W_{s,t})\right|_{t=p}
          -\partial_p A(p,g)\right|
   &\le\frac{\mathcal E_s}{\sqrt{pq}},\label{var:derbound}\\
 \left|\sqrt{w_s(0)^2-b_s^2/(pq)}
           -\sqrt{V-\beta^2/(pq)}\right|
   &\le\mathcal E_s.\label{var:resbound}
\end{align}
In particular the root and covariance errors are
$O(s^{-1/4}L_s^{5/4})$ on compact parameter sets.
\end{theorem}

\begin{proof}
For the reference scores, recall
$u_s(a)^2=\mathbb E_{\mu_s}v_s(X;a)/s$. Use an input of length
$n=2s$ with law $\mu_n$, and split at the midpoint. Under the
joint input and mask law the second norm of the full score
$J_n+aK$ centered conditionally on the input, divided by $\sqrt n$,
is $u_n(a)$. For the sum of the corresponding two centered scores
on the halves it is $u_s(a)$. Indeed, given the full word, the two
masks are independent and the centered conditional means vanish.
Each input half has the same marginal $\mu_s$ by stationarity.
No independence of the two input halves is required.

Their difference before division by $\sqrt n$ is $R_I^\circ$ for
the midpoint cut of the whole word $I$. Bound its second moment
using \eqref{var:second} averaged over inputs. We first estimate
$\mathbb E|R_I|$, where $\mathbb E$ includes the input. We have
\[
 \mathbb E_{\mu_n}d_n^g\ge nA-B,\qquad
 \mathbb E_{\mu_s}d_s^g\le sA+4UL_s
\]
by \eqref{var:radius}, \eqref{var:sandwich} and
\eqref{var:row}. The reward discrepancy at the cut has absolute
value at most $B$. Hence $-\mathbb E R_I\le 2B+8UL_s$.
Combining with \eqref{var:plus} gives
\[
 \mathbb E|R_I|
 =2\mathbb E R_I^+-\mathbb E R_I
 \le 8L_n+2B+8UL_s\le 18UL_n.
\]
By the reverse triangle inequality and \eqref{var:second},
\begin{align*}
 |u_n(a)-u_s(a)|
 &\le \left(\mathbb E (R_I^\circ)^2/n\right)^{1/2}\\
 &\le \sqrt{200\cdot19}\,M_0\sqrt U\, n^{-1/4}L_n^{5/4}.
\end{align*}
The bound holds for every $a$ because the count cancels in the
defect. Telescope along $s,2s,4s,\ldots$ and apply
\eqref{var:beta} to the final term at each fixed $a$.
Using $\sqrt{200\cdot19}<64$ and
$|w_s(a)-u_s(a)|\le 4/\sqrt s$ from \eqref{var:rootcompare}
proves \eqref{var:rooterr} with the same constant for all $a$.

Since $K$ has the same conditional mean for every input,
\[
 w_s(a)^2=w_s(0)^2+2a b_s+a^2pq .
\]
Subtract $V(a)$, divide by $w_s(a)+\sqrt{V(a)}$ for large positive
$a$ and send $a$ to infinity. The difference of the roots tends
to $(b_s-\beta)/\sqrt{pq}$, proving \eqref{var:covbound}.
Equations \eqref{var:covid} and \eqref{var:deriv} give
\eqref{var:derbound}. For \eqref{var:resbound}, take the infimum
over all $a$ on both sides of the two one-sided comparisons in
\eqref{var:rooterr}. The minima of the two quadratic polynomials
are $w_s(0)^2-b_s^2/(pq)$ and $V-\beta^2/(pq)$, both nonnegative.
Finally $L_s+j\le L_s(1+j)$, and the sum of
$2^{-j/4}(1+j)^{5/4}$ is finite. This proves the asserted rate.
\end{proof}

The residual estimate stays valid when the limiting residual is
zero. It avoids subtracting two independently approximated
variances and then taking a square root, an operation that can lose
accuracy near zero. It also explains the role of the count as a
control variable. At finite $s$ the optimal coefficient for reducing
the average conditional variance is $-b_s/(pq)$. This coefficient
converges to $-\partial_p A$ with the error in \eqref{var:derbound}.

\begin{corollary}[Computation to prescribed accuracy]\label{var:compute}
Given computable $p\in(0,1)$ and a finite reward $g$ with computable
entries, each of $V$, $\beta$, $\partial_p A$ and
$V-\beta^2/(pq)$ can be enclosed in a rational interval of arbitrarily
prescribed positive rational width by a terminating procedure.
\end{corollary}

\begin{proof}
Use the convention for computable reals in
Corollary~\ref{stat:effective}. First locate $p$ in a closed rational
subinterval of $(0,1)$ by refining enclosures until both endpoints
are interior. This supplies upper bounds on $M_0$ and $1/\sqrt{pq}$.
We can evaluate or bound \eqref{var:error} effectively. For example
with $z=2^{-1/4}$,
\[
 \sum_{j=1}^\infty z^j (L_s+j)^{5/4}
 \le L_s^{5/4}\sum_{j=0}^\infty z^j(1+j)^2
 = L_s^{5/4}\frac{1+z}{(1-z)^3}.
\]
The last identity follows by twice differentiating a geometric
series. This gives an explicit upper bound tending to zero in
\eqref{var:error}, so lengths with arbitrarily small certified
errors can be found.

For a fixed such length, every entry of $\mu_s$ can be enclosed
to arbitrary accuracy by Corollary~\ref{stat:effective}. The finite
channel probabilities follow from the embedding counts. For $b_s$
one may use \eqref{var:covid} and \eqref{var:diffk}, involving
only finite entropies. To compute $w_s(0)^2$, there is a potential
support issue if a probability of $\mu_s$ is zero. It is enough
to evaluate separately each term
\[
 P(x)\operatorname{Var}_x i_{P,p}(x,Y),\qquad P=\mu_s.
\]
When $P(x)>0$ is bounded away from zero, the finitely many
reachable outputs in the row have positive denominator at least
$P(x)W_{s,p}(y\mid x)$. Reachability is decided by counting
embeddings. The term therefore admits arbitrarily accurate interval
evaluation. For $u=P(x)>0$ small, write $m=\min(p,q)>0$. Every
reachable output has $W_{s,p}(y\mid x)\ge m^s$, so
\[
 s\log m\le i_{P,p}(x,y)\le\log(1/u),\qquad
 u\operatorname{Var}_x i_{P,p}
 \le u s^2\log^2 m+u\log^2(1/u).
\]
Extend the right side continuously by zero at $u=0$. On
$0\le u\le 2^{-k}$, $k\ge3$, the second term is bounded by
$2^{-k} k^2$, by monotonicity there. Thus, given a tolerance per
input, first choose $k$ large enough to meet it in the small
probability case. Refine the enclosure for $u$ until it either
has positive lower endpoint or lies wholly below $2^{-k}$.
These alternatives cover the whole simplex, with overlap, so
the test terminates. This computes the sum even with zero entries.

The nonnegative square roots in Theorem~\ref{var:effective} can now
be enclosed, intersecting radicand intervals with $[0,\infty)$.
Apply the error bounds and square nonnegative intervals when needed.
For instance one can take $s=2^j$ and refine the finite roots and
covariances to absolute accuracy $2^{-j}$ at step $j$. The enlarged
interval widths tend to zero, including after squaring since the
limiting roots are finite. Stop when the requested width is achieved.
\end{proof}

The procedure may require very large alphabets and levels of
precision. Its significance is the availability of a finite stopping
test for the limiting coefficients. The stationary marginal error,
the finite evaluation error and the passage from that marginal to
infinite length are each controlled separately.

\subsection{Uniform control between computed parameters}

There is a practical distinction between an enclosure at one parameter
and an enclosure on an interval. To pass from the first to the second,
one needs to control the possible variation between sample points.
We give a finite construction of such bounds. The dependence on
alphabet size is large. We retain it explicitly to indicate where the
loss occurs.

Fix a closed rational box $\mathcal D$ of survival probabilities and
rewards of width $r$, contained in the open parameter domain.
Take $\lambda=(p,g)$ and $\lambda'=(p',g')$ in $\mathcal D$.
Write $P=\mu_s(p,g)$, $P'=\mu_s(p',g')$, and let
$\delta=\|P-P'\|_{\rm TV}=\frac12\sum_x|P(x)-P'(x)|$.
Use $w_s(a;\lambda)$ for \eqref{var:finitequant} at the stated
parameters.

\begin{lemma}[Finite modulus for the roots]\label{var:mod}
For $0<e\le1/2$, put $T=s(1+|a|)+\log(1/e)$. Then
\begin{align}
 &|w_s(a;\lambda)-w_s(a;\lambda')|\nonumber\\
 &\quad\le
 \frac{8\sqrt e}{\sqrt s}
 +\frac{2^s\delta}{e\sqrt s\,\ln 2}
 +2T\sqrt{\frac{2(\delta+2s|p-p'|)}s}.
 \label{var:modbound}
\end{align}
\end{lemma}

\begin{proof}
Let $U_s^*$ be the uniform input law. In the denominator of
$i_{P,p}$ replace $P$ by $P_e=(1-e)P+eU_s^*$, keeping the original
joint sampling law. On the actual output support set
$R=(U_s^*W_{s,p})/(PW_{s,p})$, so that $\mathbb E R\le1$.
The absolute change of the score is
$|\log(1-e+eR)|$. Its negative-log part is at most
$-\log(1-e)\le2e/\ln 2$. Its positive-log part is at most
$\sqrt{eR}/\ln2$, using $\ln(1+v)\le\sqrt v$ for $v\ge0$.
The last inequality follows by integrating
$1/(1+v)\le1/(2\sqrt v)$ from zero. Hence the second norm of
the change is at most $\sqrt{4e^2+e}/\ln2\le4\sqrt e$.
By conditional centering and the reverse triangle inequality
the change in the normalized root costs at most $4\sqrt{e/s}$.
Apply this at both endpoints.

At fixed word and mask the resulting smoothed score is independent
of $p$ by cancellation of the binomial factors. Its absolute value,
including $aK$, is at most $T$. Indeed the number of embeddings
in the numerator is at least one and the averaged count in the
denominator is at most $2^s$. For the other direction $P_e$ assigns
at least $e2^{-s}$ to the word itself. To compare $P_e$ and $P'_e$
at a fixed sampling law, note that the averaged embedding count
for a trace of length $k$ is at least
$e\binom sk 2^{-k}$, by counting the contribution of the uniform
law over all $k$-subsets. Its change between the two priors is at
most $\binom sk\delta$, by the range of the embedding count.
The mean value theorem for the logarithm gives the uniform score
difference $2^s\delta/(e\ln2)$. This yields the middle term in
\eqref{var:modbound}.

It remains to vary the sampling law at a fixed smoothed score.
Realize the root as the second norm of the difference of two scores
with the same input and conditionally independent masks, divided
by $\sqrt{2s}$. Squaring and conditioning on the input proves this
representation. Couple the two input laws by matching their common
part, so that the input differs with probability $\delta$.
Independently use the same $2s$ uniform random numbers for the
two pairs of masks, thresholded at $p$ and $p'$ respectively.
The probability of any discrepancy is at most
$\delta+2s|p-p'|$. On this event the two score differences can
differ by at most $4T$, and off it they agree. Applying the reverse
triangle inequality once more gives the last term.
\end{proof}

\begin{proposition}[Effective uniform continuity]\label{var:uniformcompute}
On $\mathcal D$ one can produce a uniform modulus of continuity
for $V$, $\beta$, $\partial_p A$ and $V-\beta^2/(pq)$. More precisely,
given a positive rational tolerance, one can compute a positive
rational distance such that the change of each of the four functions
between any two points of the box within that distance in maximum
norm is smaller than the tolerance.
\end{proposition}

\begin{proof}
We first show how to make $\delta$ in Lemma~\ref{var:mod} uniformly
small by a finite test. For any fixed finite width $m$ and rewards
$u,u'$ of that width of sup norm at most $D_0$, the finite
optimization bound and \eqref{var:diffk} give
\begin{align}
 |A(p,u)-A(p',u')|
 &\le L_N |p-p'|+\|u-u'\|_\infty
   +2\frac{\log(N+1)+(m-1)D_0}{N}\label{var:avalmod}
\end{align}
for every $N\ge m$. In fact every input law has normalized finite
derivative bounded by $L_N$, as proved in
Proposition~\ref{var:stable}. The normalized internal sum changes
by at most $\|u-u'\|_\infty$. Taking maxima preserves the bounds
and \eqref{var:sandwich} accounts for both endpoint errors.
Choose $N$ large, then a small parameter distance. This yields an
effective modulus for any of the pressures in a fixed difference
quotient, including after common-width extension of a reward.

For each word indicator $f$ of length $s$ the two slopes
\[
 m^-_b(\lambda)=\frac{A-P_{g,f}(-b)}b,\qquad
 m^+_b(\lambda)=\frac{P_{g,f}(b)-A}b
\]
enclose its probability under $P$. Their difference tends to zero
uniformly on $\mathcal D$ as $b\downarrow0$ by \eqref{var:slope}.
To find a suitable $b$, at step $j$ use $b=2^{-j}$ and compute
an upper enclosure of the maximum width over the box and all these
indicators, within $2^{-j}$ of the maximum. This is a finite task.
Use \eqref{var:avalmod} to choose a rational mesh so each width
changes by at most $2^{-j-1}$ between any point and a nearest
mesh point. Enclose the widths there to accuracy $2^{-j-1}$ by the
finite pressure algorithm in Corollary~\ref{stat:effective}.
Add the mesh error to the largest upper endpoint. Stop when the
result is smaller than a prescribed tolerance $\zeta>0$.
Uniform convergence proves termination. With that $b$ fixed, use
\eqref{var:avalmod} once more to make the changes of the lower
slopes smaller than $\zeta$ between nearby points. Both probabilities
are within the interval from their own lower slope to that slope
plus $\zeta$, so they differ by at most $2\zeta$. Summing gives
$\delta\le 2^s\zeta$. Thus any positive upper bound on $\delta$
can be enforced effectively at fixed $s$.

For each of $a=0,1$ choose $s$ first to make both endpoint errors
in \eqref{var:rooterr} uniformly small on the box, using
\eqref{var:error}. Then take $e$ small and use the preceding
construction to make the other terms of \eqref{var:modbound}
small. This proves the assertion for the two roots $\sqrt{V(a)}$.
Effective upper bounds for them follow from \eqref{var:rooterr}
at $s=1$, since \eqref{var:rootcompare} and
Lemma~\ref{var:tails} give $w_1(a)\le4+2M_a$.
Squaring on a bounded interval costs at most twice its maximum
absolute value as a Lipschitz constant. We can therefore recover
$V$ and $\beta=(V(1)-V(0)-pq)/2$ with uniform moduli. The positive
lower bound on $pq$ furnished by $\mathcal D$ permits division in
\eqref{var:deriv} and in the residual variance, completing the proof.
\end{proof}

\section{How much of the deletion pattern can be inferred?}\label{main:align}

The sign of the derivative has an operational consequence. If a
random survivor count moves the score by a nonzero amount to first
order, then it contributes a strictly positive term to dispersion.
A classical channel composition inequality suffices to prove this.
We will obtain a stronger conclusion. At every interior survival
probability, capacity per surviving bit has \emph{strictly positive
derivative}. The additional term in the proof measures how well a
receiver who knows the transmitted word can estimate the individual
mask bits.

Throughout this section take the unrewarded stationary optimizer
$\mu=\mu(p,0)$. Set $C=C(p)>0$, using Corollary~\ref{stat:symmetry}.
Let $X=X_1^n$ have law $\mu_n$, let $M=(M_i)_{1\le i\le n}$ be
independent Bernoulli$(p)$ indicators independent of $X$, and write
$Y=X[M]$ for the trace. Use
\[
 T_i=\sum_{j=1}^i M_j,\qquad
 \pi_j=\Pr(M_j=1\mid X,Y),\qquad
 \mathcal B_n=\frac1n\sum_{j=1}^n\mathbb E(\pi_j-p)^2 .
\]
The letters $M_i$ here denote mask bits. We use different notation for
the message count in the coding argument whenever both occur.

\subsection{Two posterior alignments}

Given $X,Y$, sample $M'$ independently of $M$ from the same conditional
law. This amounts to choosing a uniformly random embedding of $Y$ in
$X$, since all compatible masks have the same weight. Put $T'_i=
\sum_{j\le i}M'_j$. Thus $T'_n=T_n$ identically, and $(X,M')$ has
exactly the law of $(X,M)$. We use both properties. Conditional on
$X$ alone, the two masks need not be independent.

\begin{theorem}[Localization of an input boundary]\label{main:tight}
For each $0<p<1$,
\[
 \lim_{u\to\infty}\ \sup_{n\ge1}\ \max_{0\le i\le n}
       \Pr\bigl(|T_i-T'_i|\ge u\bigr)=0.
\]
Consequently an estimate of the output position of any specified
input boundary, from the word and its trace, can have tight errors
uniformly in length and position.
\end{theorem}

This differs from finding a boundary between two sources. Here both
sides have the same source, the input is available to the estimator,
and the comparison is between two alignments of a single pair of
strings. Alignment also plays a role in trace reconstruction, for
instance in the random-string setting of \cite{HPPZ}. Our proof allows dependent input letters and uses only a single trace.

\begin{proof}
For a short interval of $m$ input bits use the score $J_m$ from
Lemma~\ref{var:reference}, with zero reward. On impossible pairs give the
score value $-\infty$. Two properties of the test
\[
                    J_m(x,y)\ge m C/2
\]
are useful. First, the probability of failure under the true joint
law $\mu_m W_{m,p}$ is at most
\begin{equation}\label{main:testmiss}
           O_p\bigl(m^{-1/4}\log(2m)+m^{-1}\log^2(2m)\bigr).
\end{equation}
Indeed, by Lemma~\ref{var:good} we can discard bad words at the first cost.
For good words the distance from the mean to the threshold is at
least $m C/4$ for large $m$, so Lemma~\ref{var:tails} and Chebyshev's
inequality suffice. Second, for every \emph{fixed} string $y$ of
length at most $m$, including the empty string,
\begin{equation}\label{main:testfalse}
       \Pr_{x\sim\mu_m}\{J_m(x,y)\ge m C/2\}
             \le 8\,2^{-m C/2}.
\end{equation}
This follows by taking the expectation of $2^{J_m(x,y)}$ and using
$Q_m\ge \mu_m W_{m,p}/8$.

Consider the event $d\le T'_i-T_i<2d$, for dyadic $d\ge2$.
It requires $i\ge d$ and $n-i\ge d$. Let $A$ be the $m=d/2$
sites ending at $i$ and $B$ the next $\min(n-i,Dd)$ sites, where
$D$ is a fixed integer with $Dp\ge4$. Except on an event of
probability $O_p(1/d)$, the trace of $A$ under $M'$ is a contiguous
substring of the trace of $B$ under $M$. In fact its starting
boundary is at least $T_i+d-m$, and its end is before $T_i+2d$.
When $B$ runs to the end of the word the common total count suffices.
Otherwise the binomial count on $B$ is at least $2d$ outside the
stated exception, by Chebyshev's inequality. These are unconditional
error bounds, so no independence from the displacement event is
needed.

Write $E_d$ for the event that \emph{some} substring of $X_B[M_B]$
of length at most $m$ passes the test with $X_A$. By the preceding
observation and \eqref{main:testmiss},
\[
 \Pr(d\le T'_i-T_i<2d)
   \le \Pr(E_d)+O_p\bigl(d^{-1/4}\log(2d)+d^{-1}\log^2(2d)\bigr).
\]
For the miss probability we used the unconditional law of
$(X_A,M'_A)$. To bound the first term, temporarily make $X_A$
independent of $(X_B,M_B)$ while preserving both marginal laws.
Under this product distribution \eqref{main:testfalse} and a union
bound give probability at most $8(Dd+1)^2 2^{-m C/2}$, at most
$2^{-d C/8}$ for all sufficiently large $d$. The relative entropy
of the actual joint law with respect to the product is $I(X_A;X_B)$.
Passing to the binary event $E_d$ and bounding binary entropy by
one bit gives
\begin{equation}\label{main:adjcost}
             \Pr(E_d)\le \frac{8(1+I(X_A;X_B))}{d C}.
\end{equation}

The summation of these costs is essential. A bound $o(d)$ on one
mutual information by itself would be insufficient. Put
$h_s=H(\mu_s)/s$. Choose a power of two $R\ge D$. By extending
the stationary process on both sides and using data processing,
\[
 I(X_A;X_B)\le 2H(\mu_{Rd})-H(\mu_{2Rd})
             =2Rd\,(h_{Rd}-h_{2Rd}).
\]
These differences telescope over dyadic $d$, and $h_s$ has a
limit by subadditivity. The tails in \eqref{main:adjcost} therefore
sum to a quantity tending to zero, uniformly in $i,n$. The other
errors form summable series as well. Interchanging the posterior
samples handles negative displacements. This proves the limit.

The second sample itself provides a randomized estimator. For a
deterministic version, take a conditional median of $T_i$ given
$X,Y$. If $T_i$ is at distance at least $u>0$ from that median,
the independent posterior sample lies at least that far from $T_i$
with conditional probability at least $1/2$, given $X,Y,T_i$.
This costs at most a factor two in the probability bound.
\end{proof}

\begin{remark}
The same proof works for a stationary input of positive information
rate if, at dyadic lengths, a test against every fixed trace has
exponentially small false acceptance and summable true miss
probabilities. Stationarity alone supplies the telescoping entropy
estimate. No rate of convergence of the input entropies has been
assumed.
\end{remark}

\subsection{An extensive gain in estimating the mask}

The localization theorem gives no moment bound on the displacement
of one boundary. To estimate a block count we take the difference
of two displacements. Its fourth moment is controlled directly by
the two binomial marginals.

\begin{proposition}\label{main:posterior}
The limit $b(p)=\lim_n \mathcal B_n$ exists, and $0<b(p)<pq$.
Moreover, for a block $A$ of $m$ consecutive input positions,
\begin{equation}\label{main:postblock}
 \sup_{n\ge m,\, A}\frac1m\,
     \mathbb E\operatorname{Var}\left(\sum_{j\in A}M_j
                              \,\middle|\,X,Y\right)
                     \longrightarrow 0\qquad (m\to\infty).
\end{equation}
\end{proposition}
\begin{proof}
In a word of length $s+t$, reveal also $T_s$. This can only increase
the variance of each posterior mean. Given the word and the two
separate traces, the posterior for each segment is the uniform
embedding law within that segment. Stationarity of the input then
gives $(s+t)\mathcal B_{s+t}\le s \mathcal B_s+t \mathcal B_t$, proving existence by
subadditivity.

Write $N,N'$ for the two counts on $A$. By Theorem~\ref{main:tight},
$N-N'$ is tight uniformly, as it is the difference of two boundary
displacements. Each count has law $\operatorname{Bin}(m,p)$.
Expansion of the fourth centered moment of a sum of independent
bounded variables gives $\mathbb E(N-mp)^4\le m+3m^2$ and the same
for $N'$. Thus $\mathbb E(N-N')^4=O(m^2)$. Splitting at a fixed
cutoff $u$ gives
\[
 \frac{\mathbb E(N-N')^2}{m}
 \le \frac{u^2}{m}+O(1)\Pr(|N-N'|>u)^{1/2}.
\]
Take first $m\to\infty$ and then $u\to\infty$. Conditional independence
identifies the numerator on the left with twice the expected conditional
variance, proving \eqref{main:postblock}.

Choose $m$ large enough that this expected variance is at most $mpq/2$
for all positions and lengths. Total variance and Cauchy--Schwarz give
\[
 \frac{mpq}{2}
   \le \mathbb E\left(\sum_{j\in A}(\pi_j-p)\right)^2
   \le m\sum_{j\in A}\mathbb E(\pi_j-p)^2 .
\]
Summing on disjoint blocks gives $b(p)\ge pq/(2m)>0$.
For strictness at the other end, adjacent equal symbols have
positive probability under $\mu$, since otherwise the entire input
would be determined by one symbol and have zero information rate.
On such a pair with count one, the posterior given the word and the
pair trace still has variance $1/4$ at each position. Thus $\mathcal B_2<pq$,
and $b(p)\le \mathcal B_2$.
\end{proof}

In particular a word and its trace determine long local counts to
mean-square error $o(m)$, even though a positive fraction of the
individual mask variance remains. The constant $m$ that proves
$b(p)>0$ can depend on $p$.

\subsection{The price of a preliminary deletion}

Use the convention $0\log 0=0$. The following inequality strengthens
the composition comparison $C(p)\le(p/t)C(t)$ for $p<t$ from
\cite{RD}. The earlier comparison alone, together with
Theorem~\ref{var:derivative}, already implies $C'(p)\ge C(p)/p$.

\begin{theorem}[Strict growth per survivor]\label{main:strict}
For $0<p<t\le1$, setting $C(1)=1$,
\begin{align}
 pC'(p)-C(p)&\ge \frac{b(p)}{2q\ln 2}>0,\label{main:derstrict}\\
 \frac{C(t)}t-\frac{C(p)}p
   &\ge \left(\frac1p-\frac1t\right)
                   \frac{b(p)}{2q\ln 2}.\label{main:chord}
\end{align}
In particular $C(p)<p$, and if
\[
 V_{\rm fixed}(p):=V_{\rm iid}(p)-\frac{\beta(p)^2}{pq},
\]
then
\begin{equation}\label{main:positive}
 V_{\rm iid}(p)-V_{\rm fixed}(p)
    =pq\,C'(p)^2>\frac{q}{p}C(p)^2>0.
\end{equation}
\end{theorem}
\begin{proof}
Delete provisionally with probability $r=1-p/t$, independently
at each position. Write $D_j=1$ for a preliminary deletion and
$D$ for the vector. Send the remaining symbols through the
survival-$t$ channel. The final mask and trace have exactly the
laws used above. Conditional on $D$ the intermediate word has
length $\ell=n-\sum D_j$. We have
\begin{align*}
 nC(p)+I(D;Y\mid X)
 &\le I(X;Y)+I(D;Y\mid X)= I(X,D;Y)\\
 &\le H(\ell)+\mathbb E A_\ell(t,0)\\
 &\le (1-r)n C(t)+2\log(n+1).
\end{align*}
For the second line, $\ell$ is a function of $(X,D)$ and, given
$\ell$, all information passes through the length-$\ell$ word.
The last bound is \eqref{var:sandwich}, with the evident identity
at $t=1$ and zero information at length zero.

Since the preliminary indicators are independent of each other and
of $X$, conditional entropy subadditivity yields
\[
 I(D;Y\mid X)\ge\sum_j I(D_j;Y\mid X)
      =\sum_j\mathbb E\, d_2(r U_j\Vert r),
 \qquad U_j=\frac{1-\pi_j}{q},
\]
where $d_2$ is Bernoulli divergence in bits. Indeed conditional on
the final mask, a missing site was removed provisionally with
probability $r/q$, and a retained site could not have been removed.
The input and trace supply no further information given the mask.

For $0\le u\le1/q$, we have $0\le ru\le1$ and
\[
 d_2(ru\Vert r)
 \ge \frac{r}{\ln 2}(u\ln u-u+1)
 \ge \frac{rq}{2\ln 2}(u-1)^2 .
\]
The first bound uses $a\ln(a/b)\ge a-b$ on the complementary
probabilities. The second follows from the second derivative $1/u$
and continuity at zero. Consequently $I(D;Y\mid X)\ge
nr \mathcal B_n/(2q\ln 2)$. Divide by $n$, send $n\to\infty$ and rearrange
to obtain \eqref{main:chord}. Taking $t\downarrow p$ and using
Theorem~\ref{var:derivative} proves \eqref{main:derstrict}.

The quadratic $V(a)=V_{\rm iid}+2a\beta+a^2pq$ of
Theorem~\ref{var:variance} is nonnegative for all $a$, so its minimum
$V_{\rm fixed}$ is nonnegative. Now $\beta=pq C'(p)$ gives
\eqref{main:positive}.
\end{proof}

\section{Positive dispersion with a prescribed count}\label{main:positiveSec}

Removing the fluctuation of the count leaves the conditional
fluctuation of a likelihood ratio. The strict comparison in
\eqref{main:positive} gives no lower bound on this residual. We
prove one qualitatively in a range of survival probabilities. We
also give a sufficient condition at each of the other parameters.

Call a string $y$ a subsequence of $x$, written $y\preceq x$, if it
can be obtained from $x$ by deleting zero or more symbols. All
probabilities on words in this section use the optimal stationary
law at the specified $p$, unless another law is indicated.

\begin{theorem}[Positive residual variance]\label{pos:half}
For every $0<p<1/2$,
\[
                        V_{\rm fixed}(p)>0.
\]
More generally, fix any $0<p<1$. Suppose that for some $\delta>0$,
$A<\infty$ and arbitrarily large integers $l$,
\begin{equation}\label{pos:criterion}
 \mu_l\{x:\max(\#0(x),\#1(x))\ge(p+\delta)l\}\ge 2^{-Al}.
\end{equation}
Then $V_{\rm fixed}(p)>0$ at this parameter as well. Here $\#b(x)$
counts the occurrences of the symbol $b$.
\end{theorem}

The point of the threshold $1/2$ is that every binary word has a
symbol occupying at least half its positions. For $p<1/2$ a
slightly \emph{longer} constant word of this symbol will, with high
probability, have a trace that fits entirely in the original word.
This lets us compare two experiments. One changes a random sparse
set of input blocks before transmission. The other changes the
distribution of the masks on these blocks and always produces a
subsequence of the original input. The first experiment pays
capacity per extra input letter. If the residual variance vanished,
the second would earn strictly more per extra letter.

\subsection{A quantitative consequence of zero residual variance}

Put $a=C'(p)$, let $X\sim\mu_n$, and let $M$ be the independent
mask as in Section~\ref{main:align}. Use the true information
density
\[
 i_n(x,y)=\log\frac{W_{n,p}(y\mid x)}{(\mu_n W_{n,p})(y)}
\]
on pairs of positive probability. Define
\begin{align*}
 R(x,M)&=i_n(x,x[M])-a|x[M]|,\\
 \sigma_n^2&=\frac1n\mathbb E\operatorname{Var}(R(X,M)\mid X).
\end{align*}
If $V_{\rm fixed}(p)=0$, then
\begin{equation}\label{pos:rate}
                \sigma_n=O_p\big(n^{-1/4}\log^{5/4}(2n)\big).
\end{equation}
Indeed, use \eqref{var:distance} with coefficient $-a$ and fixed
window $n$, and send the larger word length to infinity through
good words. The limiting root is zero by Theorem~\ref{var:variance} and
Theorem~\ref{var:derivative}. This bounds
$(\mathbb E_{\mu_n}v_n(X;-a)/n)^{1/2}$ by $c_6\eta_n$. Passing
to the true information density costs at most $4/\sqrt n$ by
\eqref{var:rootcompare}. This use of an averaged bound with a rate
is important since we will condition on rare local patterns.

For any new mask experiment that keeps the same input law, write
$\Lambda(X,M)$ for its conditional density relative to the original
mask. Let $\widetilde Y$ denote its trace, and write $\mathbb E$ for
expectation with respect to the original experiment in expressions
involving $\Lambda$. Then
\begin{equation}\label{pos:tangent}
 I(X;\widetilde Y)
 \ge nC+a(\mathbb E|\widetilde Y|-np)
              -\sqrt n\,\sigma_n\sqrt{\mathbb E(\Lambda-1)^2}.
\end{equation}
Here $\mathbb E|\widetilde Y|$ refers to the new output. To prove this,
first note $I(X;\widetilde Y)\ge\mathbb E[\Lambda i_n(X,X[M])]$.
The difference is the expected divergence of the new posterior
input law from the original posterior at the new trace, by the
chain rule. All supports are compatible. Next
$\mathbb E(\Lambda-1\mid X)=0$, so the change in expectation of
$R$ equals
\[
 \mathbb E\big[(\Lambda-1)(R-\mathbb E[R\mid X])\big].
\]
Apply Cauchy--Schwarz and $I(X;Y)\ge nC$. In particular the
fluctuation of the conditional mean as a function of $X$ is
irrelevant to this estimate.

\subsection{A comparison using longer words}

\begin{proposition}[Subsequence criterion]\label{pos:fit}
Fix $p$ and suppose there exist constants $A,c,d>0$, $B<\infty$
and an unbounded sequence of lengths $l$ with the following
properties. There is a set $E_l$ of $l$-bit words of probability
$\alpha_l=\mu_l(E_l)\ge 2^{-Al}$. There is an integer $m=m(l)$
with $(1+d)l\le m\le Bl$. Each $x\in E_l$ admits an $m$-bit word
$z(x)$ satisfying
\begin{equation}\label{pos:fits}
       \Pr\{W_{m,p}(z(x))\npreceq x\}\le 2^{-cl}.
\end{equation}
Here a channel applied to a word denotes a random trace.
Then $V_{\rm fixed}(p)>0$.
\end{proposition}

\begin{proof}
Suppose the variance is zero. Abbreviate $\alpha=\alpha_l$ and
$\epsilon_l=2^{-cl}$. Let
\[
 L=\log\frac{1}{\min(p,1-p)},\quad
 n=\lceil 2^{Hl}\rceil,\quad \theta=n^{-3/4},\quad
 N=\lfloor n/l\rfloor,\quad u=N\theta\alpha ,
\]
where $H>4(A+L+1)$ is fixed. In particular $u\to\infty$ and
$\log n=O(l)$. Use the first $N$ disjoint blocks of length $l$,
leaving any remainder alone. Independently at each block toss a
coin of mean $\theta$, independently of the input. Change the block
if it belongs to $E_l$ and its coin succeeds. Write $S$ for the
number changed. Stationarity gives $\mathbb E S=u$ without any
assumption of independent input blocks.

Replace each changed block $x$ by $z(x)$, forming a random word
$X^+$ of length $n^+=n+(m-l)S$. Pass it through the ordinary
channel, using independent masks on its blocks, to obtain $Y^+$.
Since all dependence on $X$ passes through $X^+$, the finite
bound \eqref{var:sandwich} gives
\begin{equation}\label{pos:upper}
 I(X;Y^+)\le H(n^+)+\mathbb E A_{n^+}(p,0)
           \le nC+C(m-l)u+O_B(\log(2n)).
\end{equation}
The entropy $H(n^+)$ here is that of a random integer, and $H$
in the choice of $n$ is a numerical exponent. The inequality uses
$n^+\le Bn$.

Couple this to a trace $\widetilde Y$ of the original word. On
unchanged blocks keep the original mask. On each changed block use
the trace of $z(x)$ if it embeds in $x$, choosing the first
embedding in lexicographic order to specify its mask in $x$.
Otherwise use the empty trace and the all-zero mask. If $F$ is
the number of failures then $\mathbb E F\le u\epsilon_l$. Hence
\begin{equation}\label{pos:length}
 \mathbb E|\widetilde Y|-np\ge p(m-l)u-mu\epsilon_l.
\end{equation}
The original $Y^+$ can lose at most $m$ letters per failure.
For an upper bound on $I(X;\widetilde Y)$, given $Y^+$ specify $F$
and, for each failure, the start and end boundaries in $Y^+$ of
the substring that was lost. These positions suffice even if
several substrings touch. Thus
\begin{align}
 I(X;\widetilde Y)&\le I(X;Y^+)+H(\widetilde Y\mid Y^+),\nonumber\\
 H(\widetilde Y\mid Y^+)
 &\le \log(N+1)+2u\epsilon_l\log(Bn+1)=o(ul).\label{pos:repair}
\end{align}
This comparison charges only failed embeddings, with no need to tell
the receiver where the successful changes took place.

For the lower bound we must average the coins \emph{before}
estimating the second moment of the mask density. Given $X$, the
new masks on the blocks are independent. Conditional on a change,
the chosen mask has some probability distribution on $\{0,1\}^l$.
Its density $D$ relative to the ordinary mask is at most $2^{Ll}$
since every atom of the latter has probability at least $2^{-Ll}$.
Thus $\mathbb E D^2\le 2^{Ll}$ for this one-block comparison.
On eligible blocks the actual density is $1+\theta(D-1)$,
and on the others it is one. Consequently
\begin{align*}
 \mathbb E[(\Lambda-1)^2\mid X]
 &\le (1+\theta^2 2^{Ll})^N-1\\
 &\le 2N\theta^2 2^{Ll}
\end{align*}
for large $l$, since $N\theta^2 2^{Ll}\to0$. The contribution in
\eqref{pos:tangent}, divided by $ul$, is at most
\[
 \frac{\sqrt{2nN}\,\theta\,\sigma_n\,2^{Ll/2}}{N\theta\alpha l}
   \le O\left(\frac{\sigma_n}{\sqrt l}\,2^{(A+L/2)l}\right)
   =o(1)
\]
by \eqref{pos:rate} and the choice of $H$. Combining
\eqref{pos:tangent} and \eqref{pos:length} yields
\[
 I(X;\widetilde Y)\ge nC+ap(m-l)u-o(ul).
\]
By \eqref{pos:upper} and \eqref{pos:repair} this would give
$(ap-C)(m-l)u\le o(ul)$. Since $m-l\ge dl$, this contradicts
\eqref{main:derstrict}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{pos:half}]
Take $E_l$ from \eqref{pos:criterion}, and for each eligible $x$
take $z(x)$ to be constant in a most frequent symbol. Choose
$m=\lfloor (1+\delta/(2p))l\rfloor$. The mean survivor count is
at most $(p+\delta/2)l$. Whenever the count is at most
$(p+\delta)l$ the new trace embeds. The binomial upper tail at this
linear deviation is exponentially small. Indeed Markov's inequality
with $e^{tK}$ gives the upper bound
\[
 \exp\left\{l\left[(1+\delta/(2p))\ln(q+pe^t)
                        -t(p+\delta)\right]\right\},
\]
whose exponent per letter vanishes at zero with derivative
$-\delta/2$. A fixed sufficiently small $t>0$ works. Apply
Proposition~\ref{pos:fit}. For $p<1/2$ take $\delta=1/2-p$ and
all words.
\end{proof}

\begin{corollary}\label{pos:rare}
If the residual variance is zero, then for every $\delta>0$ the
probabilities in \eqref{pos:criterion} decay faster than every
exponential in $l$. In particular this rules out zero residual
variance whenever a constant word of each length $l$ has
probability at least $b^l$ for some $b>0$.
\end{corollary}
\begin{proof}
Any failure of the asserted decay supplies an unbounded sequence
as in Theorem~\ref{pos:half}. For constant words take
$\delta=(1-p)/2$.
\end{proof}

The result concerns the optimal stationary law. A lower bound
on constant-word probabilities for a convenient trial input gives
no such conclusion. The proof uses an exponential separation between
the block length $l$ and total length $n$. It is an existence argument,
with no estimate of a practical length at which the effect becomes
visible.

\subsection{A finite lower bound for the residual}

One can retain the scales in the proof of Proposition~\ref{pos:fit}.
This gives a lower bound that uses no rare-word probabilities when
$p<1/2$. Its main role is to separate the finiteness of a certificate
from its numerical cost.

\begin{corollary}\label{pos:certificate}
Let $0<p<1/2$ and take integers $1\le l<m$ and $N\ge1$.
Put $n=Nl$, choose $0<\theta<1$, and write
\[
 u=N\theta,\quad
 \delta=\Pr\{\operatorname{Bin}(m,p)>\lceil l/2\rceil\},\quad
 D=\left((1+\theta^2\min(p,q)^{-l})^N-1\right)^{1/2}.
\]
With $a=C'(p)$, $L=\log(Nm+1)$, $C=C(p)$ and $\mathcal E_n$
from \eqref{var:error} for zero reward, one has
\begin{equation}\label{pos:bound}
 \sqrt{V_{\rm fixed}(p)}\ \ge\
 \frac{u\big((pa-C)(m-l)-(am+2L)\delta\big)-3L}
      {\sqrt n\,D}-\mathcal E_n .
\end{equation}
For each such $p$, some finite choice of these parameters with
rational $\theta$ makes the right side strictly positive.
\end{corollary}
\begin{proof}
Take all words as eligible and replace by $m$ copies of a majority
symbol. A failure requires more than $\lceil l/2\rceil$ survivors.
Inequality \eqref{pos:tangent} holds for any value of the residual
variance, with second moment cost at most $\sqrt n\,\sigma_n D$.
The gain in expected count is at least $p(m-l)u-mu\delta$.
In \eqref{pos:upper} the two length costs together are at most
$2L$, and in \eqref{pos:repair} the additional cost is at most
$L+2u\delta L$. Rearranging and applying \eqref{var:rooterr} at
coefficient $-a$ gives \eqref{pos:bound}.

Take $1<\lambda<1/(2p)$, $m=\lfloor\lambda l\rfloor$ and
$N=2^{Hl}$ with $H$ a positive multiple of four exceeding
$4(1+\log(1/\min(p,q)))$. Set $\theta=N^{-3/4}$. For large $l$,
$\delta$ is exponentially small, by the moment estimate in the proof of
Theorem~\ref{pos:half}. Thus the numerator divided by $ul$
tends to $(pa-C)(\lambda-1)>0$. Moreover
$D\le\sqrt{2N}\theta\min(p,q)^{-l/2}$ eventually. Consequently
$\sqrt n D\,\mathcal E_n/(ul)\to0$ by Theorem~\ref{var:effective}.
This proves finite positivity. For computable $p$, strict positivity
of a trial bound can be certified by successively refining the
enclosures of its entries. Dovetail the trials, giving the first
$j$ choices precision $2^{-j}$ at stage $j$, so that a zero bound
at an earlier choice cannot prevent termination.
\end{proof}

\section{From individual rows to a joint Gaussian law}
\label{code:rows}

The proof of the coding theorem uses two different experiments on the
same deletion mask. In the first, a receiver sees the traces of several
consecutive blocks separately. A likelihood ratio then factors over the
blocks, even for a code whose symbols have arbitrary dependence. In the
second, the receiver sees only the concatenation. A decoder can search
over the possible places to cut this string. We choose the blocks long
enough that the logarithm of the number of cuts is negligible on the
scale of the fluctuations. The blocks also have to be short enough
that a word with high total mean score has few blocks of low mean score.

Throughout the coding argument set the input reward $g=0$ and allow
\[
 p_n\longrightarrow p\in(0,1),\qquad q_n=1-p_n,\quad q=1-p,\qquad
 C_n=C(p_n).
\]
At length $n$ every block uses the same survival probability $p_n$,
including in the definitions of $P_l,Q_l,J_l,d_l$ for a block of
length $l$. The probability $\Pr_x$ holds the entire input word $x$
fixed and samples the independent mask. Constants in estimates below
can be taken uniform for $p_n$ in a compact subinterval of $(0,1)$.
We use $V_{\rm iid}(p)$ and $\beta(p)$ from
Theorem~\ref{var:variance} and write
\begin{equation}
 \Sigma(p)=
 \begin{pmatrix}
 V_{\rm iid}(p)&\beta(p)\\
 \beta(p)&pq
 \end{pmatrix},
 \qquad (G,B)\sim N(0,\Sigma(p)).
 \label{code:sigma}
\end{equation}
The matrix is positive semidefinite by the variance identity for
linear combinations. Its first diagonal entry is positive by
Theorem~\ref{main:strict}. No assumption on its determinant will be made.

\subsection{The block size and the mean score}

Let $s=2^{\lfloor (3/5)\log n\rfloor}$, and split $x$ from the left
into full blocks of length $s$ followed, if necessary, by one shorter
block. Write $b=\lceil n/s\rceil$ for the number of nonempty blocks,
$s_i$ for their lengths, and $x_i$ for their contents. Let $Y_i$ be
their traces and $K_i=|Y_i|$. Put
\begin{align}
 Z&=\sum_{i=1}^b J_{s_i}(x_i,Y_i),&
 d(x)&=\sum_{i=1}^b d_{s_i}(x_i),&
 K&=\sum_{i=1}^b K_i. \label{code:block}
\end{align}
In particular, $d(x)=\mathbb E_x Z$. This is the score for the
separated experiment. The notation $d(x)$ will always include the
choice of partition, in contrast to $d_n(x)$ for a single block.

For the following estimates let $L_n=\log(2n)$ and put
\[
 R_n=b\big(\log(s+1)+3\big)=O(n^{2/5}L_n)=o(\sqrt n).
\]
The row bound in Lemma~\ref{var:good} gives
\begin{equation}
 \sum_{i=1}^b \big(d_{s_i}(x_i)-s_i C_n\big)_+\le R_n,\qquad
 d(x)\le nC_n+R_n,
 \label{code:surplus}
\end{equation}
where $u_+=\max(u,0)$. In particular this bounds the \emph{sum}
of all favorable deviations. Control of only the signed difference
would allow cancellation with large deficits.

Define
\[
 \mathcal H_n=\{x\in\{0,1\}^n\mid
                 d(x)\ge nC_n-\sqrt n\,L_n^2\}.
\]
Call a full block bad if $d_s(x_i)<s C_n-s^{1/4}$ and good otherwise.
With $N_-(x)$ the number of bad full blocks, define
$\rho_n(x)=sN_-(x)/n$. By \eqref{code:surplus}, for $x\in\mathcal H_n$,
\begin{align}
 s^{1/4}N_-(x)
 &\le \sum_i (s_i C_n-d_{s_i}(x_i))_+
 \le \sqrt n\, L_n^2+R_n, \notag\\
 \rho_n(x)&\le \frac{s^{3/4}}{n}(\sqrt n\,L_n^2+R_n)
           =O(n^{-1/20}L_n^2).
 \label{code:bad}
\end{align}
Thus even $\rho_n(x)L_n^2$ tends to zero uniformly on $\mathcal H_n$.
The final fragment can always be set aside at a cost of fewer than
$s$ input symbols. For a fixed word length $r$, the number of
starting positions of $r$-words crossing any block boundary is at most
$(b-1)(r-1)$. Consequently Lemma~\ref{var:good} also gives, for each fixed
binary word $w$ of length $r$,
\begin{equation}
 \sup_{x\in\mathcal H_n}
 \left|\frac{1}{n}\sum_{j=1}^{n-r+1}
 \mathbf{1}\{x_j^{j+r-1}=w\}-\mu(p,0)([w])\right|\longrightarrow0.
 \label{code:freq}
\end{equation}
Here $x_j^{j+r-1}$ denotes the letters at input positions $j$ through
$j+r-1$, and $\mu(p,0)([w])$ is the probability of that cylinder under
the stationary maximizer at $p$. Indeed the frequencies in the good
full blocks converge uniformly, and the omitted starting positions
have proportion at most $\rho_n(x)+s/n+br/n$.

The exponent $3/5$ can be replaced by any fixed $\alpha$ strictly
between $1/2$ and $2/3$. The lower endpoint comes from requiring
$(n/s)\log n=o(\sqrt n)$ for the cuts. The upper endpoint comes from
requiring $s^{3/4}n^{-1/2}L_n^4=o(1)$ in the variance bound. This
explains why a block size chosen solely to make the cuts inexpensive
might be too large.

\subsection{A uniform limit for the separated experiment}

\begin{proposition}[Joint limit for deterministic words]\label{code:joint}
For every sequence $x=x(n)\in\mathcal H_n$,
\begin{equation}
 U_n(x)=
 \left(\frac{Z-d(x)}{\sqrt n},\frac{K-np_n}{\sqrt n}\right)
 \ \Longrightarrow\ (G,B)
 \quad\text{under }\Pr_x.
 \label{code:jointlaw}
\end{equation}
The convergence of probabilities is uniform in these words on every
fixed Borel set whose boundary has zero probability under $(G,B)$.
For each bounded sequence of real numbers $t_n$,
\begin{equation}
 \sup_{x\notin\mathcal H_n}
 \Pr_x\{Z\ge nC_n+t_n\sqrt n\}=O(L_n^{-2}).
 \label{code:far}
\end{equation}
An empty supremum of nonnegative probabilities is taken as zero.
\end{proposition}

\begin{proof}
Write
\[
 T_i=(J_{s_i}(x_i,Y_i)-d_{s_i}(x_i),\, K_i-s_ip_n).
\]
For fixed $x$ these are independent centered vectors. For every $i$,
including a possible fragment, Lemma~\ref{var:tails} gives
\begin{equation}
 \mathbb E_x\|T_i\|^2\le c s_i L_n^2,\qquad
 \mathbb E_x\|T_i\|^4\le c s_i^2 L_n^4
 \label{code:moment}
\end{equation}
for a common constant $c$, with Euclidean norm. For the count
coordinate alone these bounds also follow by expanding the fourth
power of a centered binomial sum. The only terms surviving in
expectation have one index repeated four times or two indices each
repeated twice.

Let $\Sigma_n(x)=n^{-1}\sum_i\mathbb E_x [T_iT_i^{\mathsf T}]$, treating
the $T_i$ as column vectors. On the good full blocks,
$\mathbb E_x [T_iT_i^{\mathsf T}]/s$ converges to $\Sigma(p)$ uniformly
by Theorem~\ref{var:variance}. One can recover the off-diagonal entry by
subtracting the two marginal variances from the variance of their
sum and dividing by two. By \eqref{code:moment}, the contribution
of the remaining blocks to $\Sigma_n(x)$ is bounded in operator norm
by $c(\rho_n(x)+s/n)L_n^2$. Thus
\begin{equation}
 \sup_{x\in\mathcal H_n}\|\Sigma_n(x)-\Sigma(p)\|
 \longrightarrow0.
 \label{code:covlimit}
\end{equation}
In contrast, the rough bound $\operatorname{Var}_x Z\le cnL_n^2$
suffices outside $\mathcal H_n$. There the threshold in
\eqref{code:far} exceeds $d(x)$ by at least $\sqrt n L_n^2/2$ for
large $n$, so Chebyshev's inequality proves \eqref{code:far}.

For clarity we give the distributional step, in a form that also
records the size of the error for smooth tests. We use replacement
of one summand at a time, as in the Lindeberg method
\cite{code:Ch}. Let $N_i$ be independent centered Gaussian vectors
with the respective covariances of $T_i$, also independent of the
$T_i$. A square root of the covariance applied to a standard
two-dimensional normal defines $N_i$ even at a singular covariance.
For a bounded $C^3$ test function $f$ on $\mathbb R^2$ with bounded
derivatives through order three, Taylor expansion at the sum of all
other normalized vectors gives
\begin{align}
 &\left|\mathbb E_x f(U_n(x))-
           \mathbb E f\left(n^{-1/2}\sum_i N_i\right)\right|
 \notag\\
 &\hspace{6mm}\le
 \frac{\|D^3 f\|_\infty}{6 n^{3/2}}
      \sum_i\big(\mathbb E_x\|T_i\|^3+\mathbb E\|N_i\|^3\big)
 \le c'\|D^3 f\|_\infty \sqrt{s/n}\,L_n^3 .
 \label{code:replacement}
\end{align}
In each replacement the constant, linear and quadratic terms cancel
after conditioning on the other vectors. The norm on $D^3f$ is the
supremum of its trilinear operator norm. The final inequality uses
\eqref{code:moment}, the bound on the norm of the covariance square
root by $(\mathbb E_x\|T_i\|^2)^{1/2}$, and
$\sum_i s_i^{3/2}\le n\sqrt s$.

The Gaussian sum on the left of \eqref{code:replacement} after
normalization has law $N(0,\Sigma_n(x))$. Its positive semidefinite
covariance square root converges to $\Sigma(p)^{1/2}$ along every
sequence in $\mathcal H_n$. Indeed these roots are bounded, and
every subsequential limit is positive semidefinite and squares to
$\Sigma(p)$, which determines the root uniquely. Coupling the sums
in law using a single standard normal and applying bounded convergence
gives the desired limit for smooth tests. To pass to continuity sets,
one may approximate their indicators from above and below by smooth
functions in $[0,1]$. For a set $A$, convolve the indicator of its
$2\delta$-neighborhood with a smooth nonnegative density supported on
the ball of radius $\delta$ for the upper bound, and use the analogous
upper bound for the complement to get the lower one. The discrepancy
is supported within $3\delta$ of the boundary. Its limiting Gaussian
mass tends to zero as $\delta\downarrow0$. Uniformity follows since
any violating subsequence would supply a sequence of words violating
the same conclusion.
\end{proof}

We will often use this proposition with a threshold tending to $t$ in
the first coordinate and with the second coordinate restricted to a
Borel set $D$. It suffices that
\[
 \Pr\{B\in\partial D\}=0,\qquad
 \Pr\{G=t,\,B\in D\}=0.
\]
Indeed, sandwich the first threshold between $t-\delta$ and
$t+\delta$ and then let $\delta$ decrease to zero through continuity
points. Here $B$ and $G$ both have continuous marginal laws, so an
interval of any fixed endpoints and any real threshold qualify.
This argument concerns windows of positive limiting probability.
It gives no relative estimate for the probability at a single
lattice value of $K$.

\subsection{An ensemble with a uniform centering}

For a coding lower bound, every selected message should have a high
mean score. We will also need to test a candidate input on strings
generated by a different message. Both tasks can be handled by one
conditioning of a product distribution.

\begin{lemma}[Input restriction]\label{code:ensemble}
Let $\Pi_n=\bigotimes_i P_{s_i}$, where $P_l$ maximizes the $l$-bit
mutual information at $p_n$. There exist subsets
$\mathcal A_n\subset\mathcal H_n$ with $a_n=\Pi_n(\mathcal A_n)\to1$
such that
\begin{align}
 &\sup_{x\in\mathcal A_n}|d(x)-nC_n|=o(\sqrt n), \label{code:center}\\
 &\left(\frac{Z-nC_n}{\sqrt n},\frac{K-np_n}{\sqrt n}\right)
 \Longrightarrow (G,B)
 \quad\text{uniformly for }x\in\mathcal A_n.
 \label{code:centerclt}
\end{align}
Uniformity in \eqref{code:centerclt} is on fixed continuity sets as
in Proposition~\ref{code:joint}. Let $\widetilde\Pi_n$ be $\Pi_n$
conditioned on $\mathcal A_n$. For any fixed strings
$y_1,\ldots,y_b$ with $|y_i|\le s_i$,
\begin{equation}
 \mathbb E_{X\sim\widetilde\Pi_n}\,
 2^{\sum_i J_{s_i}(X_i,y_i)}
 \le \frac{8^b}{a_n}.
 \label{code:wrong}
\end{equation}
An impossible transition has score $-\infty$ and contributes zero
after exponentiation.
\end{lemma}

\begin{proof}
The divergence identity and the finite-window capacity bound
from Proposition~\ref{stat:window} and Proposition~\ref{stat:capacity} give
\begin{align*}
 \mathbb E_{\Pi_n} d(X)
 &=\sum_i\left[
 I_{s_i}(P_{s_i})+
 D(P_{s_i}W_{s_i,p_n}\Vert Q_{s_i})\right]\ge nC_n .
\end{align*}
By \eqref{code:surplus},
$\mathbb E_{\Pi_n}(d(X)-nC_n)_+\le R_n$. The expectation of the
negative part can be no larger. Thus
$\mathbb E_{\Pi_n}|d(X)-nC_n|\le 2R_n$. Set
\[
 \eta_n=(2R_n/\sqrt n)^{1/2},\qquad
 \mathcal A_n=\{x\mid |d(x)-nC_n|\le\eta_n\sqrt n\}.
\]
For all sufficiently large $n$ this is a subset of $\mathcal H_n$
and $1-a_n\le\eta_n$ by Markov's inequality. Only these $n$ are
needed. This proves \eqref{code:center}, and
\eqref{code:centerclt} follows from \eqref{code:jointlaw} by a
uniformly vanishing translation.

For the last assertion, restriction of a nonnegative integrand to
$\mathcal A_n$ followed by normalization costs a factor at most
$1/a_n$. Before restriction, independence and Lemma~\ref{var:reference}
give
\[
 \mathbb E_{\Pi_n}\,2^{\sum_i J_{s_i}(X_i,y_i)}
 =\prod_i\frac{(P_{s_i}W_{s_i,p_n})(y_i)}{Q_{s_i}(y_i)}
 \le 8^b.
\]
Each denominator is positive. After restriction the input blocks
may have dependence, which explains the order of this computation.
\end{proof}

In particular the input distribution used to select codewords is
chosen before observing any survivor counts. The estimate
\eqref{code:wrong} holds pointwise in the proposed strings. This
will allow cuts that are unlikely, or even impossible, under the
transmitted word.

\section{Coding with the trace length observed}
\label{code:coding}

We work throughout with an integer sequence $M=M_n$ for which
\begin{equation}
 t_n=\frac{\log M_n-nC_n}{\sqrt n}\longrightarrow t\in\mathbb R.
 \label{code:rate}
\end{equation}
By Corollary~\ref{stat:symmetry} and $C(p)\le p<1$, eventually $1<M_n<2^n$. The upper bound
on capacity also follows directly by conditioning on the independent
trace length. Given $K=k$, the output takes at most $2^k$ values.
Taking the mean bounds the mutual information by $np$.

For a code $\mathcal C$ and any experiment, let $\bar e(\mathcal C)$
denote the average error for the uniform message and
$e_{\max}(\mathcal C)$ the largest of its individual message errors.
For conditional experiments, perform the conditioning before taking
the maximum. We use $\bar e^*$ and $e_{\max}^*$ for the respective
infima over codes of the specified size. The achievability results
use distinct codewords and deterministic decoding. The lower bounds
also hold if randomized encoders and decoders are admitted. For
a shared random seed independent of message and channel one can
condition on the seed in an average-error lower bound and then
average. Such a lower bound of course applies to maximal error.

Write
\[
 U=\frac{K-np_n}{\sqrt n},\qquad E_n(D)=\{U\in D\},\qquad
 F_D(u)=\Pr\{G\le u\mid B\in D\}.
\]
We use a Borel set $D\subset\mathbb R$ with
$\Pr\{B\in D\}>0$ and $\Pr\{B\in\partial D\}=0$. In particular,
$D=\mathbb R$ is allowed. The window experiment is the independent
channel conditioned on $E_n(D)$. Its conditioning event has probability
$\pi_n(D)$ independent of the input, tending to
$\pi(D)=\Pr\{B\in D\}$ by the count marginal of
Proposition~\ref{code:joint}. The observed trace determines whether
the event holds. We indicate this experiment by a subscript $D$.

\begin{theorem}[Observable windows]\label{code:windows}
For \eqref{code:rate} there is a sequence of deterministic codes
$\mathcal C_n$ of size $M_n$ on the joined output such that, for
every $D$ as above,
\begin{equation}
 \bar e_D^*\ \longrightarrow\ F_D(t),\qquad
 e_{\max,D}^*\ \longrightarrow\ F_D(t),\qquad
 e_{\max,D}(\mathcal C_n)\ \longrightarrow\ F_D(t).
 \label{code:windowclaim}
\end{equation}
The codes can be chosen independently of $D$. Even a receiver who
sees the separate traces has limiting optimal average error $F_D(t)$.
\end{theorem}

The proof builds on the likelihood threshold argument of
Verd\'u and Han \cite[Theorem~4]{code:VH} and the use of an auxiliary
output distribution in finite-length converses
\cite[Theorems~26--27]{PPV}. The packing step uses the threshold
principle of Feinstein's bound as presented in \cite[Theorem~1]{PPV}.
We give the inequalities explicitly because both the output
experiment and the treatment of false decisions will change during
the proof.

\subsection{Converse with an arbitrary observed event}

For now give the receiver the entire tuple $\mathbf y=(y_1,\ldots,y_b)$.
Let $W^{\rm sep}(\cdot\mid x)=\bigotimes_i W_{s_i,p_n}(\cdot\mid x_i)$
and $Q^{\rm sep}=\bigotimes_i Q_{s_i}$. Then
\[
 W^{\rm sep}(\mathbf y\mid x)=
 2^{Z(x,\mathbf y)}Q^{\rm sep}(\mathbf y).
\]
This equality also holds at an impossible tuple with our convention
for a score of $-\infty$.

\begin{lemma}[Success below a threshold]\label{code:low}
Let $E$ be any set of output tuples. For every code with $M$
equiprobable messages and every real $\gamma$, under the independent
mask,
\begin{equation}
 \Pr\{\text{correct},\,E,\,Z\le\log M-\gamma\}
 \le 2^{-\gamma}Q^{\rm sep}(E).
 \label{code:loweq}
\end{equation}
For every $\lambda>0$, all but a fraction at most
$2^{-\gamma}Q^{\rm sep}(E)/\lambda$ of the messages have individual
probability at most $\lambda$ for the event on the left.
\end{lemma}

\begin{proof}
Let $P_m$ be the input distribution for message $m$ and
$r_m(\mathbf y)$ the probability of deciding $m$ on tuple $\mathbf y$.
For each tuple, $\sum_m r_m(\mathbf y)\le1$. On the stated score
event replace $W^{\rm sep}(\mathbf y\mid x)$ by its upper bound
$M2^{-\gamma}Q^{\rm sep}(\mathbf y)$ and then drop the score
restriction. The resulting sum is
\[
 2^{-\gamma}
 \sum_{\mathbf y\in E}Q^{\rm sep}(\mathbf y)
 \sum_m r_m(\mathbf y)\sum_x P_m(x)
 \le 2^{-\gamma}Q^{\rm sep}(E).
\]
The last assertion follows from the mean over messages. The same
proof works conditionally on a shared seed, with the second assertion
applied to the probabilities averaged over that seed.
\end{proof}

Because $Q_{s_i}$ is a channel output law, its length marginal is
$\operatorname{Bin}(s_i,p_n)$ exactly. Thus
$Q^{\rm sep}(E_n(D))=\pi_n(D)$, and the penalty
$2^{-\gamma}$ in \eqref{code:loweq} survives conditioning on any
positive-probability count set without enlargement. A distinct
issue for a rare count event is controlling the high-score part.

Put $\gamma_n=n^{1/4}$ and $\theta_n^-=\log M_n-\gamma_n$. With
$\Pr_x$ still denoting the independent mask, define
\[
 H_{n,D}(x)=
 \Pr_x\{Z>\theta_n^-\mid E_n(D)\},\qquad
 \Xi_n(x)=\frac{nC_n-d(x)}{\sqrt n}.
\]
We will use a slightly stronger estimate than the converse requires.
For every fixed $u\ge0$,
\begin{align}
 \limsup_n\,\sup_x H_{n,D}(x)&\le 1-F_D(t), \label{code:univ}\\
 \limsup_n\,\sup_{\Xi_n(x)\ge u} H_{n,D}(x)
 &\le 1-F_D(t+u). \label{code:deficit}
\end{align}
For $x$ outside $\mathcal H_n$, \eqref{code:far} applies after
division by $\pi_n(D)$, which is bounded away from zero for large
$n$. Inside $\mathcal H_n$ the threshold on the centered coordinate is
\[
 \frac{\theta_n^--d(x)}{\sqrt n}
 =t_n-\frac{\gamma_n}{\sqrt n}+\Xi_n(x).
\]
It is bounded below by $t-o(1)$ uniformly by
\eqref{code:surplus}, and by $t+u-o(1)$ on the restricted set.
Now use \eqref{code:jointlaw} with these lower thresholds.
Continuity of $F_D$ follows from the continuous marginal of $G$.

For a uniform message and the resulting random input $X$, the
conditional success probability is at most
\begin{equation}
 2^{-\gamma_n}+\mathbb E H_{n,D}(X).
 \label{code:success}
\end{equation}
Here the law of $X$ is unchanged by the count event. Inserting
\eqref{code:univ} proves the lower bound on average error in
Theorem~\ref{code:windows}, also for the separated experiment. The
bound for the joined trace follows by allowing a decoder of the tuple
to concatenate its entries first.

\subsection{Packing on the concatenated trace}

For any proposed input $x$ and observed binary string $y$ of length
at most $n$, define the test
\begin{equation}
 A_x(y)=\mathbf{1}\left\{
 \max_{\substack{y_1\cdots y_b=y\\ |y_i|\le s_i}}
 \sum_i J_{s_i}(x_i,y_i)>\theta_n^+\right\},
 \qquad
 \theta_n^+=\log(2M_n)+R_n+2\gamma_n.
 \label{code:pass}
\end{equation}
Empty pieces are allowed. Every admissible vector of lengths
determines its pieces uniquely, so at most $(s+1)^b$ divisions need
be considered. The correct division always occurs in this list.
In particular, if $Y$ is the joined trace from $x$, then
\begin{equation}
 \{A_x(Y)=0\}\subset\{Z\le\theta_n^+\}.
 \label{code:true}
\end{equation}
The event on the left depends only on the joined trace. The event on
the right uses the true tuple and is employed only in the analysis.

\begin{lemma}[Uniform bound on false matches]\label{code:pack}
For all sufficiently large $n$ there are $M_n$ distinct words
$x(1),\ldots,x(M_n)$ in $\mathcal A_n$ such that, for every $m$,
\begin{equation}
 \Pr_{x(m)}\{\exists l\ne m\text{ with }A_{x(l)}(Y)=1\}
 \le 2^{-\gamma_n}.
 \label{code:budget}
\end{equation}
The probability is under the original independent channel with its
joined trace. The same codebook works for all count events.
\end{lemma}

\begin{proof}
Sample $2M_n$ words independently from $\widetilde\Pi_n$. Fix the
transmitted label $m$, its word, and the output it produces. For any
other label $l$, Markov's inequality and \eqref{code:wrong} bound the
probability over its word of passing one given division by
$2^{-\theta_n^+}8^b/a_n$. Taking a union bound over all divisions
and all other labels gives
\[
 (2M_n)(s+1)^b\,2^{-\theta_n^+}\frac{8^b}{a_n}
 =\frac{2^{-2\gamma_n}}{a_n},
\]
where $R_n=b\log(8(s+1))$. The bound is independent of the fixed word
and output. For each realized book take the mean, over labels, of their channel
probabilities of at least one false match. Its expectation over the
sampling of the book is bounded by the displayed quantity. There is
therefore a realization with this mean at most $2^{-2\gamma_n}/a_n$. Fewer than half the labels can have
probability greater than $2^{-\gamma_n}$ for large $n$, since
$2^{-\gamma_n}/a_n\to0$. Retain any $M_n$ others, leaving the threshold
unchanged. Removing competitors only decreases the probabilities.

To check distinctness, \eqref{code:rate} and $R_n=o(\sqrt n)$ give
$(\theta_n^+-nC_n)/\sqrt n\to t$. Equations
\eqref{code:centerclt} and \eqref{code:true} imply
\[
 \liminf_n\inf_{x\in\mathcal A_n}
 \Pr_x\{A_x(Y)=1\}\ \ge\ \Pr\{G>t\}>0.
\]
If two retained words were identical, one would pass the test for
the other with at least this uniformly positive lower bound up to a
vanishing error. This contradicts \eqref{code:budget} for large $n$.
\end{proof}

At this stage one could accept the unique label passing
\eqref{code:pass} to prove the window upper bound. For a fixed
survivor count the same test has a different difficulty. The
unconditional central limit theorem controls a window average of the
probability of missing the transmitted word. It need not control the
miss probability at an individual count. We next modify the test to
transfer a bound averaged over smaller counts to each larger one.

\subsection{A deterministic decision rule for all counts}

Let $w_n(j)=\binom nj p_n^j q_n^{n-j}$ and let $W_{n,[k]}$ denote the
channel choosing exactly $k$ positions uniformly out of $n$. We write
$\Pr_{x,k}$ for its probability law with input $x$.
The independent experiment conditional on $K=k$ has this law.
For $0\le j\le k$ and a string $y$ of length $k$, define the
averaging operator
\[
 (T_{k,j} f)(y)=\binom kj^{-1}
 \sum_{\substack{S\subset\{1,\ldots,k\}\\|S|=j}} f(y_S),
\]
where $y_S$ reads the selected symbols in order. When $j=0$ it
evaluates $f$ at the empty word. The exact identity
\begin{equation}
 \mathbb E_{x,k}(T_{k,j} f)(Y)=\mathbb E_{x,j} f(Y)
 \label{code:thin}
\end{equation}
holds for every function on strings of length $j$. Each particular
$j$-subset of input positions is contained in
$\binom{n-j}{k-j}$ possible $k$-subsets and thus has probability
$\binom{n-j}{k-j}/(\binom nk\binom kj)=1/\binom nj$ after the two
selections. Repeated letters cause no ambiguity in this counting of
positions.

For a fixed codebook of Lemma~\ref{code:pack}, abbreviate
$A_{x(m)}$ to $A_m$. On an observed $y$ of length $k$ calculate
\begin{equation}
 S_m(y)=\sum_{j=0}^k w_n(j)(T_{k,j}A_m)(y),\qquad
 \delta_n=2^{-\gamma_n/2}.
 \label{code:smoothed}
\end{equation}
Mark a candidate if $S_m(y)>\delta_n$. Decode the unique marked
candidate if there is one. If there is none or more than one, declare
an error, or assign a fixed message if a total map into the message
set is required. The latter can only improve success. The values
$S_m(y)$ are computed by finite sums without any random choices.
The weights are \emph{unconditional} binomial probabilities. Their sum
up to $k$ is allowed to be less than one.

\begin{lemma}[Transfer of a test]\label{code:transfer}
Use the decoder \eqref{code:smoothed}. For each message $m$ and every
$0\le k\le n$, the probability under $\Pr_{x(m),k}$ that any other
candidate is marked is at most $\delta_n$. For every nonempty
$I\subset\{0,\ldots,k\}$ with $w_n(I)=\sum_{j\in I}w_n(j)$,
the individual error $e_m(k)$ at count $k$ satisfies
\begin{equation}
 e_m(k)\le
 \Pr_{x(m)}\{Z\le\theta_n^+\mid K\in I\}
 +\frac{\delta_n}{w_n(I)}+\delta_n.
 \label{code:transfereq}
\end{equation}
For any nonempty $J\subset\{0,\ldots,n\}$, the conditional error
of the same message under independent retention satisfies
\begin{align}
 \Pr_{x(m)}\{\text{error}\mid K\in J\}
 &\le \Pr_{x(m)}\{Z\le\theta_n^+\mid K\in J\}
 +\frac{(n+1)\delta_n}{w_n(J)}+\delta_n.
 \label{code:windowfinite}
\end{align}
\end{lemma}

\begin{proof}
Set $A_{-m}(y)=\max_{l\ne m} A_l(y)$. By nonnegativity,
\[
 \max_{l\ne m}S_l(y)\le
 \sum_{j=0}^k w_n(j)(T_{k,j}A_{-m})(y).
\]
Using \eqref{code:thin}, the expectation of the right side at fixed
count $k$ is at most
\[
 \sum_{j=0}^n w_n(j)\mathbb E_{x(m),j} A_{-m}(Y)
 =\Pr_{x(m)}\{A_{-m}(Y)=1\}\le 2^{-\gamma_n}.
\]
Markov's inequality yields $2^{-\gamma_n}/\delta_n=\delta_n$ for
any other candidate to be marked. Taking the maximum before this
expectation avoids a factor equal to the number of messages.

For the transmitted message restrict the sum in
\eqref{code:smoothed} to $j\in I$ and denote this subsum by $S_{m,I}$.
It is bounded by $w_n(I)$ everywhere, and by $\delta_n$ on the event
that $m$ is unmarked. Thus
\begin{align*}
 w_n(I)\Pr_{x(m)}\{A_m(Y)=1\mid K\in I\}
 &=\mathbb E_{x(m),k} S_{m,I}(Y)\\
 &\le \delta_n+w_n(I)\Pr_{x(m),k}\{m\text{ marked}\}.
\end{align*}
After division, complementation, and use of \eqref{code:true},
adding the bound for any other mark proves \eqref{code:transfereq}.
Finally apply \eqref{code:transfereq} separately with $I=\{k\}$ at
each $k\in J$ and average with weights $w_n(k)/w_n(J)$. The penalty
from the middle term sums to $|J|\delta_n/w_n(J)$. This proves
\eqref{code:windowfinite}.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{code:windows}]
Use $J=\{k\mid(k-np_n)/\sqrt n\in D\}$. Its probability tends to
$\pi(D)>0$, so the last two terms of \eqref{code:windowfinite} tend
to zero. The first tends uniformly over messages to $F_D(t)$ by
\eqref{code:centerclt}, since all the selected words belong to
$\mathcal A_n$. This gives the maximal error upper bound with one
deterministic code for every fixed $D$. Combined with
\eqref{code:success} and \eqref{code:univ}, it proves all the claims.
\end{proof}

The receiver does not have to know an interval $I$ or $J$ to
implement the decision rule. The sets in Lemma~\ref{code:transfer}
can be chosen after the code has been fixed. For example, the
inequality for $e_m(k)$ holds with the infimum of its right side over
all nonempty subsets of $\{0,\ldots,k\}$. The proof uses no
concentration of the score conditional on a single length. The
decoder examines divisions and subsets. This construction gives no
polynomial bound on its computational cost.

\section{Exact survivor counts and the operational expansion}
\label{code:counts}

The two coordinates of the Gaussian in \eqref{code:sigma} admit
the decomposition
\begin{align}
 a&=\frac{\beta(p)}{pq}=C'(p)>0,&
 G_0&=G-aB, \label{code:regress}\\
 V_{\rm fixed}(p)&=V_{\rm iid}(p)-\frac{\beta(p)^2}{pq},&
 G_0&\sim N(0,V_{\rm fixed}(p)).
 \label{code:residual}
\end{align}
Here Theorem~\ref{var:derivative} and Theorem~\ref{main:strict} give the slope and
its sign. Since $\operatorname{Cov}(G_0,B)=0$ and the pair is jointly
Gaussian, $G_0$ and $B$ are independent. This also follows by factoring
their joint characteristic function and covers $G_0=0$ almost surely.
In particular $V_{\rm fixed}$ is nonnegative, and it is continuous
on $(0,1)$ by the continuity of $V_{\rm iid}$ and $\beta$. Write
\begin{equation}
 F_z(u)=\Pr\{G_0+az\le u\},\qquad z\in\mathbb R.
 \label{code:slice}
\end{equation}
The subscript is now a number for an exact normalized shift. For a
set $D$ the earlier notation $F_D$ gives its average,
\begin{equation}
 F_D(u)=\frac{1}{\pi(D)}\int_D F_z(u)\,\Pr\{B\in dz\}.
 \label{code:windowavg}
\end{equation}
When $V_{\rm fixed}(p)>0$, $F_z(u)=
\Phi((u-az)/\sqrt{V_{\rm fixed}(p)})$. When $V_{\rm fixed}(p)=0$,
$F_z(u)=\mathbf{1}\{u\ge az\}$. In both cases we will assert a limit
only at continuity points $u$ of $F_z$.

\subsection{Comparison at one count}

Use subscripts $[k]$ for performance under $W_{n,[k]}$. For a fixed
encoder $\mathcal P=(P_m)_{m\le M_n}$, write $r_{\mathcal P}(k)$
for the least achievable average error at count $k$, minimizing over
decoders. At each output choose a label maximizing the conditional
probability of the output given that label. For the uniform message,
this maximizes the contribution of that output to total success,
even among randomized rules. The same argument works for a fixed
realization of an independent seed known to both parties.

Two elementary facts about this function are important. First,
\begin{equation}
 r_{\mathcal P}(k)\le r_{\mathcal P}(j)\qquad(0\le j\le k\le n).
 \label{code:monotone}
\end{equation}
Indeed, uniformly subsample $j$ positions out of the $k$ observed
ones and use an optimal decoder for $j$. By \eqref{code:thin} this
attains $r_{\mathcal P}(j)$ with a randomized decoder, so the optimum
at $k$ can only be smaller. Second, the least average error for this
encoder on a window equals
\begin{equation}
 \mathbb E[r_{\mathcal P}(K)\mid E_n(D)].
 \label{code:windowencoder}
\end{equation}
The receiver knows $K$ and can use the appropriate optimal rule on
each of the disjoint sets of outputs of different lengths. The encoder
is kept fixed throughout \eqref{code:windowencoder}.

Both statements hold for the separated experiment as well. Given
$k$ total survivors, one can sample $j$ uniformly among their
concatenated positions, retaining the block index of each selected
position. Each subset of $j$ original inputs again has the same
probability, and the indicated block of a survivor depends only on
its original position. This simulates the entire tuple of shorter
traces, including its empty pieces.

\begin{theorem}[Simultaneous exact counts]\label{code:local}
Assume $p_n\to p\in(0,1)$ and \eqref{code:rate}. Use the single
sequence $\mathcal C_n$ from Theorem~\ref{code:windows} with the
decoder \eqref{code:smoothed}. For every integer sequence $k_n$
such that
\begin{equation}
 z_n(k_n)=\frac{k_n-np_n}{\sqrt n}\longrightarrow z\in\mathbb R
 \label{code:shift}
\end{equation}
and every resulting pair $(z,t)$ with
$\Pr\{G_0+az=t\}=0$,
\begin{equation}
 \bar e^*_{[k_n]}\longrightarrow F_z(t),\qquad
 e^*_{\max,[k_n]}\longrightarrow F_z(t),\qquad
 e_{\max,[k_n]}(\mathcal C_n)\longrightarrow F_z(t).
 \label{code:localclaim}
\end{equation}
The limiting lower bound also holds with all block boundaries
revealed at the receiver. Neither encoder nor decoder of
$\mathcal C_n$ is chosen using the sequence $k_n$ or the shift $z$.
\end{theorem}

\begin{proof}
For $h>0$ take the two intervals
\[
 D_+(z,h)=(z+h,z+2h),\qquad
 D_-(z,h)=(z-2h,z-h).
\]
Both have positive Gaussian mass. For large $n$ all counts in the
upper interval exceed $k_n$, and all in the lower one are smaller.
By \eqref{code:monotone} and \eqref{code:windowencoder}, for each
encoder,
\begin{align*}
 \mathbb E[r_{\mathcal P}(K)\mid E_n(D_+(z,h))]
 &\le r_{\mathcal P}(k_n)\\
 &\le\mathbb E[r_{\mathcal P}(K)\mid E_n(D_-(z,h))].
\end{align*}
Taking the infimum over encoders in each of the three expressions
preserves the inequalities. The two outside infima are exactly the
optimal window errors. In particular Theorem~\ref{code:windows} gives
\begin{equation}
 \liminf_n \bar e^*_{[k_n]}\ge F_{D_+(z,h)}(t).
 \label{code:localconv}
\end{equation}
The decoder with separated traces satisfies the same lower bound.

For the upper bound with a common code and maximal error, apply
\eqref{code:transfereq} to $\mathcal C_n$ with $k=k_n$ and
\[
 I=\{j\in\{0,\ldots,n\}\mid z_n(j)\in D_-(z,h)\}.
\]
For large $n$ the set is contained in $\{0,\ldots,k_n\}$, and
$w_n(I)\to\pi(D_-(z,h))>0$. Since all the chosen words belong to
$\mathcal A_n$, \eqref{code:centerclt} gives
\begin{equation}
 \limsup_n e_{\max,[k_n]}(\mathcal C_n)
 \le F_{D_-(z,h)}(t).
 \label{code:localach}
\end{equation}
This step does not require commuting a maximum over messages with
an average over counts.

In either interval the shift $aB$ differs from $az$ by at most
$2ah$. Independence in \eqref{code:regress} yields
\[
 F_z(t-2ah)\le F_{D_\pm(z,h)}(t)\le F_z(t+2ah).
\]
Letting $h\downarrow0$ after the limit in $n$ and using continuity
at $t$ proves \eqref{code:localclaim}, by the ordering of optimal
average error, optimal maximal error and the achieved maximal error.
\end{proof}

For instance, when $V_{\rm fixed}(p)=0$, the theorem gives
vanishing error whenever $t<az$ and error tending to one whenever
$t>az$. No value at equality can be deduced merely from this
argument. More generally, taking the limit at a single count did
not require a local central limit theorem for the likelihood score.
The use of the order on experiments in \eqref{code:monotone} and
\eqref{code:transfereq} is what permits the order of limits in the
proof.

\subsection{Uniformity over the full range of lengths}

Write $f(z)=F_z(t)$, with $p$ and $t$ the limits in the theorem.
If the residual variance is positive, $f$ is continuous and strictly
decreasing from one to zero. If the variance vanishes it is a step
at $t/a$. In either case the strict positivity of $a$ controls the
two tails.

\begin{corollary}[Full count profile]\label{code:global}
Let $r_n(k)$ be any one of the three quantities in
\eqref{code:localclaim} at count $k$. If $V_{\rm fixed}(p)>0$, then
\begin{equation}
 \sup_{0\le k\le n}
 |r_n(k)-f(z_n(k))|\longrightarrow0.
 \label{code:uniform}
\end{equation}
If $V_{\rm fixed}(p)=0$, the same holds with the supremum restricted
to $|t-az_n(k)|\ge\eta$ for any fixed $\eta>0$. In particular, in
both cases $r_n(k_n)\to0$ when $z_n(k_n)\to+\infty$, and
$r_n(k_n)\to1$ when $z_n(k_n)\to-\infty$.
\end{corollary}

\begin{proof}
On any fixed compact range of shifts, a violating subsequence would
have a further subsequence converging to a shift $z$ at which
Theorem~\ref{code:local} applies and $f$ is continuous. For the upper
tail, fix $R>0$ and use in \eqref{code:transfereq} all counts $j$
with $R-2<z_n(j)<R-1$. The same choice is valid for every $k$ with
$z_n(k)\ge R$. Consequently
\[
 \limsup_n\sup_{z_n(k)\ge R} e_{\max,[k]}(\mathcal C_n)
 \le F_{(R-2,R-1)}(t)
 \le f(R-2).
\]
In the lower tail, for $z_n(k)\le-R$ compare $k$ with the window
$(-R+1,-R+2)$ as in \eqref{code:localconv}. This yields
\[
 \liminf_n\inf_{z_n(k)\le-R}\bar e^*_{[k]}
 \ge F_{(-R+1,-R+2)}(t)
 \ge f(-R+2).
\]
The asserted limits follow by taking $R\to\infty$ and using
$0\le\bar e^*_{[k]}\le r_n(k)\le e_{\max,[k]}(\mathcal C_n)\le1$.
\end{proof}

A useful equivalent form when $V_{\rm fixed}(p)>0$ is obtained by
centering at the capacity for the actual proportion retained.
For bounded $z_n(k)$ the mean value theorem gives
\begin{equation}
 \sqrt n\,[C(k/n)-C(p_n)]=a z_n(k)+o(1),
 \label{code:recenter}
\end{equation}
uniformly on each bounded range. The error is bounded by
$|z_n(k)|$ times the oscillation of $C'$ on the smallest interval
containing $p,p_n,k/n$. For counts near the endpoints the tail
argument above avoids differentiability at either endpoint.

\subsection{Inverting the error curve}

Let $M^*_{\rm iid}(n,\epsilon)$ be the maximum size at survival
probability $p_n$ and $M^*_{[k]}(n,\epsilon)$ that at prescribed
count $k$, for either the average or maximal error convention
specified in each statement. These sizes are finite. For instance,
even observing the input itself gives total success summed over
messages at most $2^n$, by summing over the possible input words.
Thus a code of average error at most $\epsilon<1$ has
$M\le2^n/(1-\epsilon)$. For a fixed size and finite alphabets the
deterministic code classes are finite, and stochastic kernels form
compact sets on which error is continuous.

\begin{theorem}[Operational second-order terms]\label{code:normal}
For either error convention, uniformly as $p_n$ and $\epsilon_n$
range in compact subintervals of $(0,1)$,
\begin{align}
 \log M^*_{\rm iid}(n,\epsilon_n)
 &= nC(p_n)+\sqrt n\sqrt{V_{\rm iid}(p_n)}\,
       \Phi^{-1}(\epsilon_n)+o(\sqrt n). \label{code:invind}
\end{align}
For every $R<\infty$, uniformly also over integers $k$ satisfying
$|z_n(k)|\le R$,
\begin{align}
 \log M^*_{[k]}(n,\epsilon_n)
 &= nC(p_n)+ C'(p_n)(k-np_n) \notag\\
 &\quad+\sqrt n\sqrt{V_{\rm fixed}(p_n)}
       \,\Phi^{-1}(\epsilon_n)+o(\sqrt n).
 \label{code:invexact}
\end{align}
The formulas hold if the codes are required to be deterministic and
injective, and also with stochastic encoding and decoding allowed.
In particular $k=\lfloor np_n\rfloor$ gives the fixed-count expansion
without a shift on the $\sqrt n$ scale.
\end{theorem}

\begin{proof}
The best error is nondecreasing in $M$. To reduce the size of an
average-error code keep the messages with smallest individual errors,
redirecting decisions outside the retained set to any retained label.
This cannot increase their errors. For maximal error any subset
works. This argument also holds with randomization.

First take convergent sequences $p_n\to p$,
$\epsilon_n\to\epsilon\in(0,1)$, and in the fixed-count case
$z_n(k)\to z$. Use the pairs
\[
 (m,\sigma)=
 \begin{cases}
 (0,\sqrt{V_{\rm iid}(p)}),&\text{independent},\\
 (az,\sqrt{V_{\rm fixed}(p)}),&\text{prescribed count}.
 \end{cases}
\]
For a fixed $\eta>0$ consider offsets
$u_\pm=m+\sigma\Phi^{-1}(\epsilon)\pm\eta$. Take message sizes
by rounding $2^{nC_n+u_\pm\sqrt n}$ down at the lower offset and up
at the upper. These choices have the indicated limiting offsets
because $C_n\to C(p)>0$, and both are eventually below $2^n$ since
$C(p)<1$. For $\sigma>0$ the limiting errors at the two offsets are
strictly below and strictly above $\epsilon$, respectively. This
uses Theorem~\ref{code:windows} with $D=\mathbb R$ or
Theorem~\ref{code:local}. For $\sigma=0$, the same strict inequalities
hold because the two limits are zero and one. No evaluation of a
distribution function at its jump is needed.

Thus the lower size is achievable even with the deterministic
maximal error requirement and the upper size is impossible even
with randomized coding and average error, eventually along the
sequence. By monotonicity the normalized logarithm, centered at
$nC_n$, lies between $u_--o(1)$ and $u_++o(1)$. Sending $\eta$
to zero proves the expansion along the convergent sequences.
Continuity of $C'$, of both variances, and of $\Phi^{-1}$ on the
specified parameter sets identifies these limits with the moving
coefficients in the statement. If uniformity failed, compactness
would yield a subsequence on which all required parameters converge
while the normalized remainder stays away from zero, contradicting
what we just proved.
\end{proof}

Taking $p_n=k/n$ in \eqref{code:invexact} gives, uniformly over
$k/n$ in compact subintervals of $(0,1)$,
\[
 \log M^*_{[k]}(n,\epsilon)
 =nC(k/n)+\sqrt{nV_{\rm fixed}(k/n)}\,\Phi^{-1}(\epsilon)
 +o(\sqrt n).
\]
This centering uses no reference survival parameter except the
observed proportion specified in the design of the experiment. By
\eqref{code:regress}--\eqref{code:residual} the dispersion difference is
\begin{equation}
 V_{\rm iid}(p)-V_{\rm fixed}(p)=p(1-p)C'(p)^2 .
 \label{code:cost}
\end{equation}
In particular for fixed $p$, the second-order correction at
$\epsilon<1/2$ is strictly more negative for independent retention,
while the ordering reverses for $\epsilon>1/2$. At $\epsilon=1/2$
both corrections vanish, and \eqref{code:cost} alone says nothing
about the sign of any smaller term.

\begin{corollary}[Departure from the central scale]\label{code:strong}
For either experiment at $p_n\to p\in(0,1)$, using
$k=\lfloor np_n\rfloor$ in the prescribed experiment, let
$(\log M_n-nC_n)/\sqrt n$ tend to $+\infty$ or $-\infty$. In the first
case even the optimal average error tends to one. In the second case
deterministic codes exist with maximal error tending to zero.
\end{corollary}

\begin{proof}
Apply Theorem~\ref{code:normal} for every fixed
$\epsilon\in(0,1)$ and compare the message sizes by monotonicity.
The comparison yields the corresponding bound for every such
$\epsilon$, which gives the two conclusions.
\end{proof}

\subsection{How a covariance error propagates to a coding error}
\label{code:quantitative}

The preceding argument separates an analytic convergence question
about favorable words from a probabilistic approximation and a coding
step. We quantify this separation. It is useful, for example, if a
bound on convergence of the conditional block variances becomes
available. No lower bound on the smaller eigenvalue of
$\Sigma(p)$ will be needed.

Fix a compact subinterval $\mathcal K\subset(0,1)$ and use $p\in\mathcal K$
at length $n$. In this subsection the reference Gaussian, $a=C'(p)$,
the normalized counts $z_n(k)$ and the sets $\mathcal H_n$ are all
evaluated at the current parameter $p$. Use the operator norm and set
\begin{align}
 \omega_n&=\sup_{p\in\mathcal K}\sup_{x\in\mathcal H_n}
           \|\Sigma_n(x)-\Sigma(p)\|,\notag\\
 \xi_n&=L_n^{-2}+\eta_n+
       (s/n)^{1/8} L_n^{3/4}+\omega_n^{1/3}.
 \label{code:xi}
\end{align}
Here $\eta_n=(2R_n/\sqrt n)^{1/2}$ as in
Lemma~\ref{code:ensemble}. We have $\omega_n\to0$ by compactness
and \eqref{code:covlimit}. More explicitly, if $\tau_s$ is the
supremum, at these parameters and good full words, of the distance
from the single-block covariance per bit to $\Sigma(p)$, then
\begin{equation}
 \omega_n\le\tau_s+
    O_{\mathcal K}\big(n^{-1/20}L_n^4+(s/n)L_n^2\big).
 \label{code:omega}
\end{equation}
This follows directly by summing over good and bad positions as in
\eqref{code:bad}. The term $\tau_s$ is where a modulus of convergence
in Theorem~\ref{var:variance} would enter.

\begin{proposition}[Bounds in terms of the block covariance]\label{code:modulus}
Let $R,T$ be fixed and $t_n=(\log M-nC(p))/\sqrt n$ satisfy
$|t_n|\le T$. For all sufficiently large $n$, the optimal independent
average error and the achieved independent maximal error of the code
above differ from $\Pr\{G\le t_n\}$ by at most $c\xi_n$. For
$|z_n(k)|\le R$ put $z=z_n(k)$. For $0<h\le1$, the same code satisfies
\begin{align}
 F_z(t_n-ah)-c\xi_n/h
 &\le \bar e^*_{[k]}
 \le e_{\max,[k]}(\mathcal C_n)
 \le F_z(t_n+ah)+c\xi_n/h. \label{code:quantilebound}
\end{align}
The constant depends only on $\mathcal K,R,T$. On compact interior
error ranges, the remainders in \eqref{code:invind} and
\eqref{code:invexact} are respectively $O(\sqrt n\,\xi_n)$ and
$O(\sqrt{n\xi_n})$.
\end{proposition}

\begin{proof}
First take a rectangle of the form $(-\infty,u]\times D$ with
$D$ any interval, including unbounded intervals. We claim that its
probability for $U_n(x)$ at every $x\in\mathcal H_n$ differs from
its Gaussian probability by at most
\begin{equation}
 c_1\left((s/n)^{1/8}L_n^{3/4}+\omega_n^{1/3}\right).
 \label{code:rectangle}
\end{equation}
For the smooth upper and lower approximations in the proof of
Proposition~\ref{code:joint}, take a scaled copy of a fixed smooth
density of compact support. The suprema of the derivatives of
orders $j=2,3$ are bounded by $c_j\delta^{-j}$ by integrating the
absolute derivatives of the kernel. The Gaussian mass within
$3\delta$ of the boundary is at most $c_2'\delta$, since the two
marginal densities are uniformly bounded by continuity and positivity
of $pq$ and $V_{\rm iid}(p)$ on $\mathcal K$.

To compare two centered Gaussians $N,N'$ of covariances $A,A'$,
take them independent and interpolate by
$Y_v=\sqrt v N+\sqrt{1-v}\,N'$. For a smooth test $g$ as above,
\[
 \frac{d}{dv}\mathbb E g(Y_v)=
 \frac12\sum_{i,j}(A-A')_{ij}\,\mathbb E\partial_{ij}g(Y_v)
 \qquad(0<v<1).
\]
Indeed differentiate under the expectation on any compact subinterval
of $(0,1)$ and write each vector as a matrix times a standard normal.
In each standard coordinate the identity
$\mathbb E[Zf(Z)]=\mathbb E f'(Z)$ follows by integration by parts.
Applied to the first derivatives of $g$, it cancels the factors
$1/\sqrt v$ and $1/\sqrt{1-v}$ and gives the displayed formula.
Integrate and use continuity at the endpoints. This bounds the change
of smoothed probability by $O(\delta^{-2}\omega_n)$ for
$A=\Sigma_n(x)$ and $A'=\Sigma(p)$ even if one matrix is singular.
Together with \eqref{code:replacement} the total discrepancy is
\[
 O\left(\delta+\delta^{-2}\omega_n+
                 \delta^{-3}\sqrt{s/n}\,L_n^3\right).
\]
Taking $\delta$ equal to the sum inside parentheses in
\eqref{code:rectangle} gives the claim. The same estimate applies
to the count interval alone by sending $u$ to infinity.

For any count interval $D$, write $P_D=\Pr\{G\le t_n,B\in D\}$.
For the independent channel the joint probability of error and
$E_n(D)$ is at least $P_D-O(\xi_n)$ for every code on average.
Indeed the threshold in the converse after centering is at least
$t_n-(\gamma_n+R_n)/\sqrt n$ on $\mathcal H_n$. The small displacement
costs at most a constant times its size by the bounded density of
$G$. Use \eqref{code:rectangle}, the count marginal estimate and
\eqref{code:loweq}. Outside $\mathcal H_n$ the high-score probability
is $O(L_n^{-2})$ by \eqref{code:far}, so the same lower bound on
joint error holds after averaging all input rows. For the constructed
code the joint error probability for each message is at most
$P_D+O(\xi_n)$ by \eqref{code:center}, \eqref{code:rectangle} and
\eqref{code:windowfinite}. Here the displacement in normalized units
is at most $\eta_n+(1+R_n+2\gamma_n)/\sqrt n=O(\xi_n)$.
The choice $D=\mathbb R$ proves the independent assertion.

For the exact count use intervals $(z,z+h)$ and $(z-h,z)$.
Their Gaussian probabilities are at least $c_3 h$ uniformly
for $|z|\le R$, by the positive lower bound on the count density
over the enlarged compact interval. By \eqref{code:rectangle}
their actual probabilities differ from the Gaussian ones by
$O(\xi_n)$. Thus for $h$ larger than a sufficiently large constant
times $\xi_n$, each is at least $c_3 h/2$. Division of the joint
bounds costs $O(\xi_n/h)$ in conditional error, including the effect
of the denominator since $0\le P_D\le\pi(D)$. The upper interval
gives a converse by simulating the count $k$ there. Use the lower
interval in \eqref{code:transfereq} for achievability, with exactly
the same estimate on the conditional true-score failure as for
the joint bound above. The residual Gaussian shift in either interval
differs from $az$ by at most $ah$. This proves
\eqref{code:quantilebound}. For smaller $h$ the bound is automatic
on increasing $c$.

Finally set $h=\sqrt{\xi_n}$. Both the argument displacement and
the additive error in \eqref{code:quantilebound} are then
$O(\sqrt{\xi_n})$. To invert, let $d=\sqrt{\xi_n}$ for the prescribed
experiment and $d=\xi_n$ for independent retention. The two bounds
have the form of a Gaussian distribution function evaluated within
$c_4 d$ of the requested offset, with an additional error at most
$c_4 d$. Choose $T$ large enough to contain all required Gaussian
quantiles on the compact error range with a fixed margin. With
$(m,\sigma)$ as in the inversion proof at the current parameters,
test the two offsets
\[
 m+\sigma\Phi^{-1}\big(\epsilon\pm(c_4+1)d\big)
      \ \pm(c_4+1)d .
\]
The upper sign gives error above $\epsilon$ by the lower bound, the
lower sign error below $\epsilon$ by the upper bound. For $\sigma=0$
the shifts put the two thresholds strictly on opposite sides of the
jump. Integer rounding outward preserves both comparisons, or one
can absorb the exponentially small normalized rounding error in the
margin $d$. The derivative of $\Phi^{-1}$ is bounded on a slightly
enlarged compact error range and $\sigma$ is bounded above. Thus
each offset differs from the target by $O(d)$, as claimed.
\end{proof}

The rate in \eqref{code:omega} depends on $\tau_s$. Proposition~\ref{last:effective}
below supplies a terminating search for a threshold at any tolerance.
Its proof gives no simple power law for the operational remainders.

\section{Consequences for codes and input laws}\label{code:structure}

We distinguish two optimality conditions. A code can attain the
limiting error at a prescribed size, or an input law can approach
the largest mutual information. The converse gives constraints on
each, but the arguments are different. In the first case, successful
decoding requires a high score on a substantial set of outputs. In
the second, a small loss in expected information also controls the
log likelihood ratio between output laws.

\subsection{Structure forced by an optimal error probability}

Continue to assume \eqref{code:rate}. Given any code, let $X$ be
its input under a uniform message, including any randomization. Let
$e_m$ denote the individual error in the experiment under consideration.

\begin{proposition}[Necessity of a small mean deficit]\label{code:rigid}
Suppose the average error tends to the optimal limit in one of
the following cases.
\begin{enumerate}[label=(\roman*)]
 \item Independent retention at $p_n\to p$ with limiting error
 $\Pr\{G\le t\}$.
 \item Prescribed counts as in \eqref{code:shift} with
 $V_{\rm fixed}(p)>0$ and limiting error $F_z(t)$.
\end{enumerate}
Denote the corresponding limit by $e$. Then
\begin{align}
 &\frac{d(X)-nC_n}{\sqrt n}\longrightarrow0
       \quad\text{in probability}, \label{code:smallloss}\\
 &\frac1{M_n}\sum_{m=1}^{M_n}|e_m-e|\longrightarrow0.
 \label{code:equal}
\end{align}
For every fixed word $w$, its empirical frequency in $X$ converges
in probability to $\mu(p,0)([w])$. All conclusions hold for codes on
the joined trace and even for codes using the separated receiver.
\end{proposition}

\begin{proof}
Fix $u>0$ and let $\lambda_n=\Pr\{\Xi_n(X)\ge u\}$. By
\eqref{code:success} and the two bounds
\eqref{code:univ}--\eqref{code:deficit}, the error in a fixed
window obeys
\begin{equation}
 \bar e_D\ \ge\
 F_D(t)+\lambda_n\big(F_D(t+u)-F_D(t)\big)-o(1).
 \label{code:strict}
\end{equation}
Here $\lambda_n$ refers to the input of the code under test, and
the remainder is uniform in the code for fixed $D,u$. In case (i)
take $D=\mathbb R$. Since $V_{\rm iid}(p)>0$, the increment is
strictly positive, so $\lambda_n\to0$.

In case (ii) take $D=D_+(z,h)$. For large $n$, a decoder on this
window can subsample the received survivors to exactly $k_n$ and
apply the given decoder. This gives exactly the same error for
each message as in the prescribed experiment, by \eqref{code:thin}.
The encoder stays unchanged. On a subsequence where $\lambda_n$
approaches its upper limit $\lambda$, apply \eqref{code:strict} and
then let $h\downarrow0$. The resulting inequality is
\[
 F_z(t)\ge F_z(t)+\lambda\big(F_z(t+u)-F_z(t)\big).
\]
The increment is positive, hence $\lambda=0$. In both cases
\eqref{code:surplus} bounds the opposite deviation. This proves
\eqref{code:smallloss}, and in particular $\Pr\{X\in\mathcal H_n\}$
tends to one. Equation \eqref{code:freq} proves the frequency claim.

To show \eqref{code:equal}, apply Lemma~\ref{code:low} on the
same window with $\gamma=\gamma_n$ and
$\lambda=\pi_n(D)2^{-\gamma_n/2}$. For all but a fraction
$2^{-\gamma_n/2}$ of the messages, the conditional success below
threshold is at most $2^{-\gamma_n/2}$. Above threshold,
\eqref{code:univ} bounds each individual conditional success by
$1-F_D(t)+o(1)$, since it bounds the probability for every possible
input. In case (i) this shows that for every $\eta>0$ the fraction
of messages with $e_m<e-\eta$ tends to zero. In case (ii) choose
$h>0$ first so that $F_{D_+(z,h)}(t)>e-\eta/2$, then use the same
argument on the simulated decoder, which preserves individual errors.
Thus in either case $M_n^{-1}\sum_m(e-e_m)_+\to0$ by boundedness.
Since the signed mean tends to zero by assumption, the positive
part in the other direction also vanishes in mean.
\end{proof}

The argument for the absolute deviations of individual errors uses
only continuity at the threshold. The strict increase required for
\eqref{code:smallloss} can fail when the limiting error curve is
a step. For example, if the threshold lies below the jump, a positive
mean deficit smaller than the distance to the jump need not change
the limiting lower bound.

\subsection{What an optimal independent code already achieves}

Suppose a code has the optimal limiting independent-channel error.
Condition its error on the observed length. An individual length can
have probability tending to zero, so a decoder that behaves abnormally
there may go undetected. The entire conditional error curve can
nevertheless be recovered by keeping the encoder and optimizing
decoding on each length.

\begin{theorem}[Recovery by decoding at each length]\label{code:recover}
Let $\mathcal P_n$ be the encoders of any sequence of codes of sizes
\eqref{code:rate} with average error converging to $\Pr\{G\le t\}$
under independent retention. Write $b_n(k)$ for the conditional
average error of the given codes at count $k$. Then
\begin{equation}
 \sum_{k=0}^n w_n(k)
 \left|b_n(k)-f(z_n(k))\right|\longrightarrow0.
 \label{code:weighted}
\end{equation}
For the same encoders, the optimal average errors
$r_{\mathcal P_n}(k)$ obey the full uniform conclusion of
Corollary~\ref{code:global}, including its restriction in case of a
jump. One decoder, choosing a label of maximum likelihood on each
observed string, realizes all these optima.
\end{theorem}

\begin{proof}
For any $D$ covered by Theorem~\ref{code:windows}, the conditional
average error of the given code tends to $F_D(t)$. Indeed the
converse gives the lower bound on $D$ and on its complement whenever
each has positive limiting probability. The weighted sum of those two
bounds equals the assumed independent limit, and the two weights
converge to strictly positive numbers. Neither conditional error can
exceed its bound by a positive amount on any subsequence. When the
complement has zero limiting probability, boundedness of errors
gives the assertion directly.

Next, $b_n(k)\ge\bar e^*_{[k]}$. By Corollary~\ref{code:global},
the weighted mean of $(f(z_n(k))-b_n(k))_+$ tends to zero. In the
case of a jump, first omit the band $|t-az_n(k)|<\eta$ and then
send $\eta$ to zero. Its limiting weight is bounded by
$\Pr\{|t-aB|\le\eta\}$, tending to zero because $a>0$ and $B$ has a
density. Also
\[
 \sum_k w_n(k) f(z_n(k))\longrightarrow
 \mathbb E f(B)=\Pr\{G\le t\},
\]
since $f$ is bounded and the possible single discontinuity has
zero probability under $B$. The signed weighted difference tends to
zero, proving \eqref{code:weighted}.

Finally, for any sequence $k_n$ as in Theorem~\ref{code:local} and
fixed $h>0$, \eqref{code:monotone} gives, for large $n$,
\[
 \bar e^*_{[k_n]}
 \le r_{\mathcal P_n}(k_n)
 \le \mathbb E[b_n(K)\mid E_n(D_-(z,h))].
\]
Here $r_{\mathcal P_n}(j)\le b_n(j)$ for each smaller count $j$.
The right side tends to $F_{D_-(z,h)}(t)$ by the first part of
the proof. Letting $h\downarrow0$ gives the exact-count limit.
The same comparison using a fixed lower window for all counts
above $R$ in normalized coordinates gives the upper tail as in
Corollary~\ref{code:global}. The lower tail follows directly from
$\bar e^*_{[k]}\le r_{\mathcal P_n}(k)$. Subsequence compactness
on bounded shifts completes the uniform assertion.
\end{proof}

For independent retention with the encoder held fixed, the
likelihood for message $m$ at a string $y$ of length $k$ is
$w_n(k)$ times its conditional likelihood at count $k$. The
factor is the same for every message. Thus an independent-channel
maximum-likelihood decoder already makes the required decisions at
all counts. The weighted conclusion for a general decoder cannot
be upgraded in this fashion without some restriction on the decoder.
For a continuity shift $z$ with $F_z(t)<1$, change the decision on
every string of length $k_n=\lfloor np_n+z\sqrt n\rfloor$ to label
one. This makes $b_n(k_n)=1-1/M_n$ and changes independent error by at
most $w_n(k_n)=o(1)$. The latter follows by bounding this atom by the
probability of an arbitrarily short fixed window around $z$ and using
the continuous Gaussian count limit.

\subsection{The information density of nearly maximizing inputs}

For any input law $P^{(n)}$ let $X\sim P^{(n)}$, $Y$ its joined
independent trace at $p_n$, and
\[
 \imath_n(X,Y)=\log\frac{W_{n,p_n}(Y\mid X)}
                           {(P^{(n)}W_{n,p_n})(Y)} .
\]
This statistic uses the actual induced output law. We next show
that the separated reference score determines its limiting
distribution over a large class of dependent inputs.

\begin{proposition}[Information density at near maxima]\label{code:info}
Suppose $p_n\to p\in(0,1)$ and
\begin{equation}
 I_n(P^{(n)})\ge nC_n-o(\sqrt n).
 \label{code:infohyp}
\end{equation}
Then
\begin{equation}
 \left(\frac{\imath_n(X,Y)-nC_n}{\sqrt n},
              \frac{|Y|-np_n}{\sqrt n}\right)
 \Longrightarrow (G,B).
 \label{code:infojoint}
\end{equation}
This includes the finite-length maximizer and the $n$-letter
marginal of the stationary maximizer at $p_n$.
\end{proposition}

\begin{proof}
Let $\mathbf Y=(Y_1,\ldots,Y_b)$, let $R$ denote its output law
under $P^{(n)}$, and let $I_{\rm sep}=I(X;\mathbf Y)$. Factorization
of the channel given the input gives the identity
\[
 \mathbb E d(X)=I_{\rm sep}+D(R\Vert Q^{\rm sep}),
 \qquad
 I_{\rm sep}\ge I_n(P^{(n)}).
\]
By \eqref{code:surplus} and \eqref{code:infohyp} it follows that
\begin{align*}
 D(R\Vert Q^{\rm sep})&=o(\sqrt n),\\
 \mathbb E|d(X)-nC_n|
 &\le 2R_n+nC_n-\mathbb E d(X)=o(\sqrt n).
\end{align*}
Thus $\Pr\{X\in\mathcal H_n\}\to1$. Conditioning
\eqref{code:jointlaw} on $X$ and using the uniform convergence there
shows that $((Z-d(X))/\sqrt n,(K-np_n)/\sqrt n)$ has limit $(G,B)$.
The mean estimate permits replacement of $d(X)$ by $nC_n$.

Let $\imath_{\rm sep}$ be the actual information density of
$(X,\mathbf Y)$. Then $Z-\imath_{\rm sep}=
\log(R(\mathbf Y)/Q^{\rm sep}(\mathbf Y))$. Under $R$ the probability
that this log ratio is below $-v$ is at most $2^{-v}$ for $v\ge0$,
by summing $R(\mathbf y)\le 2^{-v} Q^{\rm sep}(\mathbf y)$ there.
Its negative part consequently has expectation at most
$1/\ln 2$. Together with its mean divergence this yields
$\mathbb E|Z-\imath_{\rm sep}|=o(\sqrt n)$.

It remains to remove the cuts in the actual information density.
Write $\mathbf K=(K_1,\ldots,K_b)$. The tuple $\mathbf Y$ is
equivalent to $(Y,\mathbf K)$ via deterministic maps in both
directions. On the realized joint support,
\[
 \imath_{\rm sep}-\imath_n(X,Y)
 =\log\frac{\Pr\{\mathbf K\mid X,Y\}}
                 {\Pr\{\mathbf K\mid Y\}},
\]
where each conditional mass is evaluated at the realized vector.
Both logs before subtraction are nonpositive, hence
\begin{align*}
 \mathbb E|\imath_{\rm sep}-\imath_n(X,Y)|
 &\le H(\mathbf K\mid X,Y)+H(\mathbf K\mid Y)\\
 &\le 2\sum_i\log(s_i+1)=o(\sqrt n).
\end{align*}
The two absolute moment estimates imply a vanishing change in
probability on dividing by $\sqrt n$, which proves
\eqref{code:infojoint}. The stated examples satisfy
\eqref{code:infohyp} by the finite-window bounds.
\end{proof}

\begin{example}[A rare input can dominate the variance]\label{code:rare}
Even for fixed $p$ the hypothesis \eqref{code:infohyp} does not
force $\operatorname{Var}(\imath_n)/n$ to be bounded. Let $P_n$
be a finite-length maximizer and put
\[
 \lambda_n=n^{-3/4},\qquad
 P^{(n)}=(1-\lambda_n)P_n+\lambda_n\delta_{0^n}.
\]
By concavity of mutual information the new law has mutual information
at least $(1-\lambda_n)nC(p)=nC(p)-O(n^{1/4})$. Introduce the
Bernoulli variable $L$ selecting the exceptional component with
probability $\lambda_n$. Its conditional mean information density
$m_1=\mathbb E[\imath_n\mid L=1]$ satisfies
\[
 m_1\le\log(1/\lambda_n),
\]
because the unconditional output law dominates
$\lambda_n W_{n,p}(\cdot\mid 0^n)$ pointwise. Writing
$m=\mathbb E\imath_n$, the variance of the two conditional means
gives
\[
 \operatorname{Var}(\imath_n)\ \ge\
 \frac{\lambda_n}{1-\lambda_n}(m-m_1)^2
 \ \ge\ c\,n^{5/4}
\]
for large $n$ and some $c>0$, since $C(p)>0$. The Gaussian weak
limit \eqref{code:infojoint} still holds. In particular, estimating
the operational dispersion by the raw variance under an arbitrary
nearly maximizing sequence would require additional tail control.
\end{example}

\section{Prescribing the input weight as well}\label{wt:sec}

We now fix the number of ones in every codeword. The locations of
the ones carry information. If their density is $\alpha$, the rate
function is $G_p(\alpha)$ of Theorem~\ref{stat:sparse}. The leading
term for a small weight budget in Theorem~\ref{stat:thinbudget}
involves the number of surviving ones. In this section the density
stays in the interior. The correct Gaussian coefficients can be
computed from the stationary law at that density.

\subsection{An exchange of suffixes}

A block input whose \emph{mean} weight is an integer $k$ need
not give weight $k$ positive probability. Conditioning on the exact
weight could eliminate the entire ensemble. We first establish that
a suitable law on the desired class exists at logarithmic cost, even
in this circumstance.

Write $w(x)=\#1(x)$, and define
\[
 D_n(j)=\max_{P:\,P\{w(X)=j\}=1} I(P,W_{n,p}),\qquad 0\le j\le n.
\]
The maximum exists by compactness. Write $\widehat D_n$ for the
least concave majorant of the values at the integers, on $[0,n]$.

\begin{lemma}[Exchange inequality]\label{wt:exchange}
For $0\le i\le k\le j\le n$,
\begin{align}
 D_n(k)+D_n(i+j-k)
     &\ge D_n(i)+D_n(j)-3\log(n+1),\label{wt:swap}\\
 0\le \widehat D_n(k)-D_n(k)&\le 3\log(n+1).\label{wt:hull}
\end{align}
Consequently
\begin{equation}\label{wt:finite}
 nG_p(k/n)-4\log(n+1)\le D_n(k)
        \le nG_p(k/n)+H_n .
\end{equation}
\end{lemma}
\begin{proof}
Draw independent words $X,U$ from maximizers at $i,j$. For
$0\le t\le n$, the weight of $X_1^t U_{t+1}^n$ goes from $j$ to $i$
in steps of absolute size at most one. At the first $t$ giving weight
$k$, exchange suffixes to produce $X',U'$ of weights $k,i+j-k$.
The cut is chosen before seeing the independent masks. Exchange
the mask suffixes too. Conditional on the original inputs, the new
masks are still independent Bernoulli masks. Thus the resulting
traces $Y',Z'$ depend on $X,U$ only through $X',U'$.

Given $Y',Z'$, the two numbers of retained prefix positions suffice
to exchange trace suffixes back, yielding the old traces $Y,Z$.
Even recording $t$ as well costs at most $3\log(n+1)$ bits. Hence
\begin{align*}
 D_n(i)+D_n(j)&=I(X,U;Y,Z)\\
 &\le I(X',U';Y',Z')+3\log(n+1)\\
 &\le D_n(k)+D_n(i+j-k)+3\log(n+1).
\end{align*}
The last line uses conditional independence and subadditivity of
output entropy. This proves \eqref{wt:swap}.

At an integer $k$ strictly below the upper hull, let $i,j$ be the
two contact vertices of its linear segment. The reflected integer
$i+j-k$ lies on the same interval, so
\[
 D_n(i)+D_n(j)=\widehat D_n(k)+\widehat D_n(i+j-k).
\]
Use $D_n(i+j-k)\le\widehat D_n(i+j-k)$ in \eqref{wt:swap}. At a
contact point there is nothing to prove.

Take the $n$-marginal of a stationary optimizer at density $k/n$.
The weight $W$ has mean $k$. Revealing it gives
\[
 nG_p(k/n)\le I_n(\mu_n)
       \le H(W)+\mathbb E D_n(W)
       \le \log(n+1)+\widehat D_n(k).
\]
Combine with \eqref{wt:hull}. Repeating independently a maximizing
block at weight $k$ and randomizing its phase gives the upper
bound in \eqref{wt:finite} by \eqref{stat:phase}.
\end{proof}

The argument applies to a finite pair of unequal weights without a
concentration estimate for either source. Exchange of suffixes
preserves both the total number of ones and the joint information
up to the cost of the trace cuts. It could also be performed with
any binary memoryless random symbol-to-string channel of bounded
output length, replacing the bound on the number of prefix lengths
accordingly.

\subsection{The derivative at fixed density}

For a real number $s$ write $A(p,-s)$ for the value of the pressure
with reward $g(x)=-s x_1$. Use the same convention for other
functions of a reward in this subsection. If $\alpha\in(0,1)$, let
$\mathcal L(p,\alpha)$ be the set of supporting slopes of the
concave function $G_p$ at $\alpha$. Thus
\begin{equation}\label{wt:price}
 G_p(\alpha)=\min_{s\in\mathbb R}\{A(p,-s)+s\alpha\},\qquad
 \mathcal L(p,\alpha)=\arg\min_s\{A(p,-s)+s\alpha\}.
\end{equation}
This follows from the supporting-line argument of
Theorem~\ref{stat:sparse}. Since $0\le G_p\le1$ and both endpoint
values are zero, all these slopes have absolute value at most
$1/\min(\alpha,1-\alpha)$. Thus $G$ is jointly continuous in the
interior by minimization over a locally fixed compact interval, and
every limit of supporting slopes is supporting at the limit point.

\begin{proposition}\label{wt:der}
The derivative $a(p,\alpha)=\partial_p G_p(\alpha)$ exists and is
jointly continuous for $0<p,\alpha<1$. For \emph{every}
$s\in\mathcal L(p,\alpha)$ we have
\[
 a(p,\alpha)=\partial_p A(p,-s)
        \ge G_p(\alpha)/p>0.
\]
The quantities
\begin{equation}\label{wt:vars}
 \mathcal V_{\rm iid}(p,\alpha)=V(0)\big|_{g(x)=-s x_1},\qquad
 \mathcal V_{\rm fixed}(p,\alpha)
       =\mathcal V_{\rm iid}(p,\alpha)-pq\,a(p,\alpha)^2
\end{equation}
are well defined and continuous in the interior. The second is
nonnegative, and the first is positive.
\end{proposition}

\begin{proof}
All minimizing slopes yield the same stationary maximizer, the unique
maximizer at density $\alpha$. By \eqref{var:frozen} and
\eqref{var:truecond} both the partial derivative in $p$ and $V(0)$
are determined by this input law and the channel. They are therefore
independent of the supporting slope. For small $h$ let $s_h$ support
at $(p+h,\alpha)$ and let $s$ support at $(p,\alpha)$. The change
in $G$ lies between the changes in $A$ with $s_h$ and $s$ respectively
held fixed. By compactness and Theorem~\ref{var:derivative}, every
subsequential limit of the two difference quotients agrees with
$\partial_p A(p,-s)$. This also deals with $h<0$ by reversing the
bounds on division. The same subsequence argument using joint
continuity of the pressure derivative and variance gives the asserted
continuity in both parameters.

For the lower bound, use preliminary thinning as in the proof of
Theorem~\ref{main:strict} with $p<t<1$, starting at the stationary
optimizer of density $\alpha$. Given intermediate length $\ell$,
the positions form a uniform subset independent of the word, so
the mean intermediate weight is $\ell\alpha$. Randomizing the phase
of independent copies of this conditional block yields a stationary
law of density $\alpha$. Thus the conditional information at the
second stage is at most $\ell G_t(\alpha)+H(\operatorname{Bin}(\ell,t))$.
Charge at most $\log(n+1)$ for the length. Divide by $n$ and pass to
the limit to get $G_p(\alpha)\le (p/t)G_t(\alpha)$. Differentiation
from the right and strict concavity with zero endpoints prove the
claim. Finally the minimum over the count coefficient in
Theorem~\ref{var:variance} is precisely the second expression in
\eqref{wt:vars}.
\end{proof}

We do not require differentiability in $\alpha$. The price may be
chosen anew at each block length. At $\alpha=1/2$ one can take
$s=0$ and \eqref{wt:vars} gives the unconstrained coefficients.

\subsection{Operational expansions at interior densities}

Let $M^*_{j,=h}$ denote the maximum size with every word of weight
$h$, and $M^*_{j,\le h}$ the maximum size with each weight at most
$h$. For stochastic encoders the constraint holds on their support.
In the notation below the survivor count is $k$, while $h$ is an
input count.

\begin{theorem}\label{wt:operational}
Take either constraint and put
\[
 \alpha=\begin{cases}
 h/n &\text{for equality},\\
 \min(h/n,1/2)&\text{for the upper bound}.
 \end{cases}
\]
For either average or maximal error, denoting the constraint by
$\mathcal W$, we have
\begin{align}
 \log M^*_{{\rm iid},\mathcal W}(n,\epsilon)
   &= nG_p(\alpha)+\sqrt{n\mathcal V_{\rm iid}(p,\alpha)}
                         \,\Phi^{-1}(\epsilon)+o(\sqrt n),\label{wt:iid}\\
 \log M^*_{[k],\mathcal W}(n,\epsilon)
   &= nG_p(\alpha)+a(p,\alpha)(k-np)\notag\\
   &\quad+\sqrt{n\mathcal V_{\rm fixed}(p,\alpha)}
                         \,\Phi^{-1}(\epsilon)+o(\sqrt n).
                         \label{wt:fixed}
\end{align}
The errors are uniform for $p,\alpha,\epsilon$ in compact
subintervals of $(0,1)$ and $|k-np|\le R\sqrt n$ for any fixed
$R<\infty$. A single deterministic code sequence at each convergent
second-order offset achieves the analogue of Theorem~\ref{code:local}
at all continuity shifts.
\end{theorem}

\begin{proof}
It suffices to work along sequences with interior limits of all
three parameters, and to take a further subsequence so the supporting
slopes converge. Below we suppress the dependence of $p,\alpha$ on
$n$ and write $s_*$ for a supporting slope, choosing zero at $1/2$.
For the upper constraint $s_*\ge0$ by symmetry and concavity.
Write $g(x)=-s_*x_1$ and $G_*=G_p(\alpha)$. The scores $J_l,d_l$
now use the reference at this reward. Use the partition in
Section~\ref{code:rows}, with block lengths $s_i$ and count $b$.

\emph{Converse.} For every allowed word the block means satisfy
\begin{equation}\label{wt:mean}
 d(x)=\sum_i d_{s_i}(x_i)
 \le nG_*+s_*(w(x)-n\alpha)+R_n\le nG_*+R_n
\end{equation}
by \eqref{var:row} and \eqref{wt:price}, where $R_n$ is as in
Section~\ref{code:rows}. The middle correction vanishes in the
equality problem and is nonpositive in the budget problem, including
when the chosen slope is zero. If $d(x)\ge nG_*-\sqrt n L_n^2$,
the sum of positive block deficits from Definition~\ref{var:defgood} is
at most $\sqrt n L_n^2+R_n$. In fact their signed sum is
$nG_*-d(x)+s_*(w(x)-n\alpha)$ and the total surplus is at most
$R_n$. Consequently the bound on bad blocks and the fourth moment
argument of Proposition~\ref{code:joint} apply without change. For such
words we obtain the joint limit centered at $d(x),np$ with limiting
covariance given by the limits of
\[
 \begin{pmatrix}
 \mathcal V_{\rm iid}(p,\alpha)&pq\, a(p,\alpha)\\
 pq\,a(p,\alpha)&pq
 \end{pmatrix}.
\]
This uses the compact-parameter version of Theorem~\ref{var:variance}.
For other words the same Chebyshev estimate as \eqref{code:far}
applies at thresholds $nG_*+O(\sqrt n)$. These two estimates and
\eqref{wt:mean} prove the window converse by \eqref{code:success}.
The count comparison \eqref{code:localconv} is valid with either
input restriction because thinning changes only the decoder.

\emph{A product ensemble of the required weight.}
Prescribe weights $h_i$ equal to $\lfloor\alpha s_i\rfloor$ or
$\lceil\alpha s_i\rceil$, with total $\lfloor n\alpha\rfloor$.
This is possible by rounding up the required number of nonintegral
entries. Use independently in each block a maximizer $P_i$ of
$D_{s_i}(h_i)$. For full blocks the uniform bound on supporting
slopes in a slightly enlarged compact interval gives
\[
 s_i G_p(h_i/s_i)=s_i G_*+O(1).
\]
The same holds on the last block, using the trivial bound for lengths
too small to stay in that interval, which are bounded by a constant.
Thus for the product law $\Pi=\bigotimes_i P_i$,
\begin{equation}\label{wt:ensemble}
 \sum_i I(P_i,W_{s_i,p})\ge nG_*-O(b\log(2n))
\end{equation}
by Lemma~\ref{wt:exchange}. Combining \eqref{wt:mean},
\eqref{wt:ensemble} and \eqref{var:radius} gives
\begin{align}
 \mathbb E_\Pi|d(X)-nG_*|&=O(b\log(2n)),\notag\\
 D(P_Y\Vert Q)&=O(b\log(2n)),\label{wt:out}
\end{align}
where $P_Y=\bigotimes_i(P_i W_{s_i,p})$ and $Q=\bigotimes_i Q_{s_i}$
are laws of the separated traces. For the first estimate use the
uniform upper bound and the lower bound on the mean. For the second,
use that the divergence equals the mean minus the sum in
\eqref{wt:ensemble}.

\emph{Controlling wrong words.}
Here $P_i$ need not occur in the reference mixture. Let
$\lambda_n=n^{9/20}$, so $b\log(2n)=o(\lambda_n)$ and
$\lambda_n=o(\sqrt n)$. Call a tuple allowed for testing when
\[
                  P_Y(y_1,\ldots,y_b)\le 2^{\lambda_n} Q(y_1,\ldots,y_b).
\]
Under $P_Y$ the disallowed probability tends to zero. Indeed the
negative part of $\log(P_Y/Q)$ has mean at most $\log e$ by its
$2^{-t}$ tail, so apply Markov's inequality to the positive part
using \eqref{wt:out}. Discard from $\Pi$ the words for which the
probability of a disallowed true tuple exceeds the square root of
this disallowed probability, and also those with
$|d(x)-nG_*|>\lambda_n$. By \eqref{wt:out} the retained mass $c_n$
tends to one. For the conditioned law the centered limit now holds
uniformly with centering $nG_*$, and for each allowed tuple the
wrong-word expectation of $2^Z$ is at most $2^{\lambda_n}/c_n$ by
the definition of the tuple test.

In \eqref{code:pass} maximize over allowed tuples only and use
threshold
\[
       \log(2M_n)+b\log(s+1)+\lambda_n+2\gamma_n ,
\]
where $s$ is the common full block length. The union bound of
Lemma~\ref{code:pack} is at most $2^{-2\gamma_n}/c_n$.
For the true message the probability of a disallowed tuple is
uniformly $o(1)$, and remains so conditional on any fixed window
of positive limiting mass. Thus the true pass probability has
positive lower limit at every finite offset by
Proposition~\ref{wt:der}. The expurgation and distinctness argument
of Lemma~\ref{code:pack} applies. The test transfer in
Lemma~\ref{code:transfer} uses only the false-match bound and
subsampling. Its miss bound now includes the conditional probability
of a disallowed tuple, which vanishes on each fixed window.
Use those windows as in \eqref{code:localach}. This proves
simultaneous achievability at all continuity shifts, with residual
variance as in \eqref{wt:vars}. The inversion in
Theorem~\ref{code:normal} proves \eqref{wt:iid} and \eqref{wt:fixed},
including the zero residual case. Every subsequence had a further
one with converging parameters and supporting slopes, and the
coefficients are independent of the slope. This gives the claimed
uniformity.
\end{proof}

\subsection{When a biased composition forces positive variance}

There is a second reason a zero residual variance can be impossible.
If the ones are expensive in the supporting-line inequality, one
can gain information relative to the budget by replacing a block
with zeros even when the replacement has the \emph{same} length.

\begin{corollary}\label{wt:positive}
Suppose $0<\alpha<1$ and $\alpha\ne1/2$. Then
$\mathcal V_{\rm fixed}(p,\alpha)>0$ whenever
$p\le\max(\alpha,1-\alpha)$.
\end{corollary}
\begin{proof}
By complementation assume $\alpha<1/2$. Fix a supporting slope
$s_*>0$, which is strictly positive by strict concavity and symmetry.
Write $G_*=G_p(\alpha)$ and $a=a(p,\alpha)$. Use the stationary
optimizer at this density. If the residual vanished,
\eqref{pos:rate} and \eqref{pos:tangent} would hold with this law,
this $a$ and $G_*$ in place of $C$. Indeed
\eqref{var:rooterr} with $g(x)=-s_* x_1$ gives precisely the same
conditional variance bound for the true score, and the marginal
information is at least $nG_*$.

Choose $0<\tau<1$ so small that
\[
          \tau\,|pa-G_*+s_*\alpha|<s_*\alpha/4.
\]
Set $m=\lfloor(1-\tau)l\rfloor$ and choose
$0<\xi<\min(\alpha/2,p\tau/2)$. Take as eligible the words of
density within $\xi$ of $\alpha$. Their probability tends to one
by ergodicity. Replace each chosen word by $0^m$. The number of
zeros available is at least $(1-\alpha-\xi)l$, which exceeds the
mean output length by at least $p\tau l/2$. The exponential bound
in \eqref{pos:fits} follows by the same exponential moment argument
as before.

Use exactly the construction of Proposition~\ref{pos:fit}, now with
a shorter replacement. The estimates of the conditional density,
trace repair and expected length change use only $m=O(l)$, the
eligibility probability and \eqref{pos:fits}. They yield
\[
          I(X;Y^+)\ge nG_*+pa(m-l)u-o(ul).
\]
For the upper bound, given the new length apply the rewarded finite
bound \eqref{var:sandwich} to $X^+$. Since each changed word removed
at least $\alpha l/2$ ones,
\begin{align*}
 I(X;Y^+)
 &\le (G_*-s_*\alpha)\mathbb E n^+
          +s_*\,\mathbb E w(X^+)+O(\log n)\\
 &\le nG_*+(G_*-s_*\alpha)(m-l)u
                     -s_*\alpha lu/2+O(\log n).
\end{align*}
Comparing, dividing by $ul$ and taking the limit would give
$s_*\alpha/2\le\tau(pa-G_*+s_*\alpha)$, contrary to the choice
of $\tau$.
\end{proof}

At the balanced density the supporting slope can be zero. The last
argument then loses its strict gain, whereas
Theorem~\ref{pos:half} still applies for $p<1/2$.

\section{Random counts beyond independent deletion}\label{mix:sec}

Suppose $K_n$ has an arbitrary law on $\{0,\ldots,n\}$ independent
of the message and input, and, given $K_n=k$, the experiment is
$W_{n,[k]}$. Equivalently the mask is independent of the input
and its law is invariant under all coordinate permutations.
Indeed the permutation orbits of masks are exactly the sets of
a common weight. The receiver reads the count from the trace.
The encoder knows the model and does not see the realized count.

For a code $\mathcal C$ let $e_m(k)$ be its error under message
$m$ at count $k$. For the given count law let $\bar e^*_n$ and
$e^*_{\max,n}$ be the optimal average and maximal errors at
a specified size $M_n$. For any deterministic code of that size,
\begin{equation}\label{mix:squeeze}
 \mathbb E\,\bar e^*_{[K_n]}\le \bar e^*_n\le e^*_{\max,n}
 \le \max_m\mathbb E e_m(K_n)
 \le \mathbb E\, e_{\max,[K_n]}(\mathcal C).
\end{equation}
The first bound allows an encoder optimized separately at each
count, and is therefore a relaxation. In the last two expressions
the code is fixed before taking the expectation. It will be
important to obtain matching limits despite this difference.

\subsection{The law at the square-root scale}

\begin{theorem}\label{mix:limit}
Let $p_n\to p\in(0,1)$ and set
\[
 Z_n=\frac{K_n-np_n}{\sqrt n},\qquad
 \log M_n=nC(p_n)+t\sqrt n+o(\sqrt n).
\]
Suppose $Z_n\Rightarrow Z$, for a real random variable $Z$.
Let $a=C'(p)$ and let $G_0$ be normal of mean zero and variance
$V_{\rm fixed}(p)$, independent of $Z$. Put $T=G_0+a Z$. Then
\begin{equation}\label{mix:bounds}
 \Pr(T<t)\le \liminf_n\bar e_n^*
       \le\limsup_n e^*_{\max,n}\le\Pr(T\le t).
\end{equation}
The last bound holds for the actual maximal error of the codes in
Theorem~\ref{code:local}, simultaneously for all such laws. When
$V_{\rm fixed}(p)>0$ the stronger statement
\begin{equation}\label{mix:all}
 r_n
       =\mathbb E\Phi\left(\frac{t-a Z_n}{\sqrt{V_{\rm fixed}(p)}}\right)
                                   +o(1)
\end{equation}
holds for $r_n\in\{\bar e_n^*,e^*_{\max,n}\}$ uniformly over all count laws,
without assuming tightness of $Z_n$.
\end{theorem}
\begin{proof}
If $V_{\rm fixed}(p)>0$, Corollary~\ref{code:global} estimates
both outside functions of $k$ in \eqref{mix:squeeze} uniformly.
Taking expectations costs at most the same uniform error, proving
\eqref{mix:all}. The normal distribution function is bounded and
continuous, so weak convergence gives the common limit.

If $V_{\rm fixed}(p)=0$, for any $\eta>0$ the same corollary gives
a lower bound $1-o(1)$ on the left integrand for $aZ_n<t-\eta$
and an upper bound $o(1)$ on the right integrand for
$aZ_n>t+\eta$. Choose $\eta$ so the endpoints are continuity
points of $aZ$. Take limits in the probabilities and then let
$\eta\downarrow0$ through such values. This proves
\eqref{mix:bounds}, including its assertion about the same codes.
\end{proof}

In particular Theorem~\ref{main:shift} follows. There is no need
for independence between the prelimit score and the count.
Independence in the limit pertains to the residual after subtracting
the linear projection. The mixture conclusion also holds under the
interior weight constraints of Theorem~\ref{wt:operational}, with
the corresponding replacements from \eqref{wt:vars} and converging
densities. Indeed the proof of that theorem gives the two bounds
at each continuity shift. The tail argument in
Corollary~\ref{code:global} uses fixed windows, for which the
additional probability of a disallowed tuple is $o(1)$. The
positive derivative in Proposition~\ref{wt:der} gives the same
tail limits. These are all the inputs to \eqref{mix:squeeze}.

\subsection{Quantiles and gaps in the support}

For a distribution function $F$ and $0<\epsilon<1$ use
\[
 l_\epsilon(F)=\inf\{x:F(x)\ge\epsilon\},\qquad
 r_\epsilon(F)=\inf\{x:F(x)>\epsilon\}.
\]
Both are finite. An atom need not separate them, whereas a gap
in the support at exactly the target probability can do so.

\begin{corollary}\label{mix:quant}
For the count laws in Theorem~\ref{mix:limit} let $F$ be the
distribution function of $T$ and $M^*$ the maximal size at error
$\epsilon$, under either convention. With
$u_n=(\log M^*-nC(p_n))/\sqrt n$,
\[
 l_\epsilon(F)\le\liminf_n u_n
          \le\limsup_n u_n\le r_\epsilon(F).
\]
If the two quantiles agree, their value is the second-order
coefficient. This always holds if $V_{\rm fixed}(p)>0$.
\end{corollary}
\begin{proof}
For $t<l_\epsilon(F)$ the upper error bound in
\eqref{mix:bounds} is strictly below $\epsilon$. For
$t>r_\epsilon(F)$ some $v<t$ has $F(v)>\epsilon$, so the lower
error bound is strictly above $\epsilon$. Use integers obtained
by rounding the corresponding sizes, apply monotonicity in size
and approach the endpoints. If the residual variance is positive,
$F$ is continuous and strictly increasing, since each translate
of the normal law has positive mass in every nonempty open interval.
\end{proof}

\begin{example}[Interpolation by the count variance]
Let $Z$ be normal with mean $b$ and variance $\tau^2$, including
$\tau=0$. Then the expansion is
\[
 \log M^*=nC(p_n)+
    \sqrt n\,\left(ab+\sqrt{V_{\rm fixed}(p)+a^2\tau^2}\,
                          \Phi^{-1}(\epsilon)\right)+o(\sqrt n).
\]
For $0\le\lambda\le1$ take $m=\lfloor\lambda n\rfloor$ and
$K_n=\lfloor(n-m)p\rfloor+\operatorname{Bin}(m,p)$ with $p_n=p$.
After sampling $K_n$ choose the positions uniformly in the
\emph{whole} word. The central limit theorem gives $b=0$ and
$\tau^2=\lambda pq$, with direct verification at zero. The
dispersion therefore interpolates linearly between the two
endpoint coefficients. Assigning two different mask mechanisms
to fixed, known portions of a word could change the conditional
position law and is outside this example.
\end{example}

\begin{example}[Two possible output lengths]
Choose counts $\lfloor np\pm d\sqrt n\rfloor$ with equal probability
for fixed $d>0$ and sufficiently large $n$. If the residual standard
deviation $\sigma$ is positive, the limiting error is
\[
 \tfrac12\Phi((t-ad)/\sigma)+\tfrac12\Phi((t+ad)/\sigma).
\]
It is not determined by the combined variance alone. The fourth
moment of the mixture is
$3\sigma^4+6\sigma^2 a^2d^2+a^4d^4$, whereas the centered normal
with the same variance has fourth moment larger by $2a^4d^4$.
If $\sigma=0$, then at $\epsilon=1/2$ the quantile bounds become
$-ad$ and $ad$.
\end{example}

\subsection{When count fluctuations dominate the coding noise}

The full count profile also applies to fluctuations on any larger
sublinear scale. It suffices to center the code at the survival
probability at which capacity matches the desired size.

\begin{theorem}\label{mix:large}
Let $\sqrt n=o(c_n)$ and $c_n=o(n)$, with $c_n>0$.
Suppose that $p_n\to p\in(0,1)$ and
\[
 (K_n-np_n)/c_n\Rightarrow Z,\qquad
 \log M_n=nC(p_n)+c_n t+o(c_n).
\]
Then \eqref{mix:bounds} holds with $T=C'(p)Z$. One deterministic
code sequence achieves the upper bound simultaneously over the
count laws. The quantile bounds of Corollary~\ref{mix:quant}
hold with $c_n$ in place of $\sqrt n$.
\end{theorem}
\begin{proof}
Since $C$ is strictly increasing with positive continuous derivative
near $p$, for large $n$ there is a unique $p'_n$ near $p$ with
$C(p'_n)=n^{-1}\log M_n$. By the mean value theorem
\[
            \frac{n(p'_n-p_n)}{c_n}\to t/C'(p).
\]
Use Corollary~\ref{code:global} at $p'_n$ with zero second-order
offset. Uniformly for $k\le np'_n-\eta c_n$, the optimum average
error tends to one. Uniformly for $k\ge np'_n+\eta c_n$, the
constructed code has maximal error tending to zero. These statements
use only the tails of the count profile. Apply \eqref{mix:squeeze},
take limits at continuity points on either side of $t/C'(p)$,
and send $\eta$ to zero as in Theorem~\ref{mix:limit}. The quantile
proof is unchanged.
\end{proof}

\begin{proposition}[Sharpness at a flat interval]\label{mix:sharp}
In Theorem~\ref{mix:large}, weak convergence of the normalized count
alone can allow either quantile endpoint as the limiting coefficient,
even for counts taking only two values.
\end{proposition}
\begin{proof}
Fix $z_1<z_2$ and let $k_i=\lfloor np+c_n z_i\rfloor$, $i=1,2$.
Give the smaller count probability tending to $\epsilon$.
The possible limiting interval at target error $\epsilon$ is
$[a z_1,a z_2]$, $a=C'(p)$. There are deterministic codes of size
$\lfloor 2^{n C(k_2/n)-d_n\sqrt n}\rfloor$ with maximal error
$\eta_n\to0$ at $k_2$, for a sequence $d_n\to\infty$ so slow
that $d_n\sqrt n=o(c_n)$. Likewise at $k_1$ the minimum average
error for $\lceil 2^{n C(k_1/n)+d_n\sqrt n}\rceil$ is
$1-\xi_n$ with $\xi_n\to0$. To see both assertions use
Theorem~\ref{code:local} at $p_n=k_i/n$ and shift zero, first
with fixed offsets $-j,+j$ for positive integers $j$. Their
limiting errors tend respectively to zero and one as $j$ grows.
Choose successively increasing thresholds $n_j$ so the errors
beyond each $n_j$ for these offsets are within $1/j$ of their
limits and $j\sqrt n/c_n\le 1/j$. Take $d_n=j$ between successive
thresholds.

With probability $\epsilon-2\eta_n-1/n$ on $k_1$ for sufficiently
large $n$, the first code meets the target even charging error one
at $k_1$. Its coefficient tends to $a z_2$ by the mean value
theorem. With probability $\epsilon+2\xi_n+1/n$ on $k_1$ instead,
the second size and all larger ones have error at least
$(\epsilon+2\xi_n+1/n)(1-\xi_n)>\epsilon$ eventually.
The upper coefficient is then at most $a z_1$. The opposite bounds
follow from Theorem~\ref{mix:large}. In both cases the two
probabilities have the same limits.
\end{proof}

The proof also works on the square-root scale if the residual
variance at the parameter is zero. In that case take fixed offsets
$\pm 1/j$ in the diagonal argument. Each pair has limiting errors
zero and one, respectively, and the rate corrections are
$o(\sqrt n)$. This shows why a discontinuous inverse requires
additional information on the count probabilities.

\section{Finite tests and remaining questions}\label{last:sec}

There are two quite different issues of convergence in this paper.
The first is convergence of variances averaged over a specified
stationary marginal. The second concerns a uniform estimate over
every sufficiently favorable word. The second is needed even for
codes with a small but fixed error probability. We give a finite
stopping procedure for it, and then illustrate why a computation
at one length has to be interpreted with care.

\subsection{An effective length for the deterministic variance}

Take a rational closed interval $\mathcal K\subset(0,1)$ and use
zero reward. In the reference construction enumerate the indicator
and rational pairs effectively, assigning weight $2^{-j}$ to the
$j$th pair. For instance order them by increasing sum of word length,
absolute numerator and positive denominator in lowest terms, breaking
ties lexicographically. The choices in this auxiliary construction
have no effect on the limiting coefficients.

\begin{proposition}\label{last:effective}
For every positive rational $\varepsilon$ one can compute an
integer $S_0$ such that for $p\in\mathcal K$, $S\ge S_0$ and
every good word $x$ of length $S$ the conditional covariance matrix
of $(J_S,K)$ divided by $S$ is within $\varepsilon$ in operator
norm of $\Sigma(p)$. No test of membership of a real number in a
closed level set is required.
\end{proposition}

\begin{proof}
We give the details for root variances at $a=0,1$. Take a common
rational upper bound $M$ on the $M_a$ in Lemma~\ref{var:tails}
for these two values and all $p\in\mathcal K$. Such a bound follows
by evaluating the logarithm at the interval endpoints.

First, one can use $c=10^8$ in \eqref{var:comp}. To see this
directly, in \eqref{var:trim} use $c_1=200$, since there are at
most two trimming cuts, $200$ in \eqref{var:second} and $70$
in the bound on the trimming tree, with $M_0\ge1$.
The node-log sum in the proof of Proposition~\ref{var:scale}
admits $c_2=10$. Indeed, with $j=d+1-i$, the depth sum is at
most $2^{d+1}\sum_{j\ge0}2^{-j}(L_{b_d}+j)
\le8\cdot2^d L_{b_d}$. Each node at depth $d$ has length at most
$2b_d$, so the factor $\sqrt{|I|}L_{|I|}^{3/2}$ increases by
at most four relative to $\sqrt{b_d}L_{b_d}^{3/2}$. Thus
$4\cdot200\cdot14\cdot10< 2\cdot10^5$ permits $c_3=2\cdot10^5$
and $c_4=500$. Finally
\[
 \sum_{j\ge0}2^{-j/4}<7,\qquad
 \sum_{j\ge0}2^{-j/4}(j+2)^{5/4}
 \le\sum_{j\ge0}(17/20)^j(j+2)^2<1000
\]
by differentiating the geometric series. Summing the first term of
\eqref{var:depth} and the trimming terms therefore costs at most
$3700$ times the expression in \eqref{var:trim} with $c_1$ removed.
Absorb $S^{-1/4}L_S^{5/4}$ there at cost $1000\eta_\ell$ by
placing $S$ in its dyadic interval above $\ell$. The second term
of \eqref{var:depth} costs at most $500000 M\eta_\ell$ in total.
These bounds, including the trimmed pieces, fit within the asserted
constant (using $M_a$ itself for each fixed $a$).

Fix a rational tolerance $\delta>0$ for the root. Choose $\ell$
with $2cM\eta_\ell<\delta/3$. The factor two pays both for
the first term of \eqref{var:comp} and for
$|u_\ell(a)-\sqrt{V(a)}|$, as follows by taking the limit with
$\ell$ fixed in that comparison on good words. At zero reward
$U=1$. The two remaining terms in \eqref{var:comp} are at most
\[
             cM\left(S^{-1/8}L_S^{3/4}
                         +\sqrt{\ell/S}\,L_\ell\right)
\]
on every good word. Choose a threshold past which this is below
$\delta/3$ and $S\ge2\ell$. Such thresholds can be computed using
eventual monotonicity, or by bounding the logarithm by its upper
endpoint and the inverse power by its lower-endpoint value on
successive dyadic intervals. The resulting bounds decrease
geometrically once the ratio of successive bounds is bounded by
a fixed number below one, which can be checked directly from the
exponents.

It remains to make $|H_{S,\ell}(x;a)-u_\ell(a)|<\delta/3$.
By \eqref{var:slide} and Lemma~\ref{var:tails} the difference of
the squared quantities is at most
\[
  4 M^2 L_\ell^2\sum_{f}
        |S_S f(x)/S-\mu f|,
\]
where $f$ runs over the $2^\ell$ word indicators of width $\ell$.
Choose a rational tolerance $\zeta$ on each summand making the
display smaller than $\delta^2/9$. For all these indicators at
once, find a rational $b>0$ such that the difference between the
two pressure slopes in \eqref{var:twosided} is smaller than
$\zeta/2$ uniformly on $\mathcal K$. This is exactly the finite
mesh search in Proposition~\ref{var:uniformcompute}. For this
fixed $b$ the weights $w_{f,\pm b}$ are known. Replacing the
deficit by $S^{1/4}$ in $e_S(f,b)$ gives an explicit bound
tending to zero. Increase the threshold until this bound stays
below $\zeta/2$ for every one of the finitely many $f$. This
proves the required estimate on the roots, using
$|\sqrt u-\sqrt v|\le\sqrt{|u-v|}$.

To pass to matrices, bound the two limiting roots by a rational
$D$ using \eqref{var:rooterr} at length one. Root error $\delta$
costs at most $(2D+\delta)\delta$ after squaring. The off-diagonal
entry is $(v_S(x;1)/S-v_S(x;0)/S-pq)/2$,
and the bottom-right entry is exact. The operator norm is at most
the Frobenius norm, so $2(2D+\delta)\delta<\varepsilon$ suffices.
All searches use strict inequalities that eventually hold with
slack and can be certified by rational enclosures.
\end{proof}

The resulting threshold for $\tau_s$ in \eqref{code:omega} closes
the qualitative issue of effective convergence. The sizes of the
window alphabets and of the grids needed to determine pressure
slopes make this a poor numerical estimate. In particular, the
power in the approximation using stationary marginals cannot
simply be inserted as a power-law estimate for $\tau_s$.

\subsection{A two-letter calculation}

Take length two and let $u$ be the total mass on $00,11$, divided
equally between them. Divide the remaining mass equally between
$01,10$. By concavity and the two symmetries an optimum exists in
this family. At length one the output is fair. It is deterministic
on either constant input and fair on the other two. At length two
the observation gives the whole word. Thus the information is
\[
        I_2(u)=2pq\,u+p^2(1+h_2(u)),
        \qquad u_*=\frac{1}{1+2^{-2q/p}} .
\]
The formula for $u_*$ follows by differentiating on $(0,1)$,
using strict concavity and the divergent one-sided slopes.
The information density conditional on the count has the following
values on the corresponding classes of input words.
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
Input class & $K=0$ & $K=1$ & $K=2$\\
\midrule
$00,11$ & $0$ & $1$ & $1-\log u_*$\\
$01,10$ & $0$ & $0$ & $1-\log(1-u_*)$\\
\bottomrule
\end{tabular}
\end{center}
The two row means agree, since
$p^2\log(u_* /(1-u_*))=2pq$. Nevertheless at $K=1$ the
conditional variance over the random input is $u_*(1-u_*)$.
At fixed input and this count, the variance of the displayed score
is zero. Reoptimizing for exactly one survivor gives one bit of
information by using the two constant words equally. Thus
conditioning a finite optimizer, conditioning a single row and
reoptimizing can have very different effects at the same length.
The common limiting coding theorem requires the comparison over
many lengths.

For an additional check on the posterior argument, on either
nonconstant word both mask bits are determined by the trace,
whereas on a constant word of length two their posterior means
are each $K/2$. Thus the mean squared posterior deviation per site
under the finite optimizer is $pq(1-u_*/2)$. At $p=1/2$ this
gives $u_*=4/5$ and a deviation second moment of $3/20$.
This finite optimizer need not be the two-letter marginal of
the stationary optimizer.

The same calculation gives a direct check on the normalization of
the covariance. At $p=1/2$ write $d=1+h_2(4/5)$ and let $I$ be
the random information density in the table. At $K=2$ it takes
two values separated by two bits, with probabilities $4/5$ and
$1/5$. Its conditional mean there is $d$ and its conditional
variance is $16/25$. Since $\mathbb E K=1$, only the event $K=2$
contributes to $\mathbb E[(K-1)I]$. Hence
\[
 \mathbb E I=\frac25+\frac d4,\qquad
 \mathbb E I^2=\frac{14}{25}+\frac{d^2}{4},\qquad
 \operatorname{Cov}(I,K)=\frac d4.
\]
As $\operatorname{Var}K=1/2$, the minimizing coefficient of $K$
in $I+aK$ is $-d/2$. The variance remaining per input letter is
\[
 \min_a\frac12\operatorname{Var}(I+aK)
   =\frac15-\frac{d}{10}+\frac{d^2}{32}.
\]
In this calculation division by two occurs \emph{after} subtracting
the squared covariance divided by the count variance. Equivalently,
one can divide both variances and the covariance by two from the
start. Mixing the two conventions would change the answer.

The nonzero minimum at length two is consistent with either possible
sign conclusion for the limiting residual at $p=1/2$. Even positive variances at every length can converge to
zero. The argument in Section~\ref{main:positiveSec} instead uses
the rate that a hypothetical zero limit would force and compares
it with the cost of altering the mask law.

\subsection{Scope}

The main unresolved sign in this analysis is that of
$V_{\rm fixed}(p)$ for $p\ge1/2$ at the unconstrained optimum.
Proposition~\ref{pos:fit} gives a concrete sufficient condition
there. A proof that some family of eligible blocks has the required
probability mass would suffice. The inversion of thinning recovers
the stationary input from its survivor statistics, but does not
by itself provide lower bounds on rare input patterns.

The formulas give no third-order term. In particular the ambiguity
at a singular count threshold and the difference of the two log
sizes at the median can involve smaller scales. Nor do these
arguments establish differentiability at either endpoint. Finally,
the use of arbitrary dependent codewords in the converse and of
a finite search in the direct part leaves the construction of
efficient encoders and decoders with matching second-order
performance as a separate question.
\clearpage
\phantomsection
\end{document}